\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\newcommand{\versiondate}{December 22, 2026}
\hypersetup{
  pdftitle={The Drinfeld analogue of Nesterenko's theorem, and height bounds of Lang and Lehmer type},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \versiondate},
  pdfkeywords={Drinfeld modules, Drinfeld quasi-modular forms, algebraic independence, canonical height, Lehmer problem}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}

\newtheorem{introcor}{Corollary}[introthm]
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fb}{\overline{\mathbb{F}}_q}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\ki}{k_\infty}
\newcommand{\kbar}{\overline{k}}
\newcommand{\eC}{e_C}
\newcommand{\pit}{\tilde{\pi}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\Aff}{\mathbb{A}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\hh}{\widehat{h}}
\newcommand{\hmod}{h_{\mathrm{mod}}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Cent}{Cent}
\DeclareMathOperator{\diag}{diag}

\title[The Drinfeld analogue of Nesterenko's theorem]{The Drinfeld
analogue of Nesterenko's theorem, and height bounds of Lang and Lehmer type}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 3 (\versiondate)}

\subjclass[2020]{Primary 11J93, 11G09; Secondary 11F52, 11J85, 11G50}
\keywords{Drinfeld modules, Drinfeld quasi-modular forms, algebraic
independence, Anderson generating functions, canonical height, Lehmer
problem, Lang's height conjecture}

\begin{document}

\begin{abstract}
Let $\Fq$ be a finite field, $k=\Fq(\theta)$, and let $\Ci$ be the
completion of an algebraic closure of $\Fq((1/\theta))$.  We prove three
results on the arithmetic of Drinfeld modules over $k$ and its extensions.
First, we prove the Drinfeld analogue of Nesterenko's theorem conjectured by
Bosser and Pellarin: for every $z\in\Ci\setminus\Fq((1/\theta))$, at least three of the
values $u(z)$, $E(z)$, $g(z)$, $h(z)$ of the Carlitz parameter and the
generators of Drinfeld quasi-modular forms are algebraically independent
over $k$; for $z$ not quadratic over $k$ the six numbers
$\pit,z,u(z),E(z),g(z),h(z)$ have transcendence degree at least five.  The
proof does not pass through a multiplicity estimate.  It is a specialization
argument for Frobenius difference systems with transcendental coefficients,
in the spirit of the criterion of Anderson, Brownawell and Papanikolas,
combined with the open image theorem of Pink and R\"utsche and a separate
treatment of complex multiplication.  Second, we prove a lower bound of
Lang type.  Let $L/k$ be a finite extension with $[L:k]\le D$, and let
$\phi$ be a Drinfeld $\Fq[T]$-module of rank $r\ge1$ over $L$.  Every
non-torsion point $x\in L$ has canonical height at least
$c(q,r,D)(1+\hmod(\phi))$, where $\hmod$ is the weighted moduli height.
Third, let $\phi$ be a Drinfeld $\Fq[T]$-module of rank $r\ge2$ with
$\phi_T=\theta+a_1\tau+\dots+a_r\tau^r$ and coefficients $a_i$ algebraic
over $k$.  Let $x$ be a non-torsion point algebraic over $k$.  We prove
the uniform Lehmer-type bound
$\hh_\phi(x)\ge c(q,r)D^{-(2r-1/r)}$ for $D=[k(a_1,\dots,a_r,x):k]$,
with the exponent improved to $25/8$ in rank two and to an exponent
smaller than $2r-1/r$ in every rank $r\ge3$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let $q$ be a power of a prime $p$, let $A=\Fq[T]$ and $k=\Fq(\theta)$, and
let $T\mapsto\theta$ be the structure map; in Part~I we identify $A$ with
$\Fq[\theta]\subset k$.  Let $\ki=\Fq((1/\theta))$ with $|\theta|=q$, and
let $\Ci$ be the completion of an algebraic closure of $\ki$.  This paper
proves three results: an algebraic independence theorem for the values of
Drinfeld quasi-modular forms (Theorem~\ref{thm:A}), a lower bound of Lang
type for canonical heights of Drinfeld modules (Theorem~\ref{thm:B}), and
lower bounds of Lehmer type that are uniform in the module
(Theorems~\ref{thm:C} and~\ref{thm:D}).

\subsection{Algebraic independence of quasi-modular values}

Let $C_\theta=\theta+\tau$ be the Carlitz module, $\eC$ its exponential and
$\pit$ a generator of its period lattice, and put $\Omega=\Ci\setminus\ki$.
For $z\in\Omega$ let $\phi^{(z)}$ be the Drinfeld module of rank two
attached to the lattice $\pit(A+Az)$, and write, in Gekeler's normalization
\cite{Gek88},
\[
\phi^{(z)}_\theta=\theta+g(z)\tau+\Delta(z)\tau^2,\qquad
h(z)^{q-1}=-\Delta(z),\qquad
E(z)=\sum_{a\in A_+}\frac{a}{\eC(\pit az)},\qquad
u(z)=\frac{1}{\eC(\pit z)},
\]
where $A_+$ is the set of monic polynomials, $h$ is Gekeler's Poincar\'e
series of weight $q+1$ and type one \cite[Section~9]{Gek88}, and $E$ is
Gekeler's false Eisenstein series \cite[Section~8]{Gek88}.  Put
$j=g^{q+1}/\Delta$.

\begin{introthm}[Drinfeld--Nesterenko bound]
\label{thm:A}
For every $z\in\Omega$,
\begin{equation}\label{eq:A}
\trdeg_k k\bigl(u(z),E(z),g(z),h(z)\bigr)\ \ge\ 3 .
\end{equation}
Moreover:
\begin{enumerate}[label=\textup{(\roman*)}]
\item if $z$ is not quadratic over $k$, then
$\trdeg_k k\bigl(\pit,z,u(z),E(z),g(z),h(z)\bigr)\ge 5$;
\item if $j(z)$ is algebraic over $k$, in particular if $z$ is quadratic
over $k$ (separable or not), the transcendence degree in \eqref{eq:A} is
exactly three;
\item if $u(z)$ is algebraic over $k$, then $E(z)$, $g(z)$, $h(z)$ are
algebraically independent over $k$;
\item the set of $z\in\Omega$ at which $u(z),E(z),g(z),h(z)$ are
algebraically dependent over $k$ is countable.
\end{enumerate}
\end{introthm}

\begin{introcor}
\label{cor:elliptic}
Let $\zeta\in\mathbb{F}_{q^2}\setminus\Fq$.  Then $\pit$, $\eC(\pit\zeta)$
and $h(\zeta)$ are algebraically independent over $k$.
\end{introcor}

\subsection{A lower bound of Lang type}

For the height bounds, a Drinfeld module of rank $r\ge1$ over a field $L\supseteq k$
means an $\Fq$-algebra homomorphism $\phi\colon A\to L\{\tau\}$ with
\[
\phi_T=\theta+a_1\tau+\dots+a_r\tau^r,\qquad a_r\ne0 .
\]
Heights are logarithmic to base $q$ and absolute, normalized by
$h(\theta)=1$ (Section~\ref{sec:conv}), and $\hh_\phi(x)=\lim_{n\to\infty}
q^{-rn}h(\phi_{T^n}(x))$ is the canonical height of Denis \cite{Den92}.  For
a finite extension $F/k$ containing the $a_i$ put
\[
\hmod(\phi)=\frac{1}{[F:k]}\sum_v \deg v\,\max_{a_i\ne0}
\frac{\log|a_i|_v}{q^i-1},
\]
the weighted projective height of the coefficients; it does not depend on
$F$, and it is invariant under conjugation of $\phi$ by a scalar
(Section~\ref{sec:lang}).  In rank two $\hmod(\phi)=h(j)/(q^2-1)$ for
$j=a_1^{q+1}/a_2$.  Let $h_{\Delta,\min}(\phi/L)$ denote the normalized degree of the finite
minimal discriminant of $\phi$ over $L$, defined in \eqref{eq:mindisc}.

\begin{introthm}
\label{thm:B}
For all $q$, $r\ge1$ and $D\ge1$ there is a constant $c=c(q,r,D)>0$ with the
following property.  Let $L/k$ be a finite extension with $[L:k]\le D$, let
$\phi$ be a Drinfeld module of rank $r$ over $L$ as above, and let $x\in L$
be a non-torsion point.  Then
\begin{equation}\label{eq:B1}
\hh_\phi(x)\ \ge\ c\,\Bigl(1+h\bigl([1:a_1x^{q-1}:\dots:a_rx^{q^r-1}]\bigr)
\Bigr)
\end{equation}
and
\begin{equation}\label{eq:B2}
\hh_\phi(x)\ \ge\ c\,\bigl(1+\hmod(\phi)+h_{\Delta,\min}(\phi/L)\bigr).
\end{equation}
\end{introthm}

\subsection{Lower bounds of Lehmer type}

Let $r\ge2$, let $\phi$ be a Drinfeld module of rank $r$ over $\kbar$ as
above, let $x\in\kbar$ be non-torsion, and put
$D=[k(a_1,\dots,a_r,x):k]$.  Let $F=\Fb$, let
$K=F(\theta,a_1x^{q-1},\dots,a_rx^{q^r-1})$, put $N=[K:F(\theta)]$, let
$I$ be the largest power of $p$ such that $\theta=t^I$ for some $t\in K$, and
put $s=[K:F(t)]$.  Then $N=Is$ and $s\le N\le D$.

\begin{introthm}
\label{thm:C}
There is a constant $c=c(q,r)>0$ such that for every $\phi$ and $x$ as above
\[
\hh_\phi(x)\ \ge\ c\,\max\Bigl\{\frac{1}{N s^{2r-1-1/r}},\
\frac{1}{s^{2r+1/(r+1)}}\Bigr\};
\qquad\text{in particular}\qquad
\hh_\phi(x)\ \ge\ c\,D^{-(2r-1/r)} .
\]
\end{introthm}

\begin{introthm}
\label{thm:D}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $r=2$, there is $c=c(q)>0$ such that for every $\phi$ and $x$ as
above
\[
\hh_\phi(x)\ \ge\ c\,\max\Bigl\{\frac{1}{N s^{7/3}},\ \frac{1}{s^{13/3}},\
\frac{1}{D^{25/8}}\Bigr\}.
\]
\item If $r\ge3$, there is $c=c(q,r)>0$ such that for every $\phi$ and $x$
as above $\hh_\phi(x)\ge c\,D^{-\beta_r}$, where
\[
\beta_r=2r-\frac1r-\frac{2r+1}{(3r+2)(r+1)} .
\]
\end{enumerate}
\end{introthm}

\Needspace{7\baselineskip}
\subsection{Proof methods and related work}

\subsubsection{Algebraic independence}
Dion \cite[p.~58, Conjecture~1]{Dio03} conjectured that at least three of
$t$, $E(t)$, $\bar g(t)$ and $\bar\Delta(t)$ are algebraically independent
for $0<|t|<q^{-1/(q-1)}$ in her cusp parameter $t$.  Her theorem gives
transcendence of at least one of $j(t)$ and $\bar\Delta(t)$.  She also
recalls the corresponding alternative for $t$ and $j(t)$ due to Ably,
Denis and Recher \cite[Proposition~2]{Dio03}.  In our notation the
discriminant satisfies $\Delta=-h^{q-1}$, so using $h$ in place of
$\Delta$ preserves the transcendence degree.  Bosser and Pellarin
\cite[Introduction, unnumbered conjecture]{BP08} conjectured
\eqref{eq:A} for every $z\in\Omega$.  Pellarin
\cite[Introduction]{Pel14} recalled the conjecture as the analogue
of Nesterenko's theorem \cite[Theorem~1]{Nes96}, which says that for $\tau$ in the complex upper half-plane at least three of
$e^{2\pi i\tau}$ and the values at $\tau$ of the Eisenstein series $E_2$,
$E_4$, $E_6$ are algebraically independent over $\mathbb{Q}$.
In characteristic zero, Goel \cite[Theorem~1.1]{Goe26a} proves, for every
non-CM $\tau$ in the upper half-plane, that
$\trdeg_{\mathbb Q}\overline{\mathbb Q}(e^{2\pi i\tau},\tau,\pi,E_2(\tau),E_4(\tau),E_6(\tau))\ge5$;
the bound of Theorem~\ref{thm:A} for $z$ not quadratic over $k$ is its
function-field analogue.
Nesterenko's proof rests on a multiplicity estimate for quasi-modular forms.
Bosser and Pellarin developed the theory of Drinfeld quasi-modular forms
\cite{BP08,BP09} and noted that even an analogue of the elementary
resultant bound for the order of vanishing at infinity was unavailable,
since infinitely many irreducible Drinfeld quasi-modular forms divide their
own derivative \cite[Section~1.2.1]{BP09}; they proved estimates for
forms of small depth \cite[Theorem~1.4 and Proposition~2.6]{BP09}.
Pellarin explains why
Nesterenko's scheme is hard to carry out here: the coefficients of
$u$-expansions grow too fast, and the hyperderivatives do not readily give
an analogue of the separation property \cite[Section~1]{Pel14}.  Pellarin
proved a first general multiplicity estimate by deforming quasi-modular forms with
Anderson's $t$-motives \cite[Theorem~1]{Pel14}, and Bosser and Pellarin
obtained the conjectured bound up to a logarithmic factor
\cite[Theorem~1.2]{BP11}.
The proof of Theorem~\ref{thm:A} avoids that scheme: it uses no
multiplicity estimate and bounds no order of vanishing at the cusp.  A
companion preprint \cite[Theorem~1.1 and Corollary~1.2]{Bak-mult} gives an
argument for the multiplicity estimate conjectured by Bosser and Pellarin
\cite[Conjecture~1.1]{BP11} with the logarithmic factor removed.  The proof
of Theorem~\ref{thm:A} is independent of that estimate.  The same
preprint \cite[Theorem~1.3]{Bak-mult} states functional independence of
$u,E,g,h$.  Here the countability assertion in Theorem~\ref{thm:A}(iv)
follows from Lemma~\ref{lem:funind} and the finite-zero property of
Section~\ref{sec:conv}, as shown in Section~8.5.

The method is a specialization argument for Frobenius difference systems,
modelled on the criterion of Anderson, Brownawell and Papanikolas
\cite[Theorem~3.1.1]{ABP04}, but with transcendental and moving
coefficients.
We attach to
$z$ a system of five Anderson generating functions in a comparison variable
$t$: the four entries of the rank-two period matrix of $\phi^{(z)}$ and one
Carlitz column for $\eC(\pit z)$, all in the spirit of Pellarin's vectorial
modular forms \cite{Pel14}.  The values of these functions at $t=\theta$ are
$\pit$, $z$, $u(z)$, $E(z)$, $g(z)$, $h(z)$ up to an explicit dictionary
(Section~\ref{sec:packet}).  Their transcendence degree over $\Ci(t)$ is five
when $\phi^{(z)}$ has no complex multiplication and three when it does; this
is computed from the open image theorem of Pink and R\"utsche \cite{PR09}
and a Kummer argument (Section~\ref{sec:fundeg}).  To transfer the functional
count to the values we replace the possibly transcendental coefficients by
algebraic ones at doubly exponential scales, transport relations along the
Frobenius orbit $\theta\mapsto\theta^{1/q^N}$, and use that at points
algebraic over $\ki$ the relevant polynomials cannot cancel at
$\theta^{1/q^N}$ (Section~\ref{sec:spec}).  The approximating algebraic
models may have complex multiplication even when $\phi^{(z)}$ has none; this
case is excluded by producing actual nearby CM points that are zeros of a
fixed analytic relation (Section~\ref{sec:proofA}).

The specialization step rests on the backward Frobenius principle of the
companion preprint \cite{Bak-frob}, where it is developed for general
Frobenius difference systems.  Two of its facts are used here: a polynomial
of degree small compared with $q^N$ does not cancel at the point
$\theta^{1/q^N}$ of the backward Frobenius orbit of $\theta$ over a field
of bounded ramification \cite[Lemma~3.3]{Bak-frob}, which is the step that
ends the proof of Lemma~\ref{lem:count}; and the contraction inequality
\cite[Lemma~3.5]{Bak-frob}, that a number $\alpha\ge0$ with
$\alpha\le K\alpha^Q$, $K>0$, $Q>1$, is either $0$ or at least $K^{-1/(Q-1)}$,
which Lemma~\ref{lem:transfer} applies to the values of a Frobenius-stable
space of approximate relations.  Theorem~\ref{thm:A}(i) also follows by applying the inequality
\cite[Theorem~A, (4.3)]{Bak-frob} to the system of
Section~\ref{subsec:packetaff}; the proof of that theorem is written out
in Version~2 of the companion preprint \cite[Appendix~E]{Bak-frob2},
where the inequality is numbered (4.4), and the hypotheses are checked
at the end of Section~8.5.  \cite[Section~5]{Bak-frob}
applies that inequality to Anderson generating functions of the Carlitz
module.  Section~\ref{sec:spec} gives a self-contained proof of the case used
here, with transcendental and moving coefficients, together with the
assertions (a)--(c) of Proposition~\ref{prop:spec} for the replacement
tuples, which Section~\ref{sec:proofA} needs in addition
to~\eqref{eq:dimineq}.

Using the criterion of \cite{ABP04}, Papanikolas proved a dimension
formula for periods.  For a $t$-motive represented by a polynomial
Frobenius matrix over $\kbar$ with determinant $c(t-\theta)^s$,
$c\in\kbar^\times$, suppose that a rigid analytic trivialization
$\Psi$ is invertible over the Tate algebra and has entire entries
in the sense of \cite[Section~2.2.3]{Pap08}, so the coefficients of
the entries generate a finite extension of $\ki$.  Then the transcendence degree
over $\kbar$ of the entries of $\Psi(\theta)$ equals the dimension
of the Galois group \cite[Theorems~1.1.7 and~4.5.10]{Pap08}.
He deduced that Carlitz logarithms of algebraic points which are
linearly independent over $k$ are algebraically independent over
$\kbar$ \cite[Theorem~1.2.6]{Pap08}.  Chang and Papanikolas obtained
corresponding results for periods, quasi-periods and logarithms of
Drinfeld modules with algebraic coefficients, taking account of the
endomorphism field \cite[Theorems~1.1.1, 1.2.2 and~1.2.3]{CP12}.
In Section~\ref{sec:fundeg} the functional
transcendence degree is likewise computed from a Galois group, here the
image of a Galois representation on torsion, and Section~\ref{sec:spec}
transfers it to the values.
Theorem~\ref{thm:A}(i) concerns six values at a single nonquadratic
point and includes the Carlitz exponential at $\pit z$.  The logarithm
theorems above require algebraic exponential images.
For values at CM points, see Chang's work on modular forms \cite{Cha12}
and on quasi-modular forms \cite{Cha12q}, and Chen and Gezmi\c{s}'s
results for meromorphic modular forms \cite[Theorems~1.2.1 and~1.3.4]{CG25}.
Yu's theorem \cite[Theorem~5.2]{Yu86} already gives the transcendence
of $\eC(\pit\zeta)$, since $\pit$ is a nonzero Carlitz period and
$\zeta$ lies outside the Carlitz multiplication field $k$.
Let $\omega$ generate the period lattice of the Carlitz module
for $\mathbb F_{q^2}[\theta]$.  Pellarin \cite[p.~214]{Pel08}
attributes the algebraic independence of the family of Carlitz
periods, including $\pit$ and $\omega$, to Denis \cite{Den98}
and notes that the pair also follows from work of Thi\'ery.
The homothety by $\pit/\omega$ carries
$\omega\mathbb F_{q^2}[\theta]$ onto $\pit(A+A\zeta)$.
The scaling rule of Section~\ref{sec:packet} therefore gives
\[
 h(\zeta)^{q-1}=-(\omega/\pit)^{q^2-1}.
\]
Thus adjoining $h(\zeta)$ or $\omega$ to $\kbar(\pit)$ gives
fields with the same algebraic closure in $\Ci$, so $\pit$
and $h(\zeta)$ are algebraically independent over $k$.

For a second derivation take the rank-two module
$\rho_\theta=\theta+\tau^2$ over $k$.  Its lattice
$\Lambda=\omega\mathbb F_{q^2}[\theta]$ has multiplier ring
$\mathbb F_{q^2}[\theta]$, as is seen by testing a multiplier
on $\omega$.  Hence the endomorphism field has degree two over
$k$ by Lemma~\ref{lem:CM}(a).  By \cite[Theorem~1.2.2]{CP12}
the field of its period matrix over $\kbar$ has transcendence
degree $2^2/2=2$.  In the basis $\omega,\zeta\omega$ its entries
are the two periods and $\eta,\zeta^q\eta$, where
$\eta=F_\Lambda(\omega)$.  Indeed \eqref{eq:qp} and the absence
of a linear term identify the quasi-periodic function for $\tau$
in \cite[(3.1.2)--(3.1.4)]{CP12}, and \eqref{eq:rec} with $G=0$
gives $\alpha_i=0$ for odd $i$.  Thus
$F_\Lambda(\zeta X)=\zeta^q F_\Lambda(X)$.
Proposition~\ref{prop:det} gives
$\pit=H(\zeta^q-\zeta)\omega\eta$ with $H^{q-1}=-1$ for this
basis.  The period field over $\kbar$ is therefore
$\kbar(\omega,\pit)$, giving the same independence.

Pellarin \cite[p.~236]{Pel08} reports that Denis's method adapts to the
pair $\pit,\eC(\pit\zeta)$.  He conjectures, at least for $q\ge4$ and
every $\zeta\in\mathbb F_{q^2}\setminus\mathbb F_q$, the joint algebraic
independence of $\pit$, $\eC(\pit\zeta)$ and the arithmetic gamma value
$\Gamma_{\rm arith}(1+1/(1-q^2))$.  By Thakur's formula
\cite[p.~234, (27)]{Pel08}, the $(q^2-1)$-st power of this gamma value
is a nonzero algebraic multiple of $\pit^q u_2^{1-q}$, where $u_2$ is
a nonzero period of $\theta+\tau^2$.  The ratio $u_2/\omega$ is
algebraic.  Thus, by the scaling identity above, adjoining the gamma
value or $h(\zeta)$ to $\kbar(\pit,\eC(\pit\zeta))$ gives fields with
the same algebraic closure in $\Ci$.  Corollary~\ref{cor:elliptic} is
therefore equivalent to Pellarin's conjecture in the indicated range, and
so proves it for every $q\ge4$ and every
$\zeta\in\mathbb F_{q^2}\setminus\mathbb F_q$; Corollary~\ref{cor:elliptic}
itself holds for every prime power $q$.

\subsubsection{The Lang-type bound}
The height on the right of \eqref{eq:B1} is that of the coefficients of the
module $x^{-1}\phi x$, for which the marked point is $1$; it is invariant
under simultaneous scalar conjugation of $\phi$ and $x$.  The weighted
normalization cannot be replaced by the height of the coefficients of an
arbitrary model of $\phi$ (Remark~\ref{rem:falseLang}).
For a nonconstant elliptic curve over a one-variable function field
of characteristic zero, Hindry and Silverman \cite[Theorem~0.2]{HS88}
bound the canonical height of a non-torsion rational point below by
a positive multiple of the degree of the minimal discriminant, with
the multiplier depending only on the genus of the base.
For Drinfeld modules, Denis \cite[Appendix~3, p.~108, Problems~1--2]{Den95}
asks for a lower bound proportional to the height of the isomorphism
invariants (in rank two, the $j$-invariant), and separately for an
inverse-degree lower bound with a constant depending on the module.
For a fixed ground field $L$, rank $r$ and upper bound $s_0$ on the
number of places where $\phi$ lacks potentially good reduction, Ingram
\cite[Theorem~1.1]{Ing13a} obtains an ideal $\mathfrak a$ and a constant
$\varepsilon>0$ such that each $x\in L$ is either killed by
$\mathfrak a$ or satisfies
$\hh_\phi(x)\ge\varepsilon\max\{h(j_\phi),\deg\mathfrak D_{\phi/L}\}$
in his notation.  Ingram \cite[Conjecture~1.3]{Ing13a} asks for this
lower bound for non-torsion points, for fixed field and rank and without
the restriction on $s_0$.

Theorem~\ref{thm:B} bounds the height in terms of the marked model
and in terms of the sum of the moduli and minimal discriminant heights.
Its constant is chosen using only $q$, $r$ and the upper bound $D$ for
$[L:k]$, with no restriction on the number of places of bad reduction.
The proof (Section~\ref{sec:lang}) compares the height of the
Frobenius flag of a normalized orbit with the different of the field it
generates, controls the different at bad places by additive polynomials that
annihilate the exceptional directions of a local orbit, and descends to a
smaller field when two conjugate flags are dependent.

\subsubsection{The Lehmer-type bounds}
The constants in Theorems~\ref{thm:C}
and~\ref{thm:D} do not depend on the module, the point, the field of
definition of the coefficients, or the separable and inseparable parts of
the degree.  Write $\delta=[k(x):k]$ for the degree of the point alone.
Denis \cite[p.~218]{Den92} discusses an effective lower bound depending
on the coefficients and the point degree.  For the Carlitz module,
he gives a Dobrowolski-type estimate under separability conditions
\cite[Theorem~2]{Den92} and an inverse-degree bound for non-torsion
points with a conjugate in $\ki$ \cite[Theorem~1]{DenL}.
His second theorem \cite[Theorem~2]{DenL} extends the latter type of
bound to modules with coefficients $a_i\in\Fq[\theta]$ of degrees
$\deg a_i<q^r-q^i$ for $i<r$ and with constant leading coefficient,
under the same conjugate condition.  The multiplier in this restricted
family depends only on $q$ and $r$.

For a finite extension $K/k$ and a fixed Drinfeld module $\phi$ over
$K$, David and Pacheco \cite{DP08} give a positive lower bound for
$\hh_\phi$ on the non-torsion points in the maximal abelian extension
of $K$, as recalled in \cite[p.~2]{Bau}.  Bauch\`ere
\cite[Theorem~1]{Bau} gives a bound for a fixed CM module under
conditions on the Galois group of the extension and the local degrees
of an intermediate field.  Ghioca's lower bound
\cite[Theorem~4.5]{Ghi07} retains a dependence on the number of bad
places in the field of the point.  Demangos \cite[Theorem~2]{Dem18}
treats the inseparable part of the point degree under quantitative
hypotheses on supersingular primes, with exponents that involve
module data.  Bosser and Galateau \cite[Theorem~1.8]{BG19} bound the
height below by a positive multiple of $\delta^{-(4r^2+5)}$, with
the multiplier depending on $\phi$.

Theorems~\ref{thm:C} and~\ref{thm:D} allow arbitrary reduction.
Theorem~\ref{thm:C} and the rank-two part of Theorem~\ref{thm:D} give
bounds in the normalized field degrees $N,s$.  In the joint degree
$D=[k(a_1,\ldots,a_r,x):k]$, Theorem~\ref{thm:C} gives exponent
$2r-1/r$.  Theorem~\ref{thm:D} gives $25/8$ in rank two and $\beta_r$
as stated there in ranks $r\ge3$.  For instance $\beta_3=727/132<17/3$.

The proofs (Sections~\ref{sec:local}--\ref{sec:thmD}) combine three kinds
of estimates for the orbit $x,\phi_T(x),\phi_{T^2}(x),\dots$ on the curve
of the field $K$.  At each place a finite additive sample of the orbit is
compared with the roots of an iterate of $\phi_T$; this local comparison
with torsion is related to the equidistribution of torsion points studied
by Ghioca \cite{Ghi06} and by Ghioca and Tucker \cite{GT08}, but it is
quantitative for one finite sample and uniform in the module.
At a finite place of bad reduction the comparison detects a missing
valuation level, a small annihilator of the local component of the point,
and, summed over all places, a positive definite function on the sample
whose values away from the origin the product formula bounds from above.  Globally, the different of
the separable part of $K$ is bounded above by an intersection computation
on $C\times C$ in which pairs of dependent conjugates are allowed and enter
with smaller multiplicity than the diagonal, and bounded below by a tensor
differential built from the derivative of the orbit.

\section{Conventions}
\label{sec:conv}

\subsection{Fields and valuations}
For a field $L$ of characteristic $p$, $L\{\tau\}$ is the ring of
$\Fq$-linear polynomials $\sum c_i\tau^i$, $\tau c=c^q\tau$, acting on $L$
by $\tau(x)=x^q$; its degree is the $\tau$-degree.  For a vector or matrix
$Z$ and an integer $R$, $Z^{[R]}$ denotes the entrywise $R$-th power.
In Part~II only, $Z^{[i]}$ for a vector, a row or a subspace means the
entrywise $q^i$-th power (the $i$-th Frobenius twist).  For a
finite extension $F/k$ and a place $v$ of $F$ with normalized valuation
$\ord_v$, we put $\log|z|_v=-\ord_v(z)$ (logarithms to base $q$) and
$\deg v=[\kappa(v):\Fq]$, and define the absolute height of a point of
projective space by
\[
h([z_0:\dots:z_n])=\frac{1}{[F:k]}\sum_v\deg v\,\max_i\log|z_i|_v ,
\]
and $h(z)=h([1:z])$.  It does not depend on $F$: for a finite extension
$F'/F$ and a place $v$ of $F$, the places $w$ of $F'$ above $v$ satisfy
$\ord_w=e(w|v)\ord_v$ on $F$ and
$\sum_{w\mid v}e(w|v)\deg w=[F':F]\deg v$; the latter is
\cite[Tag~0AYZ]{Stacks}, applied to the invertible sheaf of the divisor $v$
on the regular projective curves over $\Fq$ with function fields
$F'\supseteq F$, whose pullback is the sheaf of $\sum_{w\mid v}e(w|v)\,w$,
with the degree of an effective divisor computed by
\cite[Tag~0AYY]{Stacks}, and needs no separability.  The only pole of
$\theta$ on $k$ is $\infty$, which has degree one, and
$\ord_\infty\theta=-1$, so $h(\theta)=1$.  For $c\in F^\times$ the divisors
of zeros and of poles of $c$ define isomorphic invertible sheaves, so
\cite[Tag~0AYY]{Stacks} gives the product formula
$\sum_v\deg v\,\ord_v(c)=0$; hence $h$ is unchanged when all $z_i$ are
multiplied by one nonzero scalar.  All places of $F$ are non-archimedean,
so $h(z_1+z_2)\le h(z_1)+h(z_2)$ and $h(z_1z_2)\le h(z_1)+h(z_2)$ with no
additive constants.  When $F$ is replaced by a function field $K$ over
$\Fb$ containing $\theta$ we use the same formula with $[K:\Fb(\theta)]$ in
place of $[F:k]$ and $\deg v=1$; the result is the same absolute height.
Indeed, by the same argument over $\Fb$ we may replace $K$ by $F\Fb$, with
$F\subset K$ finite over $k$ and containing the coordinates.  If
$\mathbb F_{q^f}$ is the constant field of $F$, then
$[F\Fb:\Fb(\theta)]=[F:k]/f$, and a place $v$ of $F$ of degree $d_v$ has
fibre $\operatorname{Spec}(\kappa(v)\otimes_{\mathbb F_{q^f}}\Fb)$, which is
reduced with $d_v/f$ points; so $v$ has $d_v/f$ places above it in
$F\Fb$, each with ramification index one.

\subsection{Drinfeld modules}
A point $x$ of a Drinfeld module $\phi$ is \emph{torsion} if $\phi_a(x)=0$
for some $0\ne a\in A$.  Because the coefficient of $\tau^0$ in $\phi_T$ is
$\theta\ne0$, every $\phi_a$ with $a\ne0$ is a separable polynomial, and
$x$ is non-torsion if and only if $x,\phi_T(x),\phi_{T^2}(x),\dots$ are
linearly independent over $\Fq$.  Since the coefficients of an additive
polynomial of $\tau$-degree $\ell$ vanishing on an $\Fq$-space of dimension
greater than $\ell$ are all zero, such a polynomial vanishing on more than
$\ell$ linearly independent elements is zero; we use this repeatedly.

\subsection{Rigid analysis}
We use Weierstrass preparation over a complete non-archimedean
field \cite[Section~2.2, Corollary~9]{Bos14}.  A nonzero restricted
series in one variable factors as a unit times a monic polynomial,
whose degree is the largest index at which the coefficient norm
is maximal.  On a closed disc whose centre and rescaling factor
belong to a finite extension of the complete coefficient field,
a nonzero convergent series over that field has finitely many
zeros, all algebraic over it.  Indeed, translate and rescale over
the extension and apply preparation there.  Over $\Ci$ the degree
counts the zeros with multiplicity, since the polynomial has
Gauss norm one.  At a simple zero in the last variable, translate
to the origin and shrink that variable's disc until its linear
term strictly dominates higher terms at the central parameter.
Then shrink the parameter polydisc so the linear coefficient
remains a unit of constant norm and the constant and higher
terms are strictly smaller in the rescaled Gauss norm.
This is possible by convergence on the original polydisc.
Preparation of order one gives the unique nearby zero as an
analytic function of the parameters.

For the identity theorem we use the nested connected affinoids
\[
 \Omega_n=\{x\in\Ci:|x|\le q^n,\quad
               |x-a|\ge q^{-n}\ \text{for every }a\in\ki\},
 \qquad n\ge1 .
\]
Only finitely many distinct open discs are removed from the
closed disc, by compactness of $\{a\in\ki:|a|\le q^n\}$.
Thus these are connected affinoids in the rigid sense
\cite[Section~2.1, p.~14]{FvdP04}.
They exhaust $\Omega$
since $\ki$ is closed.  By \cite[Theorem~2.2.9(1)]{FvdP04}
a nonzero analytic function on any one of them has only
finitely many zeros there.  Consequently an analytic function
on $\Omega$ vanishing on a disc of positive radius vanishes
identically.  Indeed, a smaller closed disc lies in some
$\Omega_n$, so the function vanishes on every $\Omega_m$
with $m\ge n$.  The same argument with the infinite subset
$\Omega_n$ shows that a function nonzero on $\Omega$ has
only finitely many zeros on each $\Omega_n$.

In this paper a function $f\colon\Omega\to\Ci$ is called \emph{analytic} if for
every $n$ its restriction to $\Omega_n$ lies in $O(\Omega_n)$, the
completion of the algebra of rational functions without poles in
$\Omega_n$ for the supremum norm on $\Omega_n$ (denoted $A_F$ for
$F=\Omega_n$ in \cite[Chapter~8, p.~32]{Ked04}).  If such an $f$ has no
zero on $\Omega$, then $1/f$ is analytic.  Indeed, by
\cite[Theorem~8.1(b)]{Ked04} every maximal ideal of $O(\Omega_n)$ is the
kernel of evaluation at a point of $\Omega_n$, so the restriction of $f$
to $\Omega_n$ lies in no maximal ideal and is a unit; as evaluation at a
point is a ring homomorphism, its inverse is $1/f$ on $\Omega_n$ (see
also \cite[Theorem~2.2.9(2)]{FvdP04}).  The functions
$b$, $G$, $\Delta$ and $H$ of Section~\ref{sec:packet}, and
Gekeler's $E$ and $h$, are analytic on $\Omega$.  Indeed, $b(z)=\eC(\pit z)$ is a power
series in $z$ that converges on $\Ci$, hence a uniform limit of
polynomials on $|z|\le q^n$.  For $z\in\Omega_n$ and
$(a,b_0)\in A^2\setminus\{(0,0)\}$ we have
$|a+b_0z|\ge q^{-2n}\max(|a|,|b_0|)$: this is clear if $b_0=0$; if $b_0\ne0$, then
$|a+b_0z|=|b_0|\,|z+a/b_0|\ge q^{-n}|b_0|$ as $a/b_0\in\ki$, and
$|a|\le\max(|a+b_0z|,q^n|b_0|)\le q^{2n}|a+b_0z|$.  Hence the series
$S_i=\sum_{0\ne\lambda\in\Lambda_z}\lambda^{1-q^i}$ ($i=1,2$) of the proof
of Corollary~\ref{cor:discrete}, whose terms
$\pit^{1-q^i}(a+b_0z)^{1-q^i}$ are rational functions of $z$ with poles
in $k$, converge uniformly on $\Omega_n$, and by the same bound so do the
series of their termwise derivatives for $\pit^{-1}d/dz$, with terms
$b_0\pit^{-q^i}(a+b_0z)^{-q^i}$.  A closed disc $\{z_c+sU:|U|\le1\}$ in
$\Omega$ lies in some $\Omega_m$, and on it uniform convergence is
convergence in the Gauss norm in $U$, since the supremum norm on the
disc is the spectral norm of $\Ci\langle U\rangle$
\cite[Chapter~8, p.~32, and Theorem~8.1(c)]{Ked04}, which is the Gauss
norm \cite[Chapter~5, p.~24]{Ked04}.  As $d/dU$ does not increase the
Gauss norm, the second series is the derivative of the first.  Write $'$ for $\pit^{-1}d/dz$, the derivative used in the proof of
Proposition~\ref{prop:dict}.  By the proof of
Corollary~\ref{cor:discrete}, $G=(\theta^q-\theta)S_1$ and
$\Delta=(\theta^{q^2}-\theta)S_2+G^qS_1$, so $G$, $\Delta$,
$G'=(\theta^q-\theta)S_1'$ and
$\Delta'=(\theta^{q^2}-\theta)S_2'+G^qS_1'$ are analytic.  As $\Delta$ has
no zero on $\Omega$, the functions $E=\Delta'/\Delta$ (by
\eqref{eq:DeltaE}) and $H=GE-G'$ (by the proof of Proposition~\ref{prop:dict}, which
establishes this identity before, and independently of, the constancy of
$H/h$) are analytic, and so is $h=G'-GE$
\cite[(8.5) and Theorem~9.1]{Gek88}.

\subsection{Scales}
\label{subsec:scales}
In Sections~\ref{sec:spec}--\ref{sec:proofA} we fix a nonprincipal
ultrafilter $\cU$ on the positive integers; statements about sequences
indexed by $n$ are meant on a set in $\cU$.  A sequence of nonnegative
integers is \emph{moderate} if it is at most $q^{Cn}$ for some fixed $C$.  A
sequence $x_n$ in a normed field is \emph{of bounded size} if
$\log^+|x_n|\le q^{Cn}$ for some fixed $C$, and \emph{negligible} if
$|x_n|\le\exp(-q^{Cn})$ for every fixed $C>0$.  Sums and products of
bounded size are of bounded size; a negligible sequence times one of bounded
size is negligible; a root of moderate order of a negligible sequence is
negligible; a nonzero sequence of bounded size that is not negligible has
reciprocal of bounded size.  For the last assertion we use that $\cU$ is an
ultrafilter: for each fixed $C>0$, exactly one of the set of $n$ with
$|x_n|\le\exp(-q^{Cn})$ and its complement lies in $\cU$.  So a sequence
that is not negligible satisfies $|x_n|>\exp(-q^{Cn})$ on a set in $\cU$
for some fixed $C>0$, and there $\log^+|x_n^{-1}|<q^{Cn}/\ln q\le
q^{(C+1)n}$; the reciprocal has bounded size.  The same dichotomy is used
whenever a sequence is said to be negligible or not.

\part*{Part I. The Drinfeld--Nesterenko bound}

In Part~I, $F=\Fq$, $A=F[\theta]$, $k=F(\theta)$, and $t$ is a variable
independent of all numerical quantities, the \emph{comparison variable}.  We
write $\sigma$ for the automorphism of $\Ci((t))$, of the Tate algebra in
$t$ and of their completions which raises the coefficients of a series in
$t$ to the $q$-th power and fixes $t$; thus $(\sigma f)(x^q)=f(x)^q$
whenever both sides are defined.  The Gauss norm on $\Ci[t]$ is
$\|\sum c_it^i\|=\max|c_i|$; it is multiplicative, and
$\|\sigma f\|=\|f\|^q$.

\section{Anderson generating functions and the modular packet}
\label{sec:packet}

\subsection{Lattices}
A rank-two $A$-lattice is a discrete $A$-submodule $\Lambda\subset\Ci$
free of rank two.  Its exponential
$e_\Lambda(X)=X\prod_{0\ne\lambda\in\Lambda}(1-X/\lambda)
=\sum_{i\ge0}\alpha_iX^{q^i}$, $\alpha_0=1$, is entire, $\Fq$-linear and
surjective, with zero set $\Lambda$, and there is a unique Drinfeld module
\[
\phi^\Lambda_\theta=\theta+G\tau+\Delta\tau^2,\qquad\Delta\ne0,
\qquad\text{with}\qquad e_\Lambda(\theta X)=\phi^\Lambda_\theta(e_\Lambda(X))
\]
\cite{Dri74}, \cite[(2.1)--(2.6)]{Gek88}.
Indeed the finite-ball condition on lattices there holds here.
The $\ki$-span of $\Lambda$ is finite-dimensional over the locally
compact field $\ki$, so its closed bounded balls are compact.
Distinct lattice points are uniformly separated by discreteness
at zero, whence only finitely many lie in any such ball.
The product is normalized by $e_\Lambda'(0)=1$.
Comparing coefficients gives
\begin{equation}\label{eq:rec}
(\theta^{q^i}-\theta)\alpha_i=G\alpha_{i-1}^q+\Delta\alpha_{i-2}^{q^2}
\qquad(i\ge1),
\end{equation}
with $\alpha_{-1}=0$.  Thus each $\alpha_i$ is a polynomial in $G$, $\Delta$
with coefficients in $k$.  For $c\in\Ci^\times$ one has
$e_{c\Lambda}(cX)=ce_\Lambda(X)$, so the coefficients of $\phi^{c\Lambda}$
are $c^{1-q}G$ and $c^{1-q^2}\Delta$.  The Carlitz module $C_\theta=\theta+\tau$ has exponential
$\eC=e_{\pit A}$ with period lattice $\pit A$
\cite[(4.1)]{Gek88}.  If $|x|,|y|<|\pit|$, then
$|x-y|<|\pit|\le|\pit a|$ for every $0\ne a\in A$.
Thus every factor $1-(x-y)/(\pit a)$ has absolute value one.
By the product formula for the exponential and additivity,
\[
 |\eC(x)-\eC(y)|=|\eC(x-y)|=|x-y|.
\]

Put
\[
F_\Lambda(X)=\sum_{i\ge0}\frac{\alpha_i^q\,X^{q^{i+1}}}{\theta^{q^{i+1}}-\theta}.
\]
Then $F_\Lambda$ is entire, $\Fq$-linear, without linear term, and
\begin{equation}\label{eq:qp}
F_\Lambda(\theta X)-\theta F_\Lambda(X)=e_\Lambda(X)^q ,
\end{equation}
since the coefficient of $X^{q^{i+1}}$ on the left is
$\alpha_i^q(\theta^{q^{i+1}}-\theta)/(\theta^{q^{i+1}}-\theta)=\alpha_i^q$,
the coefficient of $X^{q^{i+1}}$ in $e_\Lambda(X)^q$, and neither side has
a linear term.  In particular $F_\Lambda$ is
$A$-linear on $\Lambda$, and $F_{c\Lambda}(cX)=c^qF_\Lambda(X)$.  The value
$\eta=F_\Lambda(w)$ at a period $w$ is its \emph{quasi-period}.

\subsection{Anderson generating functions}
For $w\in\Ci$ put
\begin{equation}\label{eq:sw}
s_w(t)=\sum_{n\ge0}e_\Lambda\Bigl(\frac{w}{\theta^{n+1}}\Bigr)t^n
=\sum_{i\ge0}\frac{\alpha_iw^{q^i}}{\theta^{q^i}-t}.
\end{equation}
The first series converges for $|t|<q$, because $e_\Lambda$ is an isometry
near $0$; the second equality follows by expanding $1/(\theta^{q^i}-t)$ as a
geometric series, and the second expression is the meromorphic continuation
of $s_w$ to $\Ci$, with at most simple poles at the points $\theta^{q^i}$.

\begin{lemma}\label{lem:sw}
\textup{(a)} $s_{\theta w}=e_\Lambda(w)+t\,s_w$; hence $s_{a(\theta)w}=
a(t)s_w$ for $w\in\Lambda$ and $a\in A$.
\textup{(b)} $G\,\sigma s_w+\Delta\,\sigma^2s_w=(t-\theta)s_w+e_\Lambda(w)$.
\end{lemma}

\begin{proof}
(a) By the first expression in \eqref{eq:sw},
$s_{\theta w}=\sum_{n\ge0}e_\Lambda(w/\theta^{n})t^n
=e_\Lambda(w)+t\,s_w$.  For $w\in\Lambda$ all $\theta^jw$ lie in
$\Lambda$, so $s_{\theta^{j+1}w}=t\,s_{\theta^jw}$ and
$s_{\theta^jw}=t^js_w$; as $w\mapsto s_w$ is $\Fq$-linear,
$s_{a(\theta)w}=a(t)s_w$.  For (b),
apply $\phi^\Lambda_\theta$ to the coefficients:
$\phi_\theta(e_\Lambda(w/\theta^{n+1}))=e_\Lambda(w/\theta^n)$, so
$\theta s_w+G\sigma s_w+\Delta\sigma^2s_w=\sum_{n\ge0}e_\Lambda(w/\theta^n)
t^n=e_\Lambda(w)+ts_w$.
\end{proof}

Let $w_1,w_2$ be an $A$-basis of $\Lambda$ and put
\[
S=\begin{pmatrix}s_{w_1}&s_{w_2}\\ \sigma s_{w_1}&\sigma s_{w_2}\end{pmatrix},
\qquad Y=\begin{pmatrix}t-\theta&0\\0&1\end{pmatrix}S .
\]
By Lemma~\ref{lem:sw}(b) with $e_\Lambda(w_i)=0$,
\begin{equation}\label{eq:sigmaY}
\sigma S=\begin{pmatrix}0&1\\ (t-\theta)/\Delta&-G/\Delta\end{pmatrix}S,
\qquad
\sigma Y=A_2Y,\qquad
A_2=\begin{pmatrix}0&t-\theta^q\\ 1/\Delta&-G/\Delta\end{pmatrix}.
\end{equation}
The first row of $Y$ is
$-w_i+\sum_{i'\ge1}(t-\theta)\alpha_{i'}w_i^{q^{i'}}/(\theta^{q^{i'}}-t)$ and
the second row has poles only at the points $\theta^{q^{i+1}}$, $i\ge0$.
Hence $Y$ is analytic on $|t|<q^q$, in particular on the closed disc
$|t|\le q$, and
\begin{equation}\label{eq:M}
M:=Y(\theta)=\begin{pmatrix}-w_1&-w_2\\ \eta_1&\eta_2\end{pmatrix},
\qquad \eta_i=F_\Lambda(w_i).
\end{equation}
For the Carlitz module and $\ell\in\Ci$ write $s_{C,\ell}$ for the series
\eqref{eq:sw} of $\eC$ and put $b=\eC(\ell)$,
$V=(t-\theta)s_{C,\ell}$ and $V_0=(t-\theta)s_{C,\pit}$.  Lemma~\ref{lem:sw}
for $C$ gives $\sigma s_{C,\ell}=(t-\theta)s_{C,\ell}+b$, hence
\begin{equation}\label{eq:V}
\sigma V=(t-\theta^q)(V+b),\qquad \sigma V_0=(t-\theta^q)V_0,\qquad
V(\theta)=-\ell,\qquad V_0(\theta)=-\pit .
\end{equation}

\subsection{The determinant}

\begin{proposition}\label{prop:det}
There is a unique $H\in\Ci$ with $H^{q-1}=-\Delta$ and
$H\det S=s_{C,\pit}$.  In particular $H\det Y=V_0$ and $H\det M=-\pit$.
\end{proposition}

\begin{proof}
By \eqref{eq:sigmaY}, $\sigma(\det S)=-((t-\theta)/\Delta)\det S$.  Let
$H_0^{q-1}=-\Delta$.  Since $\sigma s_{C,\pit}=(t-\theta)s_{C,\pit}$, the
quotient $f_0=H_0\det S/s_{C,\pit}$ satisfies $\sigma f_0=f_0$.  The
coefficients of $s_{C,\pit}$ are $\eC(\pit/\theta^{n+1})$, of absolute value
$|\pit|q^{-n-1}$, so the constant coefficient strictly dominates and
$s_{C,\pit}$ is a unit of the Tate algebra $\Ci\langle t\rangle$; the entries
of $S$ lie in that algebra.  Hence $f_0\in\Ci\langle t\rangle$, and
$\sigma f_0=f_0$ forces its coefficients into $F$; being null sequences,
they are eventually zero, so $f_0\in F[t]$.

We show that $\det S$ has no zero in $\Fb$.  Let $a\in\Fb$ have degree $d$
over $F$, with minimal polynomial $\mu$, and suppose $S(a)u=0$ with $u\ne0$.
Evaluating \eqref{eq:sigmaY} at $a^q$ and using $(\sigma S)(a^q)=S(a)^{[q]}$
gives $S(a)^{[q]}=\Phi(a^q)S(a^q)$ with $\Phi(a^q)$ invertible, so
$u^{[q]}\in\ker S(a^q)$.  Going around the orbit, $u^{[q^d]}\in\ker S(a)$;
normalizing a coordinate of $u$ to $1$ (or taking $u=(1,0)$ if $S(a)=0$), $u\in\mathbb{F}_{q^d}^2$.  Write
$u=(c_1(a),c_2(a))$ with $c_i\in F[t]$ of degree $<d$, not both zero.  Then
$S(a^{q^j})(c_1(a^{q^j}),c_2(a^{q^j}))^{\mathsf T}=0$ for $0\le j<d$.  Put
$v_0=c_1(\theta)w_1+c_2(\theta)w_2\in\Lambda$; by Lemma~\ref{lem:sw}(a)
the first row gives $s_{v_0}(a^{q^j})=0$ for all $j$, so $s_{v_0}$ vanishes
at the $d$ distinct roots of $\mu$.  Iterating Lemma~\ref{lem:sw}(a), for
every $x\in\Ci$ the series $s_{\mu(\theta)x}-\mu(t)s_x$ is a polynomial of
degree at most $d-1$ in $t$ with coefficient $e_\Lambda(x)$ at $t^{d-1}$.
Taking $x=v_0/\mu(\theta)$, this polynomial vanishes at $d$ points, so
$e_\Lambda(x)=0$ and $x\in\Lambda$, i.e.\ $c_i(\theta)\in\mu(\theta)A$ for
$i=1,2$.  This contradicts $\deg c_i<d$.

Hence $f_0$ has no zero in $\Fb$ and is a nonzero constant of $F$.  Put
$H=H_0/f_0$; then $H^{q-1}=-\Delta$ and $H\det S=s_{C,\pit}$.  Uniqueness
is clear.  Multiplying by $t-\theta$ and evaluating at $\theta$ gives the
other two identities.
\end{proof}

\subsection{The dictionary}
For $z\in\Omega$ let $\Lambda_z=\pit(A+Az)$, with basis $w_1=\pit$,
$w_2=\pit z$, and let $G=g(z)$, $\Delta=\Delta(z)$.  Write $H(z)$ for the
element of Proposition~\ref{prop:det} for this basis and put
$b(z)=\eC(\pit z)=u(z)^{-1}$.  By Proposition~\ref{prop:det},
\begin{equation}\label{eq:legendre}
H\det M=M_{11},\qquad \eta_2-z\eta_1=\frac1H .
\end{equation}

\begin{proposition}\label{prop:dict}
For $z\in\Omega$,
\[
E(z)=-\frac{H(z)\eta_1}{\pit},\qquad
M=\begin{pmatrix}-\pit&-\pit z\\ -\pit E/H&-\pit zE/H+1/H\end{pmatrix}.
\]
Consequently, for
$\xi=(\theta,G,H,b,M_{11},M_{12},M_{21},M_{22})$ we have
$k(\xi)=k(\pit,z,b,G,H,E)$.  Moreover $H/h$ is a constant of $F^\times$ on
$\Omega$, and $H$ is analytic on $\Omega$.
\end{proposition}

\begin{proof}
Write $\varsigma=\pit z$ and regard $G$, $\Delta$ and $e_\Lambda$ as
functions of $\varsigma$ with $\pit$ fixed; denote $\partial/\partial
\varsigma$ by a prime.  Grouping the product for $e_\Lambda$ by the cosets
$a\varsigma+\pit A$ and using the product for $\eC$ and its additivity,
\begin{equation}\label{eq:prodexp}
e_\Lambda(X)=\eC(X)\prod_{0\ne a\in A}\Bigl(1-\frac{\eC(X)}{\eC(a\varsigma)}
\Bigr).
\end{equation}
For $z$ in a disc of $\Omega$ the distance from $az$ to $A$ is at least a
fixed multiple of $|a|$, so $|\eC(a\varsigma)|$ grows faster than any power
of $|a|$, and the products here and below converge locally uniformly and may
be differentiated term by term.  The leading coefficient of
$\phi_\theta(X)=\theta X\prod_{0\ne\omega\in\phi[\theta]}(1-X/\omega)$ is
$\Delta=\theta\prod_{(i,j)\ne(0,0)}(-1/e_\Lambda(\lambda_{ij}))$ with
$\lambda_{ij}=(i\pit+j\varsigma)/\theta$, $i,j\in F$.  Since
$e_\Lambda'(X)=1$ for the derivative in $X$, the logarithmic derivative of
$e_\Lambda(\lambda_{ij})$ with respect to $\varsigma$ is, by
\eqref{eq:prodexp} and the additivity of $\eC$,
\[
\frac{j/\theta}{\eC(\lambda_{ij})}+\sum_{a\ne0}\Bigl(
\frac{a-j/\theta}{\eC(a\varsigma-\lambda_{ij})}-\frac{a}{\eC(a\varsigma)}
\Bigr)
=\sum_{a\in A}\frac{a-j/\theta}{\eC(a\varsigma-\lambda_{ij})}
-\sum_{a\ne0}\frac{a}{\eC(a\varsigma)} .
\]
Sum over $(i,j)\ne(0,0)$.  The last terms contribute
$-(q^2-1)\sum_{a\ne0}a/\eC(a\varsigma)=\sum_{a\ne0}a/\eC(a\varsigma)$.  In
the first terms put $c=a\theta-j$, which runs over $A$ exactly once as
$(a,j)$ runs over $A\times F$, so that the term is
$(c/\theta)/\eC((c\varsigma-i\pit)/\theta)$; the pairs with $c=0$ have
numerator $0$, and the excluded pair $(i,j)=(0,0)$ corresponds to $i=0$,
$c\in\theta A$, whose terms sum to $\sum_{a\ne0}a/\eC(a\varsigma)$.  Hence
the total is
\[
\sum_{c\ne0}\frac c\theta\sum_{i\in F}\frac{1}{\eC((c\varsigma+i\pit)/\theta)}
=\sum_{c\ne0}\frac{c}{\eC(c\varsigma)}=-E(z).
\]
Here the inner sum is $\theta/\eC(c\varsigma)$, the sum of the reciprocals
of the roots of $X^q+\theta X-\eC(c\varsigma)$, and the last equality
groups $c=\epsilon a$, $\epsilon\in F^\times$, $a$ monic, and uses $q-1=-1$
in $F$.  Taking the logarithmic derivative of the product for $\Delta$ we
obtain
\begin{equation}\label{eq:DeltaE}
\Delta'/\Delta=E(z).
\end{equation}
Now put $D_\Lambda(X)=\partial e_\Lambda(X)/\partial\varsigma$ at fixed
$X$.  Differentiating $e_\Lambda(\theta X)=\theta e_\Lambda(X)+Ge_\Lambda(X)^q
+\Delta e_\Lambda(X)^{q^2}$ and using that $q$-th powers have zero
derivative,
$D_\Lambda(\theta X)-\theta D_\Lambda(X)=G'e_\Lambda(X)^q+\Delta'
e_\Lambda(X)^{q^2}$.  The series
$R(X)=(G'-GE)F_\Lambda(X)+E(e_\Lambda(X)-X)$ satisfies the same equation,
by \eqref{eq:qp}, \eqref{eq:DeltaE} and the functional equation of
$e_\Lambda$.  Both $D_\Lambda$ and $R$ are $\Fq$-linear series without
linear term, and such a series $U$ with $U(\theta X)=\theta U(X)$ is zero,
because its coefficient at $X^{q^i}$ is multiplied by
$\theta^{q^i}-\theta\ne0$.  So $D_\Lambda=R$.  Differentiating
$e_\Lambda(\pit)=0$ and $e_\Lambda(\varsigma)=0$ gives
\[
(G'-GE)\eta_1=E\pit,\qquad (G'-GE)\eta_2=E\varsigma-1 .
\]
Subtracting $z$ times the first identity from the second and using
\eqref{eq:legendre} gives $G'-GE=-H$, hence $E=-H\eta_1/\pit$, and then
$\eta_2=z\eta_1+1/H$ gives the matrix $M$.

From the matrix, $z=M_{12}/M_{11}$, $\pit=-M_{11}$ and $E=HM_{21}/M_{11}$
lie in $k(\xi)$, and conversely the entries of $M$ are polynomials in
$\pit,z,E,1/H$; this proves $k(\xi)=k(\pit,z,b,G,H,E)$.  Evaluating
$H\det S=s_{C,\pit}$ at $t=0$ gives
$H(z)=\eC(\pit/\theta)/(e_\Lambda(w_1/\theta)e_\Lambda(w_2/\theta)^q
-e_\Lambda(w_2/\theta)e_\Lambda(w_1/\theta)^q)$, an analytic function of
$z$ on $\Omega$ (the denominator is $\det S(0)\ne0$).
In the sense of Section~\ref{sec:conv}, $H=GE-G'$ is analytic on $\Omega$ by
the last paragraph of Section~2.3, which uses only \eqref{eq:DeltaE} and the
identity $G'-GE=-H$ proved above.  Finally
$(H/h)^{q-1}=1$ because $h^{q-1}=-\Delta$ \cite[Section~9]{Gek88}, so the analytic function $H/h$ takes values in $F^\times$.
On each $\Omega_n$ some value is taken infinitely often,
hence identically by Section~\ref{sec:conv} applied to the
difference from that value.  Nestedness gives the same constant
on all of $\Omega$.
\end{proof}

\section{Functional independence and local discreteness}
\label{sec:indep}

For $\gamma=\begin{pmatrix}a&b_0\\c&d_0\end{pmatrix}\in\GL_2(A)$ put
$J_\gamma=cz+d_0$.  Since $\Lambda_{\gamma z}=J_\gamma^{-1}\Lambda_z$ and the
basis $(\pit,\pit\gamma z)$ of $\Lambda_{\gamma z}$ is $J_\gamma^{-1}$ times
the basis $(d_0w_1+cw_2,\ b_0w_1+aw_2)$ of $\Lambda_z$, whose change of
basis matrix has determinant $\det\gamma$, the scaling rules of
Section~\ref{sec:packet}, Lemma~\ref{lem:sw}(a) and Proposition~\ref{prop:dict}
give
\begin{equation}\label{eq:modular}
G(\gamma z)=J_\gamma^{q-1}G(z),\quad
H(\gamma z)=\frac{J_\gamma^{q+1}}{\det\gamma}H(z),\quad
E(\gamma z)=\frac{J_\gamma^2E(z)-cJ_\gamma/\pit}{\det\gamma}.
\end{equation}
In detail, put $c_1=J_\gamma^{-1}$ and $(w_1',w_2')=(d_0w_1+cw_2,\,
b_0w_1+aw_2)$, so that $\Lambda_{\gamma z}=c_1\Lambda_z$ with basis
$(c_1w_1',c_1w_2')=(\pit,\pit\gamma z)$.  From
$e_{c_1\Lambda}(c_1X)=c_1e_\Lambda(X)$ we get $G(\gamma z)=c_1^{1-q}G(z)$
and $s^{c_1\Lambda}_{c_1w}=c_1s^{\Lambda}_w$, hence
$\sigma s^{c_1\Lambda}_{c_1w}=c_1^q\sigma s^\Lambda_w$.  By
Lemma~\ref{lem:sw}(a), $(s_{w_1'},s_{w_2'})=(s_{w_1},s_{w_2})\Gamma(t)$
with $\Gamma=\begin{pmatrix}d_0&b_0\\ c&a\end{pmatrix}$, and $\sigma$
fixes $\Gamma(t)$; so the matrix $S$ of $\Lambda_{\gamma z}$ is
$\diag(c_1,c_1^q)\,S_z\,\Gamma(t)$ and, as $\det\Gamma=\det\gamma\in
\Fq^\times$, $\det S=c_1^{q+1}\det\gamma\,\det S_z$.
Proposition~\ref{prop:det} for both bases gives
$H(\gamma z)=J_\gamma^{q+1}H(z)/\det\gamma$.  Next,
$F_{c_1\Lambda}(c_1X)=c_1^qF_\Lambda(X)$ and the $A$-linearity of
$F_\Lambda$ on $\Lambda_z$ give
$\eta_1(\gamma z)=J_\gamma^{-q}(d_0\eta_1+c\eta_2)$, and by
\eqref{eq:legendre} and Proposition~\ref{prop:dict},
$d_0\eta_1+c\eta_2=J_\gamma\eta_1+c/H=(c-J_\gamma\pit E)/H$.  Hence
$E(\gamma z)=-H(\gamma z)\eta_1(\gamma z)/\pit
=(J_\gamma^2E(z)-cJ_\gamma/\pit)/\det\gamma$.

For the translation argument that adjoins $z$ to $E,g,h$, see
Binyamini, Novikov and Saettone \cite[Lemma~3.7]{BNS26}.

\begin{lemma}\label{lem:funind}
The five functions $z$, $b(z)=\eC(\pit z)$, $G(z)$, $H(z)$, $E(z)$ are
algebraically independent over $\Ci$ as analytic functions on $\Omega$.
\end{lemma}

\begin{proof}
\emph{The functions $G$, $H$, $E$.}  Suppose $P(G,H,E)=0$ identically, with
$P\in\Ci[X_1,X_2,X_3]$.  Fix $z$ and apply \eqref{eq:modular} to
$\gamma\in\SL_2(A)$.  The pairs $(c,1+cx)$ with $0\ne c\in A$ and $x\in A$
are bottom rows of elements of $\SL_2(A)$, and they are Zariski dense in
the plane: a polynomial vanishing on them vanishes, for each such $c$, at
infinitely many values of the second variable.  As $(c,J)=(c,cz+d_0)$ is
an affine change of variables, $P(J^{q-1}G,J^{q+1}H,J^2E-cJ/\pit)=0$ for
independent variables $c,J$; for $J\ne0$ the third argument takes every
value, so $P(J^{q-1}G(z),J^{q+1}H(z),X_3)=0$ for all $J$ and $X_3$.  Hence
every weighted homogeneous component $p_w(X_1,X_2)$, for the weights
$q-1$ and $q+1$, of every coefficient of $P$ in $X_3$ satisfies
$p_w(G(z),H(z))=0$ for all $z$.  If $p_w\ne0$, then away from the zeros of
$G$ the ratio $G^{q+1}/H^{q-1}=-j$ takes only finitely many values.  But
two rank-two modules $\theta+g_1\tau+\Delta_1\tau^2$ and
$\theta+g_2\tau+\Delta_2\tau^2$ over $\Ci$ are isomorphic as soon as they have
the same $j$: they are isomorphic exactly when $g_2=\lambda^{q-1}g_1$ and
$\Delta_2=\lambda^{q^2-1}\Delta_1$ for some $\lambda\in\Ci^\times$
\cite[Section~7.2]{Poo21}, and such a $\lambda$ exists, with
$\lambda^{q-1}=g_2/g_1$, whence
$\lambda^{q^2-1}=(g_2/g_1)^{q+1}=\Delta_2/\Delta_1$, if $g_1\ne0$ (then
$g_2\ne0$, as the common value of $j$ is nonzero), and with
$\lambda^{q^2-1}=\Delta_2/\Delta_1$ if $g_1=g_2=0$.  As isomorphism classes of
rank-two modules over $\Ci$ correspond to homothety classes of rank-two
lattices \cite[Theorem~3.11 and the remark following it]{Poo21}, the lattices
$A+Az$ with a given $j(z)$ are homothetic and form one $\GL_2(A)$-orbit, a
countable set; and $G(z)=0$ exactly when $j(z)=0$.  Since $\Omega$ is
uncountable, $p_w=0$, and $P=0$.

\emph{Adding $z$.}  If $P(z,G,H,E)=0$ identically, the translations
$z\mapsto z+a$, $a\in A$, fix $G$, $H$, $E$ by \eqref{eq:modular}, so
$P(X,G(z),H(z),E(z))$ has the infinitely many roots $z+a$ in $X$, and each
coefficient vanishes identically; by the previous step $P=0$.

\emph{Adding $b$.}  Suppose $\sum_\nu p_\nu(z,G,H,E)\,b^\nu=0$ identically
with not all $p_\nu$ zero.  Choose $z_0\in\Omega$ at which some
$p_\nu(z_0,G(z_0),H(z_0),E(z_0))\ne0$.  For
$\gamma_a=\begin{pmatrix}1&0\\a&1\end{pmatrix}$ put $X_a=\gamma_az_0$; then
$J=z_0/X_a$ and $a=1/X_a-1/z_0$, so by \eqref{eq:modular} the values of
$z,G,H,E$ at $X_a$ are rational functions of $X_a$.  Clearing denominators
gives $R\in\Ci[X,Y]$ with $R(X_a,\eC(\pit X_a))=0$ for all $a\in A$, and
$R\ne0$ because its specialization at $X=z_0$ (that is, $a=0$) is
nonzero.  The points $X_a$ are distinct and tend to $0$, and
$X\mapsto R(X,\eC(\pit X))$ is entire, so it vanishes identically.  Write
$R=Y^\mu R_1$ with $R_1(X,0)\ne0$.  Then $R_1(X,\eC(\pit X))=0$
identically, and evaluating at $X\in A$, where $\eC(\pit X)=0$, gives
$R_1(X,0)=0$ for infinitely many $X$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:discrete}
Let $z\in\Omega$ and suppose $d:=\trdeg_FF(\xi)\le5$.  Then $z$ is
algebraic over $\ki$; there is a finite extension $K_0/\ki$ containing the
coordinates of $\xi$ and all coefficients of the series $Y$ and $V$ (with
$\ell=\pit z$); and there is a nonzero $P\in F[T,Z,B,X_1,X_2,X_3]$ with
\begin{equation}\label{eq:isolated}
P\bigl(\theta,z,b(z),G(z),H(z),E(z)\bigr)=0
\end{equation}
such that $z$ is an isolated zero in $\Omega$ of the analytic function
$z'\mapsto P(\theta,z',b(z'),G(z'),H(z'),E(z'))$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:dict} the six numbers $\theta,z,b,G,H,E$ lie in
$F(\xi)$, so there is a nonzero $P$ over $F$ with \eqref{eq:isolated}.
As $\theta$ is transcendental over $F$, $P(\theta,\cdot)$ is a nonzero
polynomial over $\Ci$, and by Lemma~\ref{lem:funind} the analytic function
$f(z')=P(\theta,z',b(z'),G(z'),H(z'),E(z'))$ is not identically zero on
$\Omega$, hence not on any disc in $\Omega$ by the identity theorem.
The Carlitz functional equation gives the coefficients of $\eC$ in
$k$ by successive comparison.  Thus $\pit$ is algebraic over $\ki$ by
Weierstrass preparation applied to $\eC$ on a closed disc about zero
of radius in $|\ki^\times|$ containing $\pit$.

Choose $s\in\ki^\times$ with $|s|<\inf_{a\in\ki}|z-a|$ and, by density,
$z_c$ algebraic over $\ki$ with $|z-z_c|<|s|$.  Put
$K_1=\ki(z_c,\pit)$ and write $z'=z_c+sU$ on the closed disc
$\cD$ given by $|U|\le1$.  For $i=1,2$ put
\[
 S_i(z')=\sum_{0\ne\lambda\in\Lambda_{z'}}\lambda^{1-q^i},
 \qquad \Lambda_{z'}=\pit(A+Az').
\]
These sums belong to $K_1\langle U\rangle$.  Indeed, for
$(a,b_0)\in A^2\setminus\{(0,0)\}$ we have
$|b_0s|<|a+b_0z_c|$, so the reciprocal of $a+b_0z'$ has Gauss
norm $|a+b_0z_c|^{-1}$.  The latter tends to zero as
$\max(|a|,|b_0|)$ tends to infinity, since $|a+b_0z_c|$ bounds
$|b_0|\inf_{x\in\ki}|z_c-x|$ from below and
$|a|\le\max(|a+b_0z_c|,|b_0z_c|)$.

For this lattice, writing $G=G(z')$ and $\Delta=\Delta(z')$, we have
\[
 G=(\theta^q-\theta)S_1,\qquad
 \Delta=(\theta^{q^2}-\theta)S_2+G^qS_1 .
\]
Indeed, comparing the coefficients of $X^{q-1}$ and $X^{q^2-1}$
in the expansion of $X/e_{\Lambda_{z'}}(X)$ from \cite[(2.8)]{Gek88} gives
$\alpha_1=S_1$ and $\alpha_2=S_2+S_1^{q+1}$, so the formulas
follow from \eqref{eq:rec}.  Since $\Delta$ has no zero on $\cD$,
it is a unit in $K_1\langle U\rangle$ by Weierstrass preparation
and algebraic closedness of $\Ci$.  With
$D=(\pit s)^{-1}d/dU$, \eqref{eq:DeltaE} and the proof of
Proposition~\ref{prop:dict} give
\[
 E=D\Delta/\Delta,\qquad H=GE-DG .
\]
Thus $E,H$ also belong to $K_1\langle U\rangle$, as does
$b(z')=\eC(\pit z')$ by entire convergence.  The restriction of
$f$ is therefore a nonzero element of this same algebra.
Weierstrass preparation makes its zeros on $\cD$ finite in number
and algebraic over $K_1$.  In particular $z$ is isolated and
algebraic over $\ki$.  Evaluating in the complete field
$K_0=K_1(z)$ gives $b,G,H,E$ there, hence all of $\xi$ by
Proposition~\ref{prop:dict}.  Both basis periods lie in $K_0$.
By \eqref{eq:rec} and \eqref{eq:sw} all the exponential values
defining the coefficients of $S$ and $s_{C,\pit z}$ lie there as
well, and so do all coefficients of $Y$ and $V$.
\end{proof}

\begin{remark}\label{rem:where}
If $z$ is transcendental over $\ki$, Corollary~\ref{cor:discrete} already
gives $\trdeg_FF(\xi)\ge6$, which is Theorem~\ref{thm:A}(i) by
Proposition~\ref{prop:dict}.  The substance of Theorem~\ref{thm:A} lies at
the points of $\Omega$ algebraic over $\ki$, where the discreteness of $K_0$
is used in Section~\ref{sec:spec}.
\end{remark}

\section{Lattices with complex multiplication}
\label{sec:CM}

Let $\Lambda$ be a rank-two lattice with basis $w_1,w_2$ and put
$z_0=w_2/w_1$; then $z_0\notin\ki$, because a discrete rank-two lattice is
spanned by elements linearly independent over $\ki$.  We say $\Lambda$ has
\emph{complex multiplication} (CM) if $\End_{\Ci}(\phi^\Lambda)\ne A$.

\begin{lemma}\label{lem:CM}
\textup{(a)} Every endomorphism $U$ of $\phi^\Lambda$ over $\Ci$ satisfies
$U(e_\Lambda(X))=e_\Lambda(\alpha X)$, where $\alpha$ is its coefficient of
$\tau^0$, and $\alpha\Lambda\subseteq\Lambda$; conversely every $\alpha$
with $\alpha\Lambda\subseteq\Lambda$ arises from a unique endomorphism
$U_\alpha$.  If $\alpha\in k$, then $\alpha\in A$.

\textup{(b)} $\Lambda$ has CM if and only if $[k(z_0):k]=2$; no separability
is required.

\textup{(c)} If $\Lambda$ has CM, then $j(\phi^\Lambda)$ is algebraic over
$k$.

\textup{(d)} Suppose $\Lambda$ has CM, let $\alpha\notin k$ with
$\alpha\Lambda\subseteq\Lambda$, write
$\alpha(w_1,w_2)=(w_1,w_2)B(\theta)$ with $B(t)\in\Mat_2(F[t])$, and let
$K'=k(G,\Delta,\alpha)$.  Then $B_{21}(\theta)\ne0$, and there is
$T(t)\in\Mat_2(K'(t))$, regular at $t=\theta$, with $T(t)Y(t)=Y(t)B(t)$.
The spaces
\[
\cL(t)=\{N\in\Mat_2(\Ci(t)):T(t)N=NB(t)\},\qquad
\cL(\theta)=\{N\in\Mat_2(\Ci):T(\theta)N=NB(\theta)\}
\]
have dimension two, and the linear system defining $\cL(t)$ has rank two at
$t=\theta$.

\textup{(e)} If $\Lambda=\Lambda_z$ with its basis $(\pit,\pit z)$ has CM,
then $\pit$ is algebraic over $k(G,H,E)$.
\end{lemma}

\begin{proof}
(a) $U(e_\Lambda(X))$ and $e_\Lambda(\alpha X)$ are entire $\Fq$-linear
solutions of $f(\theta X)=\phi_\theta(f(X))$ with linear coefficient
$\alpha$; such a solution is unique by coefficient comparison, as in
\eqref{eq:rec}.  Comparing zero sets gives $\alpha\Lambda\subseteq\Lambda$.
Conversely, take $U_0=0$.  If $\alpha\ne0$ and
$\alpha\Lambda\subseteq\Lambda$, multiplication by $\alpha$
identifies $\alpha^{-1}\Lambda/\Lambda$ with $\Lambda/\alpha\Lambda$.
The latter is finite, since the injective map on the free $A$-module
$\Lambda$ has nonzero determinant and its cokernel is killed by that
determinant.  Put
\[
 U_\alpha(X)=\alpha X
 \prod_{0\ne\bar\lambda\in\alpha^{-1}\Lambda/\Lambda}
 \left(1-\frac{X}{e_\Lambda(\lambda)}\right).
\]
The denominators are nonzero and independent of the representatives.
For each such class the product formula and additivity give
\[
 \prod_{\mu\in\Lambda}\left(1-\frac{X}{\lambda+\mu}\right)
 =\frac{e_\Lambda(\lambda-X)}{e_\Lambda(\lambda)}
 =1-\frac{e_\Lambda(X)}{e_\Lambda(\lambda)} .
\]
Grouping the convergent product for $e_\Lambda(\alpha X)$ by these
cosets, with the zero coset contributing $\alpha e_\Lambda(X)$,
gives $U_\alpha(e_\Lambda(X))=e_\Lambda(\alpha X)$
\cite[proof of Proposition~2.3 and Theorem~3.11]{Poo21}.
This identity also holds for $\alpha=0$.  Since $e_\Lambda$ is
surjective, it determines $U_\alpha$ uniquely and makes it
$\Fq$-linear.  Applying it at $aX$ for $a\in A$ gives
$U_\alpha\phi_a=\phi_a U_\alpha$ by the same surjectivity.
Its linear coefficient is $\alpha$.
If $\alpha\in k$ and $\alpha w_1=aw_1+cw_2$ with $a,c\in A$,
then $c=0$ since $z_0\notin k$, and $\alpha=a$.

(b) If $\alpha\notin k$ and $\alpha w_1=aw_1+cw_2$, $\alpha w_2=b_0w_1+d_0w_2$,
then $c\ne0$ and $cz_0^2+(a-d_0)z_0-b_0=0$.  Conversely, if
$cz_0^2+ez_0+f=0$ with $c,e,f\in A$, $c\ne0$, then $\alpha=cz_0$ satisfies
$\alpha w_1=cw_2$ and $\alpha w_2=-fw_1-ew_2$.

(c) After a homothety, $\Delta=1$; put $G_0=G$, so $G_0^{q+1}=j$.  Fix
$\alpha\notin k$ as in (b) and write $U_\alpha=\sum_{n\le n_0}c_n\tau^n$.
The coefficient of $\tau^n$ in $U_\alpha\phi_\theta=\phi_\theta U_\alpha$
gives
$c_n(\theta^{q^n}-\theta)=G_0c_{n-1}^q+c_{n-2}^{q^2}-c_{n-1}G_0^{q^{n-1}}
-c_{n-2}$, so with $c_0=\alpha$ each $c_n$ is a polynomial in $G_0$ with
coefficients in $k(\alpha)$, and the module $\theta+X\tau+\tau^2$ has an
endomorphism with linear coefficient $\alpha$ exactly when the polynomials
$c_{n_0+1}(X)$ and $c_{n_0+2}(X)$ vanish at $X$ (then all later $c_n$
vanish).  If $G_0$ were transcendental over $\kbar$, these polynomials would
be zero, and every module $\theta+X\tau+\tau^2$ would have CM by $\alpha$;
but by (b) every lattice with $z_0$ transcendental over $k$ is without CM.
Hence $G_0$ and $j$ are algebraic over $k(\alpha)$, which is algebraic over
$k$.

(d) $B_{21}(\theta)=c\ne0$ by the proof of (b).  Write
$U_\alpha=\sum_ic_i\tau^i$; its
coefficients lie in $K'$ by the recursion of (c) without the
normalization $\Delta=1$, namely $c_n(\theta^{q^n}-\theta)=Gc_{n-1}^q
+\Delta c_{n-2}^{q^2}-c_{n-1}G^{q^{n-1}}-c_{n-2}\Delta^{q^{n-2}}$,
$c_0=\alpha$.  For every $w$ the first
expression in \eqref{eq:sw} gives $s_{\alpha w}=\sum_ic_i\sigma^i(s_w)$,
and Lemma~\ref{lem:sw}(a) gives
$(s_{\alpha w_1},s_{\alpha w_2})=(s_{w_1},s_{w_2})B(t)$.  Reducing the
$\sigma^i s_w$ by Lemma~\ref{lem:sw}(b) to combinations of $s_w$ and
$\sigma s_w$ with coefficients in $K'(t)$, and applying $\sigma$ (which
fixes $B(t)$) for the second row, we find $R(t)\in\Mat_2(K'(t))$ with
$R(t)S=SB(t)$; then $T=\diag(t-\theta,1)R\,\diag(t-\theta,1)^{-1}$
satisfies $TY=YB$.  As $T=YBY^{-1}$ near $\theta$ and $Y(\theta)=M$ is
invertible (Proposition~\ref{prop:det}), $T$ is regular at $\theta$.  Now
$N\in\cL(t)$ if and only if $Y^{-1}N$ commutes with $B(t)$, and $N\in
\cL(\theta)$ if and only if $M^{-1}N$ commutes with $B(\theta)$.  Both
$B(t)$ and $B(\theta)$ are nonscalar, since their $(2,1)$ entries are
nonzero, and the centralizer of a nonscalar $2\times2$ matrix is spanned
by the matrix and the identity (use a cyclic vector; this holds also for a
single Jordan block).  So both spaces have dimension two and the system has
rank two at $\theta$.

(e) The first column of $TM=MB$ at $t=\theta$ gives
$M_{\cdot2}=B_{21}(\theta)^{-1}(T(\theta)-B_{11}(\theta))M_{\cdot1}$, and
$M_{\cdot1}=-\pit(1,E/H)^{\mathsf T}$ by Proposition~\ref{prop:dict}.  So
$M=-\pit M_0$ with $M_0$ algebraic over $k(G,H,E)$, since $K'$ is (by (c),
$\Delta=-H^{q-1}$, and $[k(\alpha):k]=2$).  Proposition~\ref{prop:det}
gives $H\pit^2\det M_0=-\pit$, so $\pit=-1/(H\det M_0)$.
\end{proof}

\section{The functional degree}
\label{sec:fundeg}

We use one published theorem.

\begin{theorem}[Pink--R\"utsche {\cite[Theorem~0.1]{PR09}}]
\label{thm:PR}
Let $F_0$ be a global function field, $A_0\subset F_0$ the ring of functions
regular away from a fixed place, $K$ a finitely generated field containing
$F_0$, and $\psi$ a Drinfeld $A_0$-module of rank $r$ over $K$ of generic
characteristic.  If $\End_{K^{\mathrm{sep}}}(\psi)=A_0$, then the image of
$\Gal(K^{\mathrm{sep}}/K)$ acting on the torsion of $\psi$ is open in
$\GL_r(\widehat A_0)$, where $\widehat A_0$ is the profinite completion
of $A_0$.
\end{theorem}

We apply it with $r=2$ to a module without CM, where in fact
$\End_{\Ci}(\psi)=A$, and with $r=1$ to a rank-one module, where the
hypothesis on endomorphisms always holds.
For $r=2$ we take $F_0=k$ and $A_0=A$.  For $r=1$ the module is the
Drinfeld $A'$-module $\psi$ of the proof of Proposition~\ref{prop:fundeg}
below, and the hypotheses of Theorem~\ref{thm:PR} hold as follows, whether
or not the quadratic extension $L=k(z_0)$ of $k$ is separable.  We take
$F_0=L$, a finite extension of $k$ and hence a global function field, and
$A_0=A'$, the integral closure of $A$ in $L$; as shown there, $L$ has a
unique place above the place $\infty$ of $k$, and $A'$ is the ring of
functions on $L$ regular away from it.  The module $\psi$ has generic
characteristic: the coefficient of $\tau^0$ in $\psi_{a'}$ is $a'$, because
$e_{\Lambda'}(a'X)=\psi_{a'}(e_{\Lambda'}(X))$ and $e_{\Lambda'}$ has linear
coefficient $1$, so the characteristic map is the inclusion
$A'\subset L\subset K$.  It has rank one, because for $0\ne a'\in A'$,
$q^{\deg_\tau\psi_{a'}}=|\Lambda'/a'\Lambda'|=|A'/a'A'|$.  Finally $\End_{\Ci}(\psi)=A'$: an
endomorphism of $\psi$ is an endomorphism of the rank-two $A$-module
$\psi|_A=\phi^{\Lambda'}$, so by Lemma~\ref{lem:CM}(a) it is determined by
its coefficient $\alpha$ of $\tau^0$, which satisfies
$\alpha\Lambda'\subseteq\Lambda'$; writing $\Lambda'=c\,\mathfrak a$ with
$\mathfrak a$ a fractional $A'$-ideal, $\alpha$ lies in $L$ (it maps a
nonzero element of $\mathfrak a$ into $\mathfrak a\subset L$) and in
$(\mathfrak a:\mathfrak a)=A'$, as $A'$ is a Dedekind domain.  So
$\End_{K^{\mathrm{sep}}}(\psi)=A'$.  In both cases we use only the
projection to the primes above $\theta$, and we use openness, not only
Zariski density: the image then contains a scalar $1+t^a$ for some $a>0$.

\begin{proposition}\label{prop:fundeg}
Let $\Lambda$ be a rank-two lattice with basis $w_1,w_2$, let $\ell\in\Ci$,
and suppose $b=\eC(\ell)$ is not a torsion point of $C$.  Put
\[
\cD(\Lambda,\ell)=\trdeg_{\Ci(t)}\Ci(t)(Y_{11},Y_{21},Y_{12},Y_{22},V).
\]
Then $\cD(\Lambda,\ell)=5$ if $\Lambda$ has no CM, and $\cD(\Lambda,\ell)=3$
if $\Lambda$ has CM.
\end{proposition}

\begin{proof}
\emph{The Galois representation.}  Let $K\subset\Ci$ be a finitely
generated extension of $k$ containing $G$, $\Delta$, $H$ and $b$; in the
CM case enlarge it as described below.  Put
$\Gamma_K=\Gal(K^{\mathrm{sep}}/K)$, acting on series in $t$ coefficientwise.
The coefficients $e_\Lambda(w_i/\theta^{n+1})$ of $s_{w_i}$ are
$\theta^{n+1}$-torsion points of $\phi^\Lambda$, separable over $K$, and the
two compatible systems form a basis of the $\theta$-adic Tate module, which
we identify with $F[[t]]^2$ by $\theta\mapsto t$.  Writing the action of
$\gamma$ on $\phi[\theta^{n+1}]\cong(A/\theta^{n+1})^2$ in this basis and
using Lemma~\ref{lem:sw}(a) and $e_\Lambda(\theta^mw/\theta^{n+1})=0$ for
$m>n$, we get
\begin{equation}\label{eq:gal}
\gamma(Y)=Y\rho(\gamma),\qquad\rho(\gamma)\in\GL_2(F[[t]]),
\end{equation}
since $\gamma$ commutes with $\sigma$ and fixes $\theta$.  Likewise the
coefficients $\eC(\ell/\theta^{n+1})$ of $s_{C,\ell}$ are compatible
Carlitz division points of $b$, and their differences under $\gamma$ are
Carlitz torsion, so
\begin{equation}\label{eq:kummer}
\gamma(V)=V+V_0\kappa(\gamma),\qquad
\gamma(V_0)=\chi(\gamma)V_0,\qquad
\kappa(\gamma\delta)=\kappa(\gamma)+\chi(\gamma)\kappa(\delta),
\end{equation}
with $\kappa(\gamma)\in F[[t]]$ and $\chi$ the Carlitz $\theta$-adic
character.  Applying $\gamma$ to $H\det Y=V_0$ (Proposition~\ref{prop:det})
gives $\chi=\det\rho$.

\emph{The image of $\rho$.}  If $\Lambda$ has no CM, then
$\End_{\Ci}(\phi^\Lambda)=A$, and Theorem~\ref{thm:PR} shows that
$\rho(\Gamma_K)$ is open in $\GL_2(F[[t]])$.  Let $\mathcal{M}$ denote the
four-dimensional space of $2\times2$ matrices.

If $\Lambda$ has CM, let $L=k(z_0)$ and let $A'$ be the integral closure of
$A$ in $L$.  The quadratic polynomial of $z_0$ is irreducible over $\ki$,
because $z_0\notin\ki$, so $L$ has a unique place over the place $\infty$
of $k$ and $A'$ is the ring of functions regular away from it; this holds
whether or not $L/k$ is separable.  The lattice $\Lambda'=A'\Lambda$ contains
$\Lambda$ with finite index and is homothetic to a fractional $A'$-ideal; its
module $\psi$ is a Drinfeld $A'$-module of rank one, and the isogeny
$P(X)=e_{\Lambda'}(e_\Lambda^{-1}(X))$ from $\phi^\Lambda$ to the
restriction $\psi|_A$ is a polynomial.  Enlarge $K$ by $L$, the
coefficients of $\psi_{a'}$ for generators $a'$ of $A'$, the coefficients
of $P$, and those of an endomorphism $U_\alpha$ as in Lemma~\ref{lem:CM}(d).
The rational $\theta$-adic Tate module of $\psi|_A$ is free of rank one over
$A'\otimes_AF((t))\cong\prod_{\mathfrak P\mid\theta}A'_{\mathfrak P}[1/\theta]$.
Indeed, write $\Lambda'=c\,\mathfrak a$ with $\mathfrak a$ a fractional
$A'$-ideal.  Then $\psi[\theta^n]=e_{\Lambda'}(\theta^{-n}\Lambda')$ is
isomorphic, as an $A'$-module through $\psi$, to
$\theta^{-n}\Lambda'/\Lambda'\cong\mathfrak a/\theta^n\mathfrak a$,
compatibly in $n$, so the $\theta$-adic Tate module is
$\varprojlim\nolimits_n\mathfrak a/\theta^n\mathfrak a\cong
\mathfrak a\otimes_{A'}\prod_{\mathfrak P\mid\theta}A'_{\mathfrak P}$.  Each
factor $\mathfrak a\otimes_{A'}A'_{\mathfrak P}$ is free of rank one over the
discrete valuation ring $A'_{\mathfrak P}$, as $\mathfrak a$ is invertible;
now invert $\theta$.  The isogeny $P$ identifies this module
$\Gamma_K$-equivariantly with that of $\phi^\Lambda$.
Theorem~\ref{thm:PR} for $\psi$ shows that the image of $\Gamma_K$ is an
open subgroup of $\prod_{\mathfrak P\mid\theta}(A'_{\mathfrak P})^\times$,
acting by multiplication.  Hence $\rho(\Gamma_K)$ is conjugate to an open
subgroup of the units of a two-dimensional commutative $F((t))$-algebra; as
$\Gamma_K$ commutes with $U_\alpha$, which acts on the Tate module by
$B(t)$, this algebra is $\Cent(B(t))$, and we let $\mathcal{M}$ be this
two-dimensional space of matrices.

In both cases, for every open subgroup $\Gamma'\subseteq\Gamma_K$:
$\rho(\Gamma')$ contains a scalar matrix $\lambda I$ with $\lambda=1+t^a$,
$a>0$; and $\rho(\Gamma')$ is Zariski dense in $\mathcal{M}$ over any field
containing $F((t))$, since an open subset of an $F((t))$-linear space
contains a product of infinite sets in linear coordinates, and a polynomial
vanishing on such a product is zero.

\emph{The Kummer layer.}  On $\ker\rho$ we have $\chi=1$, so $\kappa$ is a
homomorphism there, and $\kappa(\gamma\delta\gamma^{-1})=\chi(\gamma)
\kappa(\delta)$ for $\delta\in\ker\rho$.  We claim $\kappa(\ker\rho)\ne0$.
Otherwise $\kappa$ factors through $\rho(\Gamma_K)$.  Choose $\gamma_0$ with
$\rho(\gamma_0)=\lambda I$; since $\lambda I$ is central,
$\kappa(\gamma_0\gamma)=\kappa(\gamma\gamma_0)$, that is
\[
(\lambda^2-1)\kappa(\gamma)=(\chi(\gamma)-1)\kappa(\gamma_0)
\qquad(\gamma\in\Gamma_K),
\]
and $\lambda^2-1\ne0$, also in characteristic two.  Hence there are $d_0\ge0$
and $r_0\in F[[t]]$ with $t^{d_0}\kappa(\gamma)=(\chi(\gamma)-1)r_0$, and
the series $t^{d_0}s_{C,\ell}-r_0s_{C,\pit}$ is fixed by $\Gamma_K$, so its
coefficients lie in $K$.  For $n>d_0$ its coefficient $y_n$ at $t^{n-1}$
satisfies $C_{\theta^n}(y_n)=C_{\theta^{d_0}}(b)=:c_0$, because the
contribution of $r_0s_{C,\pit}$ is $\theta^n$-torsion.  Let $X$ be a normal
projective model of $K$ over its finite field of constants.  For a prime
divisor $v$ of $X$, if
$v(y)<\min\{0,v(c_0),v(\theta)/(q-1)\}$ then $v(C_\theta(y))=qv(y)<v(y)$,
and by induction $v(C_{\theta^n}(y))<v(c_0)$, so $C_{\theta^n}(y)\ne c_0$.
Hence all $y_n$ lie in the space of sections of one fixed divisor on $X$,
which is finite.  Two of them coincide, $y_n=y_{n'}$ with $n<n'$, and then
$C_{\theta^{n'-n}}(c_0)=c_0$, so $c_0$ and hence $b$ are torsion, a
contradiction.  So $\kappa(\ker\rho)$ is a nonzero additive group stable
under multiplication by the infinite group $\chi(\Gamma_K)\ni\lambda^2$, hence
infinite; and the same holds for $\kappa(\ker\rho\cap\Gamma')$ for every
open $\Gamma'$, which has finite index in $\ker\rho$.

\emph{From the orbit to the functions.}  Suppose
$P\in\Ci(t)[X_{11},X_{21},X_{12},X_{22},X_5]$ is nonzero and
$P(Y,V)=0$.  The relations with prescribed monomial support and bounded
degree in $t$ form the solution space of a linear system with coefficients in
$K^{\mathrm{sep}}$ (the coefficients of the series involved) and finitely
many unknowns; such a solution space is spanned by its $K^{\mathrm{sep}}$-points.
So we may take $P$ with coefficients in $K^{\mathrm{sep}}[t]$, fixed by an
open subgroup $\Gamma'$.  For $\gamma\in\Gamma'$ and $\delta\in
\ker\rho\cap\Gamma'$, \eqref{eq:gal} and \eqref{eq:kummer} give
$P(Y\rho(\gamma),V+V_0(\kappa(\gamma)+\chi(\gamma)\kappa(\delta)))=0$.  As
$\kappa(\delta)$ takes infinitely many values and $V_0\ne0$,
$P(Y\rho(\gamma),X_5)=0$ as a polynomial in $X_5$; by density,
$P(YN,X_5)=0$ for all $N\in\mathcal{M}$.  If $\Lambda$ has no CM,
$Y\mathcal{M}$ is the whole matrix space ($Y$ is invertible), so $P=0$.  If
$\Lambda$ has CM, $Y\mathcal{M}=\cL(t)$ by Lemma~\ref{lem:CM}(d); choosing
two matrix coordinates that restrict to an isomorphism on $\cL(t)$, no
nonzero polynomial in these two coordinates and $X_5$ vanishes on
$\cL(t)\times\Aff^1$.  Hence $\cD\ge5$, respectively $\cD\ge3$.  The bound
$\cD\le5$ is trivial, and in the CM case $Y\in\cL(t)$ (take $N=I$) gives two
independent linear relations among the $Y_{ij}$ over $\Ci(t)$, so $\cD\le3$.
\end{proof}

\begin{lemma}\label{lem:nontors}
For $z\in\Omega$, $b(z)=\eC(\pit z)$ is not Carlitz torsion, and it has a
neighbourhood in $\Ci$ containing no Carlitz torsion.
\end{lemma}

\begin{proof}
If $\eC(\pit az)=0$ for some $a\ne0$, then $az\in A$ and $z\in k$.  All
Carlitz torsion lies in $\eC(\pit\ki)$, which is compact because
$\ki=A+\theta^{-1}F[[1/\theta]]$, and $\eC(\pit z)=\eC(\pit z_1)$ with
$z_1\in\ki$ would give $z-z_1\in A$.
\end{proof}

\section{Specialization of affine Frobenius systems}
\label{sec:spec}

Let $\cG$ be the completion of $\Ci(t)$ for the Gauss norm, with the
extension of $\sigma$; then $\sigma$ is an automorphism of $\cG$ and
$\|\sigma x\|=\|x\|^q$.  We fix an extension of the norm to an algebraic
closure of $\cG$, and use the scales of Section~\ref{subsec:scales}.  A tuple
$\mathbf b$ of fixed length in $\Ci$ or in $\cG$ is \emph{independent at the
scales} if there is no sequence of nonzero polynomials $P_n$ over $F$ of
moderate degree with $|P_n(\mathbf b)|$ negligible.  Such a tuple is
algebraically independent over $F$.  The element $\theta$ is independent at
the scales, since $|P(\theta)|=q^{\deg P}\ge1$ for $0\ne P\in F[X]$; and if
$\mathbf b$ in $\Ci$ is independent at the scales, so is $(\mathbf b,t)$ in
$\cG$, because the Gauss norm of a polynomial in $t$ is the maximum of the
absolute values of its coefficients.

\subsection{The statement}
Let $\nu\ge1$, let $x$ be a tuple of variables, and let
$A(x,t)\in\Mat_\nu(F(x,t))$ and $a(x,t)\in F(x,t)^\nu$.  For a tuple $v$ in
$\Ci$ at which they are defined put
$C_{\rm aff}(v,t)=\begin{pmatrix}A(v,t)&a(v,t)\\0&1\end{pmatrix}$.  Let $s$
be a tuple in $\Ci$ with $\theta$ among its coordinates such that $A(s,t)$
is defined and invertible over $\Ci(t)$, let $f_s\in\cG^\nu$ satisfy
\[
\sigma f_s=A(s,t)f_s+a(s,t),
\]
and let $y(x)$ be a tuple of rational functions over $F$, defined at $s$.
Write $\theta_j=\theta^{1/q^j}$.  We assume:

\begin{enumerate}[label=\textup{(\Alph*)}]
\item[(G)] \emph{Good orbit.}  The entries of $A$ and $a$ have a common
denominator $\mathfrak d(x,t)$ with $\mathfrak d(s^{[q^j]},\theta)\ne0$ for
all $j\ge0$; the coordinates of $f_s$ are analytic on the disc $|t|\le q$;
and $f_s(\theta)=y(s)$.
\item[(D)] \emph{Discreteness.}  The coordinates of $s$ and the coefficients
of the coordinates of $f_s$ lie in a finite extension $K_0$ of $\ki$.
\item[(R)] \emph{Rapid approximation.}  There are $c>0$, $L_0$ and $j_0$
and, for $L\ge L_0$, a vector $g_L$ and a polynomial $d_L$ over $K_0$ of
degrees $O(L)$ in $t$, with $\|d_L\|=1$ and $|d_L(\theta_j)|=1$ for
$j\ge j_0$, such that for all $L\ge L_0$ and all $j\ge j_0$
\[
\|d_Lf_s-g_L\|\le\exp(-q^{cL}),\qquad
|d_L(\theta_j)f_s(\theta_j)-g_L(\theta_j)|\le\exp(-q^{cL}).
\]
\item[(C)] \emph{Nearby solutions.}  There are a neighbourhood of $s$ and
constants $c_5,\alpha>0$ such that for every tuple $v$ in it with the same
$\theta$-coordinate, $A(v,t)$ and $a(v,t)$ are defined and there is
$f_v\in\cG^\nu$ with $\sigma f_v=A(v,t)f_v+a(v,t)$ and
$\|f_v-f_s\|\le c_5|v-s|^\alpha$.
\end{enumerate}

\begin{proposition}\label{prop:spec}
Assume \textup{(G)}, \textup{(D)}, \textup{(R)}, \textup{(C)}, and put
$d=\trdeg_FF(s)$.  Choose a subtuple $U$ of $s$ containing $\theta$, of
maximal size $e$ among those independent at the scales, and a set $J$ of
coordinate indices of maximal size $m$ such that
$(U,t,(f_{s,j})_{j\in J})$ is independent at the scales in $\cG$.  Then
$1\le e\le d$ and $m\le e-1$, and there are tuples $v=v_n$, with $U$ and the
$\theta$-coordinate unchanged, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v-s$ is negligible, $\trdeg_FF(v)=e$, and every polynomial relation
over $F$ satisfied by $s$ is satisfied by $v$;
\item $\trdeg_{\Ci(t)}\Ci(t)(f_v)\le m$;
\item for every sequence of polynomials $P_n$ over $F$ of moderate degree,
if $\|P_n(v,t,f_v)\|$ is negligible then $P_n(v,t,f_v)=0$.
\end{enumerate}
If $e=d$ one may take $v=s$; in that case
\begin{equation}\label{eq:dimineq}
d\ \ge\ 1+\trdeg_{\Ci(t)}\Ci(t)(f_s).
\end{equation}
\end{proposition}

\subsection{Algebraic replacement}

\begin{lemma}\label{lem:repl}
Let $\mathbf b$ be a tuple of fixed length, of bounded size and independent
at the scales, in $\Ci$ or $\cG$.  Let $z=(z_1,\dots,z_a)$, $a$ fixed, where
$z_i$ is a root of $P_i(\mathbf b,X)=\sum_{j\le d_i}p_{ij}(\mathbf b)X^j$,
with $p_{ij}$ polynomials over $F$ of moderate degree and
$p_{i,d_i}(\mathbf b)\ne0$.  Then every nonzero value $Q(\mathbf b,z)$ of a
polynomial $Q$ over $F$ of moderate degree has reciprocal of bounded size,
uniformly over families of such $Q$ with a common moderate degree bound.
\end{lemma}

\begin{proof}
Let $h$ bound the degrees of the $P_i$, put $\lambda_i=p_{i,d_i}$ and
$\lambda=\prod\lambda_i$, and consider the finite free algebra
$\cA=F(\mathbf b)[X_1,\dots,X_a]/(P_i/\lambda_i)$ with its monomial basis of
size $d_*\le h^a$.  Multiplication by $X_i$ has a matrix with denominator
$\lambda$ and numerators of degree at most $ah$ in $\mathbf b$, so
multiplication by $Q$ of degree $D_Q$ has a matrix $N/\lambda^{D_Q}$ with
$\deg_{\mathbf b}N\le(ah+1)D_Q$.  The roots $z$ define a homomorphism from
$\cA$ to a field, so $c=Q(\mathbf b,z)$ is a root of
$\det(X\lambda^{D_Q}I-N)\in F[\mathbf b,X]$, a nonzero polynomial of degree
at most $d_*((ah+1)D_Q+1)$, which is moderate.  If $c\ne0$, remove the
largest power of $X$; the constant coefficient $c_0$ that remains is a
nonzero polynomial in $\mathbf b$ of moderate degree, hence not negligible,
and all coefficients $c_i$ have bounded size.  The bound
$|c|^{-1}\le\max(1,\max_i|c_i/c_0|)$ for a root of $\sum c_iX^i$ with
$c_0\ne0$ gives the assertion.  Uniformity follows by choosing a violating
$Q$ at each index of a set in $\cU$.
\end{proof}

In particular, a negligible value of moderate complexity at such a tuple is
exactly zero.

\subsection{Numerical and functional replacements}
\label{subsec:repl}
Let $U$, $e$, $J$, $m$ be as in Proposition~\ref{prop:spec}.  For each
coordinate $s_i$ of $s$ outside $U$, maximality gives nonzero
$P_{i,n}(U,X)$ over $F$ of moderate degree with $|P_{i,n}(U,s_i)|$
negligible.  Its leading coefficient in $X$ is a nonzero polynomial in $U$,
hence not negligible, so $P_{i,n}$ has positive degree in $X$, and factoring
it over $\Ci$ shows that one of its roots $v_i$ satisfies
$|v_i-s_i|\le(|P_{i,n}(U,s_i)|/|\lambda_{i,n}(U)|)^{1/\deg}$, which is
negligible.  Keeping $U$, this defines $v$ with $v-s$ negligible and
$\trdeg_FF(v)=e$.  A fixed relation of $s$ takes a negligible value at $v$,
which vanishes by Lemma~\ref{lem:repl}; as the ideal of relations of $s$ is
finitely generated, (a) holds.  If $e=d$, every coordinate of $s$ is
algebraic over $F(U)$, and using fixed equations and the coordinates of $s$
themselves we may take $v=s$.

Likewise, for $i\notin J$ maximality gives nonzero $P_{i,n}(U,t,X_J,Z)$ of
moderate degree with negligible value at $(U,t,f_{s,J},f_{s,i})$; its
leading coefficient in $Z$ is not negligible there, and a root
$\widetilde y_i$ in an algebraic closure of $\cG$ is negligibly close to
$f_{s,i}$.  Put $\widetilde y_j=f_{s,j}$ for $j\in J$.  Then
Lemma~\ref{lem:repl} applies to the tuple $(v,t,\widetilde y)$ over the base
$(U,t,X)$, $X=f_{s,J}$, which is independent at the scales and of bounded
size.

\subsection{A basis of bounded complexity for truncated equation spaces}

\begin{proposition}\label{prop:basis}
Let $\mathbf B=(B_1,\dots,B_b)$ and $X=(X_1,\dots,X_\mu)$ be algebraically
independent over $F$, put $K=F(\mathbf B,X)$, and let $z_1,\dots,z_a$ be
algebraic over $K$, each a root of a polynomial of degree at most $h\ge2$
over $F[\mathbf B,X]$ with nonzero leading coefficient; among them let
$v_1,\dots,v_c$ have equations over $F[\mathbf B]$, and let
$y_1,\dots,y_\nu$ be distinguished.  The numbers $a,b,c,\mu,\nu$ are fixed.
Let $R$ be a power of $q$ with $h\le R<qh$.  Put
$L=F(\mathbf B,v_1^R,\dots,v_c^R)$ and $Z_*=(y_1^R,\dots,y_\nu^R)$.  For
$D\ge0$ the $L$-space
\[
\cI_D=\{P\in L[Z_1,\dots,Z_\nu]:\deg P\le D,\ P(Z_*)=0\}
\]
has a basis whose coefficients are rational functions of
$\mathbf B,v^R$ over $F$ with numerators and denominators of degree bounded
by a polynomial in $h$ and $D+1$ depending only on $a,b,\mu,\nu$.  If the
fields are embedded in a valued field, the basis can be normalized to
contain an identity block, with all coefficients of norm at most one.
\end{proposition}

\begin{proof}
\emph{Separability.}  Each $z_i$ has minimal polynomial
$g_i(X^{p^{a_i}})$ with $g_i$ separable and $p^{a_i}\le h\le R$; since $R$
is a power of $p$, $\zeta_i:=z_i^R$ is separable over $K$, and
$E=K(\zeta_1,\dots,\zeta_a)$ is a finite separable extension of degree at
most $h^a$.  Raising the equation of $z_i$ to the $R$-th power (an ordinary
power) gives an equation for $\zeta_i$ of degree at most $h$ in the new
variable with coefficients $p_{ij}^R$ of degree at most $H:=Rh$.

\emph{Monomial bases.}  Choose a monomial basis $b_1,\dots,b_{d}$ of $E/K$
and a monomial basis $e_1,\dots,e_l$ of $L/F(\mathbf B)$ in the $\zeta_i$,
with exponents less than $h$; so $d,l\le h^a$.  We must express the
$W\le h^a\binom{D+\nu}{\nu}$ elements $w_{i,\alpha}=e_iZ_*^\alpha$,
$|\alpha|\le D$, in the basis $(b_j)$.

\emph{Integral traces.}  Let $\lambda\in F[\mathbf B,X]$ be the product of
the leading coefficients, of degree at most $aH$.  Each $\lambda\zeta_i$ is
integral over $F[\mathbf B,X]$, so $\lambda^Su$ is integral for every
monomial $u$ of degree at most $S:=2ah+D+1$ in the $\zeta_i$.  Hence the
entries of $\mathsf T=(\lambda^S\Tr_{E/K}(b_jb_{j'}))$ and of
$\mathsf T^{(i,\alpha)}=(\lambda^S\Tr_{E/K}(b_jw_{i,\alpha}))_j$ are
integral over $F[\mathbf B,X]$ and lie in $K$, hence lie in $F[\mathbf B,X]$,
which is integrally closed.

\emph{Degrees.}  On $K$ the function $v_\infty(P/P')=\deg P'-\deg P$ is a
valuation.  Every conjugate of $\zeta_i$ has $v_\infty\ge-H$, since
otherwise the leading term of its monic equation would strictly dominate.
So every conjugate of the integral elements above has $v_\infty\ge-(a+1)HS$,
and the entries of $\mathsf T$, $\mathsf T^{(i,\alpha)}$ are polynomials of
degree at most $(a+1)HS$.

\emph{Cramer.}  As $E/K$ is separable, the trace form is nondegenerate, so
$\det\mathsf T\ne0$ (also when $p$ divides $[E:K]$).  The coordinates
$w_{i,\alpha}=\sum_jc_{j,i,\alpha}b_j$ solve
$\mathsf T(c_{j,i,\alpha})_j=\mathsf T^{(i,\alpha)}$, and Cramer's rule gives
them with common denominator $\det\mathsf T$ and numerators and
denominators of degree at most $T_0:=h^a(a+1)HS$.

\emph{Linear algebra over $F(\mathbf B)$.}  Write
$P=\sum_{|\alpha|\le D}(\sum_i c_{i,\alpha}e_i)Z^\alpha$ with
$c_{i,\alpha}\in F(\mathbf B)$.  Then $P(Z_*)=0$ if and only if
$\sum_{i,\alpha}c_{i,\alpha}c_{j,i,\alpha}=0$ for all $j$.  After clearing
$\det\mathsf T$ these are equations with coefficients in $F[\mathbf B,X]$
of degree at most $T_0$, and since $X$ is algebraically independent over
$F(\mathbf B)$ they are equivalent to the vanishing of the coefficient of
every monomial in $X$: a linear system over $F[\mathbf B]$ with at most
$h^a\binom{T_0+\mu}{\mu}$ rows, at most $W$ columns and entries of degree
at most $T_0$.  Cramer's rule applied to a maximal nonzero minor gives a
basis of the solution space over $F(\mathbf B)$ with numerators and denominators of degree
at most $WT_0$; combined with the $e_i$ it spans $\cI_D$ over $L$, and we
select an $L$-basis.  All bounds are polynomial in $h$ and $D+1$.

\emph{Normalization.}  Arrange the basis as the rows of a matrix $\mathsf P$
of rank $s_0$, choose an $s_0\times s_0$ minor of largest norm with column
selection $\mathsf J$, and replace $\mathsf P$ by $(\mathsf P\mathsf
J)^{-1}\mathsf P$.  Its entries are ratios of minors, of norm at most one,
and $\mathsf P\mathsf J=I$; the degree bounds multiply by at most $s_0$.
\end{proof}

\subsection{The transfer}

\begin{lemma}\label{lem:transfer}
In the situation of Section~\ref{subsec:repl}, with $v$ the numerical
replacement and $f_v$ as in \textup{(C)}: if $P_n$ over $F$ has moderate
degree and $P_n(v,t,\widetilde y)=0$, then $P_n(v,t,f_v)=0$.  Consequently
assertion \textup{(c)} of Proposition~\ref{prop:spec} holds.
\end{lemma}

\begin{proof}
Let $h$ be a moderate bound for the degrees of the equations of the
replacements, let $R$ be the power of $q$ of Proposition~\ref{prop:basis},
and apply that proposition with $\mathbf B=(U,t)$, $X=f_{s,J}$,
$L=F(U,t,v^{[R]})$ and $Z_*=\widetilde y^{[R]}$.  Since $\sigma$ fixes $t$
and raises the numerical coordinates to the $q$-th power,
$\sigma(L)\subseteq L$.  Let $D$ be moderate and let $\mathsf P$ be the
normalized basis matrix of $\cI_D$.

For an invertible $r\times r$ matrix $C_1$ let $S_D(C_1)$ be the matrix of
the substitution $Z\mapsto C_1Z$ on the monomials of degree $D$ in $r$
variables; then $S_D(C_1C_2)=S_D(C_1)S_D(C_2)$ and
$\|S_D(C_1)\|\le\max(1,\|C_1\|)^D$.  Put
$C_D=S_D(C_{\rm aff}(v,t)^{[R]})$ and let $\mathsf w$ be the vector of
monomials of degree $D$ in $(f_v^{[R]},1)$.  Because $R$ is a power of $q$,
entrywise $R$-th powers are multiplicative and $\sigma\mathsf w=C_D\mathsf w$.

\emph{The basis equations are nearly satisfied.}  As $f_v-f_s$ and
$f_s-\widetilde y$ are negligible and all quantities have bounded size,
$\delta:=\mathsf P\mathsf w$ is negligible.

\emph{The transformed rows lie in $\cI_D$.}  The rows of
$\sigma(\mathsf P)C_D$, evaluated at $f_v^{[R]}$, give
$\sigma(\mathsf P)\sigma(\mathsf w)=\sigma(\delta)$, which is negligible
since $\|\sigma\delta\|=\|\delta\|^q$; evaluated at $Z_*$ they differ by a
negligible amount.  Their coefficients are rational functions of moderate
degree in $(U,t,v)$ with nonzero denominators, so after clearing
denominators these values are moderate polynomial values at
$(v,t,\widetilde y)$; by Lemma~\ref{lem:repl} they vanish.  The rows of
$\sigma(\mathsf P)C_D$ are $L$-linearly independent, because $\sigma$
preserves a nonzero maximal minor and $C_D$ is invertible.  Hence
$\sigma(\mathsf P)C_D=B_0\mathsf P$ with $B_0$ invertible over $L$.

\emph{Contraction.}  Since $\mathsf J$ is a $0$--$1$ matrix,
$\sigma(\mathsf P)\mathsf J=\sigma(\mathsf P\mathsf J)=I$; multiplying
$\sigma(\mathsf P)C_D=B_0\mathsf P$ on the right by $C_D^{-1}\mathsf J$
gives $B_0^{-1}=\mathsf PC_D^{-1}\mathsf J$, so
$\|B_0^{-1}\|\le\|C_D^{-1}\|\le c_0^{RD}$, where $c_0\ge1$ bounds the Gauss
norms of $C_{\rm aff}(v,t)^{-1}$ uniformly near $s$.  From
$\sigma\delta=\sigma(\mathsf P)C_D\mathsf w=B_0\delta$ we get
$\|\delta\|\le c_0^{RD}\|\delta\|^q$, so either $\delta=0$ or
$\|\delta\|\ge c_0^{-RD/(q-1)}$, which is not negligible.  Hence $\delta=0$:
every element of $\cI_D$ vanishes at $f_v^{[R]}$.

\emph{Conclusion.}  If $P_n(v,t,\widetilde y)=0$, then, as $R$ is a power of
$q$ and $P_n$ has coefficients in $F$, $P_n(v,t,Y)^R=P_n(v^{[R]},t^R,Y^{[R]})$
is a polynomial in $Z=Y^{[R]}$ with coefficients in $L$ vanishing at $Z_*$.
Taking $D$ at least its degree, it lies in $\cI_D$, so
$P_n(v,t,f_v)^R=0$ and $P_n(v,t,f_v)=0$.  For (c): if
$\|P_n(v,t,f_v)\|$ is negligible, so is $\|P_n(v,t,\widetilde y)\|$, which
then vanishes by Lemma~\ref{lem:repl}, and the first part applies.
\end{proof}

\subsection{The dimension count}

\begin{lemma}\label{lem:count}
In the situation of Proposition~\ref{prop:spec}, $e+1+m\le 2e$.
\end{lemma}

\begin{proof}
Consider the rational map $\cF(x,t,Y)=(x^{[q]},t,A(x,t)Y+a(x,t))$ and the
starting point $\iota(x)=(x,\theta,y(x))$, where the middle entry is the
$\theta$-coordinate of $x$.
Multiplied by $\mathfrak d(s,t)$, the identity $\sigma f_s=A(s,t)f_s+a(s,t)$
is an identity between functions analytic on $|t|\le q$ which holds on
$|t|\le1$, hence on $|t|\le q$; as $\mathfrak d(s,\theta_j)\ne0$ by (G), it
may be evaluated at $t=\theta_j$.
By (G) and $(\sigma f)(\theta_j)=
f(\theta_{j+1})^{[q]}$, induction on $N$ gives
\begin{equation}\label{eq:orbit}
\bigl(\cF^N(\iota(s))\bigr)^{[1/q^N]}=\bigl(s,\theta_N,f_s(\theta_N)\bigr).
\end{equation}
The iterates $\cF^N(\iota(x))$ are rational in $x$ with numerators and a
common denominator of degree at most $c_6q^N$, the denominator being a
product of $\mathfrak d(x^{[q^j]},\theta)$, $j<N$, and of the denominator
of $y$.  At $s$ it is nonzero by (G), and its reciprocal has logarithmic size
$O(q^N)$: writing $\mathfrak d(s,t)=\sum\mathfrak d_it^i$, for large $j$ a
term of largest norm and largest index among those dominates at
$t=\theta_j$, so $\log^+|\mathfrak d(s,\theta_j)|^{-1}=O(1)$, and
$\mathfrak d(s^{[q^j]},\theta)=\mathfrak d(s,\theta_j)^{q^j}$.

Suppose $w:=e+1+m>2e$, choose $0<\delta<1$ with $(1-\delta)w>(2-\delta)e$,
and put $N=Bn$ and $M=\lfloor q^{(1-\delta)N}\rfloor$ with $B$ fixed below.
The iterate $\cF^N(\iota(v))$ is defined: its common denominator is a
polynomial over $F$ of degree $O(q^N)$, which is of bounded size, and its
value at $s$ is nonzero with reciprocal of bounded size; as $v-s$ is
negligible, its value at $v$ differs from that at $s$ by a negligible amount,
so it is nonzero.
Select the $w$ coordinates of $\cF^N(\iota(v))$ corresponding to $U$, $t$ and
$f_J$, and consider their monomials of degree at most $M$; there are
$\binom{M+w}{w}$ of them.  After multiplication by the $M$-th power of the
common denominator each is a polynomial over $F$ of degree at most
$c_7Mq^N$ in $v$.  The coordinates of $v$ outside $U$ satisfy equations of
degree at most $h_v\le q^{C_vn}$ over $F[U]$; reducing by these equations
as in Lemma~\ref{lem:repl}, the $F$-span of these values has dimension at
most
\[
h_v^{a_1}\binom{(a_1h_v+1)c_7Mq^N+e}{e}\le q^{C_0n}(Mq^N)^e,
\]
with $a_1$ the number of coordinates outside $U$ and $C_0$ independent of
$B$.  Choose $B$ with $B((1-\delta)w-(2-\delta)e)>C_0$.  Then for large $n$
the number of monomials exceeds this dimension, and there is a nonzero
polynomial $P_n$ over $F$ in $w$ variables, of degree at most $M$, vanishing
at the selected coordinates of $\cF^N(\iota(v))$.  Since $v-s$ is negligible
and the degrees and the reciprocal of the denominator at $s$ have bounded
size, its value at the selected coordinates of $\cF^N(\iota(s))$ is
negligible; taking $q^N$-th roots and using \eqref{eq:orbit} and that $P_n$
has coefficients in $F$,
\[
|P_n(U,\theta_N,f_{s,J}(\theta_N))|\ \text{is negligible}.
\]
Now take $L=n^2$ in (R) and put
$R_n(t)=d_L(t)^MP_n(U,t,g_{L,J}(t)/d_L(t))\in K_0[t]$, of degree
$O(M(L+1))=o(q^N)$.  By (R) and $|d_L(\theta_N)|=1$, $|R_n(\theta_N)|$ is
negligible.  Let $e_0$ be the ramification index of $K_0/\ki$, so that the
valuations of nonzero elements of $K_0$, normalized by $\ord\theta=-1$, lie
in $e_0^{-1}\mathbb Z$.  For two nonzero coefficients $r_i$, $r_{i'}$ of
$R_n$ with $i\ne i'$, equality of $\ord(r_i\theta_N^i)$ and
$\ord(r_{i'}\theta_N^{i'})$ would give
$\ord r_i-\ord r_{i'}=(i-i')/q^N$, a nonzero number of absolute value less
than $1/e_0$ for large $n$, which is impossible.  So no cancellation occurs
in $R_n(\theta_N)$, and since $|\theta_N|>1$,
\[
\|R_n\|\le|R_n(\theta_N)| .
\]
Thus $\|R_n\|$ is negligible; dividing by $\|d_L\|^M=1$ and replacing
$g_{L,J}/d_L$ by $f_{s,J}$ with the first estimate of (R), we find that
$\|P_n(U,t,f_{s,J})\|$ is negligible, contradicting the independence of
$(U,t,f_{s,J})$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:spec}}
Assertion (a) was proved in Section~\ref{subsec:repl}, and (c) in
Lemma~\ref{lem:transfer}.  For (b), let $i\notin J$ and let $P_{i,n}$ be the
polynomial of Section~\ref{subsec:repl}.  As $f_v-f_s$ is negligible,
$\|P_{i,n}(U,t,f_{v,J},f_{v,i})\|$ is negligible, hence zero by (c), while
its leading coefficient in the last variable stays nonzero.  So $f_{v,i}$ is
algebraic over $\Ci(t)(f_{v,J})$ and $\trdeg\le m$.  Lemma~\ref{lem:count}
gives $m\le e-1$, and $e\ge1$ because $\theta\in U$.  If $e=d$, take $v=s$;
then (b) and $m\le e-1=d-1$ give \eqref{eq:dimineq}.  \qed

\section{Proof of Theorem~\ref{thm:A}}
\label{sec:proofA}

\subsection{The modular packet as an affine system}
\label{subsec:packetaff}
Let $x=(x_\theta,x_G,x_H,x_b,x_{11},x_{12},x_{21},x_{22})$ be variables, put
$x_\Delta=-x_H^{q-1}$, and let $A(x,t)$ be the block diagonal matrix with
blocks $A_2(x_G,x_\Delta)$, $A_2(x_G,x_\Delta)$ (the matrix of
\eqref{eq:sigmaY} with $\theta$ replaced by $x_\theta$) and
$(t-x_\theta^q)$, and $a(x,t)=(0,0,0,0,(t-x_\theta^q)x_b)$.  Put
$y(x)=(x_{11},x_{21},x_{12},x_{22},x_{12})$.  For $z\in\Omega$ let $\xi$ be
the tuple of Proposition~\ref{prop:dict} and
\[
f_\xi=(Y_{11},Y_{21},Y_{12},Y_{22},V),
\]
built from $\Lambda_z$, its basis $(\pit,\pit z)$ and $\ell=\pit z$.  By
\eqref{eq:sigmaY} and \eqref{eq:V}, $\sigma f_\xi=A(\xi,t)f_\xi+a(\xi,t)$,
and $f_\xi(\theta)=y(\xi)$ because $V(\theta)=-\pit z=M_{12}$.  We verify
the hypotheses of Proposition~\ref{prop:spec} for $s=\xi$, assuming
$\trdeg_FF(\xi)\le5$.

\emph{(G).}  A common denominator is $\mathfrak d=x_H^{q-1}$, and
$\mathfrak d(\xi^{[q^j]},\theta)=H^{(q-1)q^j}\ne0$.  The matrix $A(\xi,t)$ has
determinant $(t-\theta^q)^3/\Delta^2\ne0$.  The entries of $f_\xi$ are
analytic on $|t|\le q$ (Section~\ref{sec:packet}).

\emph{(D).}  This is Corollary~\ref{cor:discrete}.

\emph{(R).}  Write $\log$ for $\log_q$ and $a_i=q^{-i}\log|\alpha_i|$
($-\infty$ if $\alpha_i=0$).  As $|\theta^{q^i}-\theta|=q^{q^i}$,
\eqref{eq:rec} gives $a_i\le\max(a_{i-1},a_{i-2})-1+c_8q^{-i}$ with
$c_8=\max(\log^+|G|,\log^+|\Delta|)$; for $b_i=a_i+i/2$ this reads
$b_i\le\max(b_{i-1},b_{i-2})+c_8q^{-i}$, so
\[
a_i\le C_9-i/2\qquad(i\ge0),
\]
uniformly for $(G,\Delta)$ in a bounded neighbourhood.  Truncate the second
expression in \eqref{eq:sw} for the entries of $Y$ and for $V$ after the
terms with poles at $\theta^{q},\dots,\theta^{q^L}$, and put
$d_L=\prod_{i=1}^L(1-t/\theta^{q^i})$.  Then $\|d_L\|=1$ and
$|d_L(\theta_j)|=1$ for all $j\ge0$, $d_Lf_\xi$ is approximated by
polynomials $g_L$ over $K_0$ of degree $O(L)$, and the omitted terms have
absolute value at most $q^{q^i(C_9+\log^+|w|+1-i/2)}$ on $|t|\le q$, which
for $i>L\ge L_0:=2(C_9+\max_w\log^+|w|)+4$ is at most
$q^{-q^i}\le q^{-q^{L+1}}$; by the ultrametric inequality the omitted
part has absolute value at most $q^{-q^{L+1}}\le\exp(-q^{L})$ on
$|t|\le q$, so (R) holds with $c=1$.  This holds for all $j\ge0$.

\emph{(C).}  For $v=(\theta,G',H',b',M')$ near $\xi$, let $\phi'$ be the
module $\theta+G'\tau+\Delta'\tau^2$ with $\Delta'=-H'^{q-1}$.  Its
exponential depends analytically on $(G',\Delta')$, uniformly on bounded
discs, by \eqref{eq:rec} and the bound on $a_i$.  The zeros $\pit,\pit z$ of $e_\Lambda$ are simple, so there
are analytic choices $w_1',w_2'$ of nearby zeros of $e_{\phi'}$.
The two points $e_{\phi'}(w_i'/\theta)$ remain independent over
$F$, since the finitely many nontrivial combinations are nonzero
at the original parameter.  They form a basis of $\phi'[\theta]$,
which has $q^2$ elements.  In particular the $w_i'$ are
$A$-independent, since dividing any nontrivial relation by the
largest power of $\theta$ common to its coefficients and applying
$e_{\phi'}$ after division by $\theta$ would contradict this basis
property.

Fix $R\in|\Ci^\times|$ larger than both original period norms,
and shrink the parameter neighbourhood so that $|w_i'|<R$.
On $|X|\le R$ the rescaled series for $e_{\phi'}$ is arbitrarily
close in Gauss norm to that for $e_\Lambda$, by the uniform
coefficient bound above.  A perturbation smaller than the latter
norm preserves all indices attaining it.  Thus preparation gives
the same number of zeros counted with multiplicity.  The finitely
many zeros $a_1\pit+a_2\pit z$ there are simple, and their
deformations $a_1w_1'+a_2w_2'$ remain distinct and in the disc
after shrinking once more.  These exhaust its zeros.
For any period $w$ outside the disc, express $e_{\phi'}(w/\theta)$
in the torsion basis.  Subtracting the corresponding $F$-combination
of $w_i'$ from $w$ and dividing by $\theta$ gives a period of
norm $|w|/q$.  Repeating reaches the disc, proving that the
$w_i'$ generate the period lattice $\Lambda'$.  As $\eC'=1$, there is an
analytic local inverse $\ell_{b'}$ of $\eC$ near $\ell$ with
$\eC(\ell_{b'})=b'$.  Define $f_v=(Y',V')$ from $\phi'$, $(w_1',w_2')$ and
$\ell_{b'}$.  Then $\sigma f_v=A(v,t)f_v+a(v,t)$ (the coordinates $M'$ do not
enter $A$).

We show that, on a sufficiently small neighbourhood of $\xi$,
\begin{equation}\label{eq:lipschitz}
\sup_{|t|\le q}|f_v(t)-f_\xi(t)|\ \le\ C_{10}\,|v-\xi| ,
\end{equation}
where $|v-\xi|$ is the largest absolute value of a coordinate difference.
The entries of $f_v-f_\xi$ lie in the Tate algebra $\Ci\langle t\rangle$,
whose Gauss norm is the supremum on $|t|\le1$, and $|\theta|=q$; so
\eqref{eq:lipschitz} gives both $\|f_v-f_\xi\|\le C_{10}|v-\xi|$, which is
(C) with $\alpha=1$, and $|f_v(\theta)-f_\xi(\theta)|\le C_{10}|v-\xi|$.

\emph{The inputs are Lipschitz.}  Fix $\rho_0\in|\Ci^\times|$ with
$0<\rho_0\le1$ such that the closed polydisc $\cP_0$ of radius $\rho_0$
about $(G,\Delta)$ lies in the neighbourhood on which the bound $a_i\le
C_9-i/2$ of (R) holds, and contains no point with $\Delta'=0$.  Each
$\alpha_i$ is a polynomial in $(G',\Delta')$ over $k$, of supremum at most
$q^{q^i(C_9-i/2)}$ on $\cP_0$.  Expand $\alpha_i$ about $(G,\Delta)$.  Over
the algebraically closed field $\Ci$ the supremum on $\cP_0$ is the Gauss
norm of this expansion, so a coefficient of a monomial of degree $\kappa\ge1$
has absolute value at most $q^{q^i(C_9-i/2)}\rho_0^{-\kappa}$, and for
$(G',\Delta')\in\cP_0$
\[
|\alpha_i(G',\Delta')-\alpha_i(G,\Delta)|\ \le\
\rho_0^{-1}q^{q^i(C_9-i/2)}\,|(G',\Delta')-(G,\Delta)| .
\]
Moreover $|\Delta'-\Delta|=|H'^{q-1}-H^{q-1}|\le|H'-H|\max(|H|,|H'|)^{q-2}$.
The periods $w_1',w_2'$ are analytic functions of $(G',\Delta')$, so by the
same expansion argument on a smaller polydisc they satisfy $|w_i'-w_i|\le
c\,|v-\xi|$, and $|w_i'|\le c_w$ for a constant $c_w\ge1$.  Finally
$\eC(\ell_{b'}-\ell)=b'-b$ by additivity, and $\ell_{b'}-\ell$ is small, so
$|\ell_{b'}-\ell|=|b'-b|$ because $\eC$ is an isometry on $|x|<|\pit|$.
After shrinking the neighbourhood, all the differences above are at most
$c\,|v-\xi|\le1$.

\emph{The series.}  Write $\alpha_i'=\alpha_i(G',\Delta')$ and let
$\alpha_i^C$ be the coefficients of $\eC$.  By \eqref{eq:sw}, each entry of
the first row of $Y_v$ is
$-w'+\sum_{i\ge1}(t-\theta)\alpha_i'w'^{q^i}/(\theta^{q^i}-t)$, each entry
of the second row is
$\sum_{i\ge0}(\alpha_i'w'^{q^i})^q/(\theta^{q^{i+1}}-t)$, with $w'=w_1'$ or
$w_2'$, and
$V_v=-\ell_{b'}+\sum_{i\ge1}(t-\theta)\alpha_i^C\ell_{b'}^{q^i}/(\theta^{q^i}-t)$;
the entries of $f_\xi$ are the same expressions at $\xi$.  On $|t|\le q$ we
have $|t-\theta|\le q$ and $|\theta^{q^i}-t|=q^{q^i}$ for $i\ge1$.  Put
$T_i(v)=\alpha_i'w'^{q^i}$.  As $w'^{q^i}-w^{q^i}=(w'-w)^{q^i}$,
\[
T_i(v)-T_i(\xi)=(\alpha_i'-\alpha_i)w'^{q^i}+\alpha_i(w'-w)^{q^i},
\]
so, as $c|v-\xi|\le1$,
\[
|T_i(v)-T_i(\xi)|\ \le\ c'\,q^{q^i(C_9+\log c_w-i/2)}\,|v-\xi| ,
\]
and the factor $q^{q^i(C_9+\log c_w-i/2)}$ is bounded uniformly in $i$ by a
constant $B_1$ and tends to $0$ doubly exponentially.  Shrinking the
neighbourhood so that $c'B_1|v-\xi|\le1$, also
$|T_i(v)^q-T_i(\xi)^q|=|T_i(v)-T_i(\xi)|^q\le|T_i(v)-T_i(\xi)|$.  Likewise
$|\alpha_i^C(\ell_{b'}^{q^i}-\ell^{q^i})|=|\alpha_i^C|\,|b'-b|^{q^i}\le
|\alpha_i^C|\,|v-\xi|$, and $|\alpha_i^C|\le1$.  Hence every term of the
difference of the two series is analytic on $|t|\le q$ (its pole lies at
$\theta^{q^i}$ or $\theta^{q^{i+1}}$, of absolute value at least $q^q>q$),
with supremum there at most $C_{10}|v-\xi|$, where
$C_{10}=q\max(c,c'B_1,1)$; the terms with $i=0$ are $-(w'-w)$,
$-(\ell_{b'}-\ell)$ and $(w'^q-w^q)/(\theta^q-t)$, which obey the same
bound.  Both series converge uniformly on $|t|\le q$, by the bound on the
$a_i$ in (R), so the ultrametric inequality gives~\eqref{eq:lipschitz}.

Finally, Proposition~\ref{prop:det} for $\phi'$ gives
$H''$ with $H''^{q-1}=-\Delta'=H'^{q-1}$ and $H''\det Y_v(\theta)=-\pit$;
the ratio $H''/H'=-\pit/(H'\det Y_v(\theta))$ lies in $F^\times$, is
continuous at $\xi$ by \eqref{eq:lipschitz}, and equals $1$ at $\xi$; as
distinct elements of $F^\times$ are at distance $1$, it equals $1$ near
$\xi$, so
\begin{equation}\label{eq:orient}
H'\det Y_v(\theta)=-\pit .
\end{equation}
By Lemma~\ref{lem:nontors} we may shrink the neighbourhood so that every
$b'$ in it is not Carlitz torsion.

\subsection{Reduction to one case}
Let $z\in\Omega$ and $d=\trdeg_FF(\xi)$.  Suppose $d\le5$, apply
Proposition~\ref{prop:spec} to $s=\xi$, and let $e,m,v$ be as there.  The
lattice $\Lambda'$ attached to $v$ and the logarithm $\ell_{b'}$ satisfy the
hypotheses of Proposition~\ref{prop:fundeg}, so
$\cD(v):=\trdeg_{\Ci(t)}\Ci(t)(f_v)\in\{3,5\}$, with $\cD(v)=5$ unless
$\Lambda'$ has CM.  Hence
\begin{equation}\label{eq:chain}
3\le\cD(v)\le m\le e-1\le d-1 .
\end{equation}

\emph{CM points.}  If $z$ is quadratic over $k$, then $j(z)$ is algebraic
(Lemma~\ref{lem:CM}(c)), so $G$ and $H$ contribute at most one to the
transcendence degree, and $\pit$ is algebraic over $k(G,H,E)$
(Lemma~\ref{lem:CM}(e)); by Proposition~\ref{prop:dict}, $d\le4$.  By
\eqref{eq:chain}, $e\ge4$, so $e=d=4$.  Thus at a CM point the case $e<d$
does not occur, and
\begin{equation}\label{eq:CMcount}
\trdeg_kk(\pit,z,b,G,H,E)=3 .
\end{equation}

\emph{Non-CM points.}  If $z$ is not quadratic and $d\le5$: if $e=d$, then
$v=\xi$ and \eqref{eq:dimineq} with $\cD(\xi)=5$ gives $d\ge6$, a
contradiction.  If $e<d$, \eqref{eq:chain} forces
\begin{equation}\label{eq:badcase}
d=5,\qquad e=4,\qquad m=3,\qquad \cD(v)=3,
\end{equation}
and every nearby lattice $\Lambda'=\Lambda'_n$ has CM.  We now show that
\eqref{eq:badcase} is impossible.

\subsection{The CM plane at the leg}
Assume \eqref{eq:badcase}.  Write $v=(\theta,G',H',b',M')$, where $M'$ are
the replacement coordinates, and $M^{\rm an}=Y_v(\theta)$.  Both $M'-M$
and $M^{\rm an}-M$ are negligible, the first by
Proposition~\ref{prop:spec}(a) and the second by \eqref{eq:lipschitz}, as
$v-\xi$ is negligible; and
\begin{equation}\label{eq:twodets}
H'\det M'=M'_{11},\qquad H'\det M^{\rm an}=-\pit:
\end{equation}
the first is a polynomial relation of $\xi$ (by \eqref{eq:legendre}),
transferred by Proposition~\ref{prop:spec}(a), and the second is
\eqref{eq:orient}.  Let $\cL'(t)$ and $\cL'(\theta)$ be the planes of
Lemma~\ref{lem:CM}(d) for $\phi'$.

\begin{lemma}\label{lem:plane}
$M'\in\cL'(\theta)$.
\end{lemma}

\begin{proof}
\emph{A projection.}  The five functions $f_v$ lie in the three-dimensional
space $\cL'(t)\times\Aff^1$ and have transcendence degree three over
$\Ci(t)$.  As the linear system defining $\cL'(t)$ has rank two at
$\theta$, there are two matrix coordinates, together with the fifth
coordinate forming a set $J_0$ of three indices, such that projection to
$J_0$ is an isomorphism on $\cL'(t)\times\Aff^1$ near $t=\theta$; the
other two coordinates satisfy
$f_{v,i}=\sum_{j\in J_0}l_{ij}(t)f_{v,j}$ with $l_{ij}\in\Ci(t)$ regular at
$\theta$, by Lemma~\ref{lem:CM}(d).  As there are finitely many choices we
fix $J_0$ along $\cU$; the $f_{v,j}$, $j\in J_0$, are algebraically
independent over $\Ci(t)$.

\emph{Independence at the scales.}  The tuple $(U,t,(f_{\xi,j})_{j\in J_0})$
is independent at the scales: otherwise a nonzero moderate $P_n$ would
have $\|P_n(U,t,f_{\xi,J_0})\|$ negligible, hence
$\|P_n(U,t,f_{v,J_0})\|$ negligible, hence $P_n(U,t,f_{v,J_0})=0$ by
Proposition~\ref{prop:spec}(c); but $P_n$ is nonzero as a polynomial over
$F[U,t]$, and $U,t$ are algebraically independent, contradicting the
algebraic independence of $f_{v,J_0}$.

\emph{Equations for the linear forms.}  Since $m=3$ is maximal, for each
$i\notin J_0$ there is a nonzero moderate
$P_i(U,t,X_{J_0},X_i)$ with negligible value at $f_\xi$; by
Proposition~\ref{prop:spec}(c) it vanishes at $f_v$, and substituting
$f_{v,i}=\sum l_{ij}f_{v,j}$ gives the identity
$P_i(U,t,X_{J_0},\sum_jl_{ij}(t)X_j)=0$ in $\Ci(t)[X_{J_0}]$.  Divide the
coefficients of $P_i$ (a polynomial in the $X$-variables over $F[U,t]$) by
the largest power of $t-\theta$ dividing all of them; this is legitimate
because $\theta$ is one of the independent coordinates of $U$, so $t-\theta$
is prime in $F[U,t]$.  Setting $t=\theta$, which is allowed as the $l_{ij}$
are regular there, gives a nonzero $\overline P_i\in F[U][X_{J_0},X_i]$ of
moderate degree with
\[
\overline P_i\Bigl(U,X_{J_0},\sum_jl_{ij}(\theta)X_j\Bigr)=0 .
\]
Choose three linearly independent vectors $a_1,a_2,a_3\in F[\theta]^3$ of
moderate degree with $\overline P_i(U,a_\rho,X_i)\ne0$ as a polynomial in
$X_i$: a nonzero coefficient of $\overline P_i$ in $X_i$ cannot vanish on a
grid of distinct powers of $\theta$ larger than its degree, and at each
step one multiplies it by a linear form vanishing on the span of the vectors
already chosen.  Then $y_\rho=\sum_jl_{ij}(\theta)(a_\rho)_j$ is a root of
the nonzero polynomial $\overline P_i(U,a_\rho,X_i)$ over $F[U]$, and
inverting the matrix of the $a_\rho$ (whose determinant is a nonzero element
of $F[\theta]$) expresses the $l_{ij}(\theta)$ as moderate rational
expressions in $U$ and the $y_\rho$.  So Lemma~\ref{lem:repl} applies to
$(v,y_1,y_2,y_3)$ over $U$.

\emph{Exactness.}  The linear forms $X_i-\sum_jl_{ij}(\theta)X_j$ vanish at
the true leg values $f_v(\theta)=(M^{\rm an},-\ell_{b'})$, since
$f_v(t)\in\cL'(t)\times\Aff^1$.  The replacement leg values $(M',M'_{12})$
differ from these by a negligible amount, because $M'_{12}-M_{12}$,
$M^{\rm an}-M$ and $\ell_{b'}-\ell$ are negligible and $M_{12}=-\ell$ (for
the last two see \eqref{eq:lipschitz} and $|\ell_{b'}-\ell|=|b'-b|$ in
Section~\ref{subsec:packetaff}).
The coefficients $l_{ij}(\theta)$ have bounded size: each $y_\rho$ is a root
of a polynomial of moderate degree over $F[U]$ whose leading coefficient is
a nonzero polynomial in $U$, hence not negligible, so $|y_\rho|$ has bounded
size, and the matrix of the $a_\rho$ has determinant a nonzero element of
$F[\theta]$, of absolute value at least $1$.  So the linear forms take
negligible values at $(M',M'_{12})$; multiplied by that determinant these
are moderate polynomial values at $(v,y_1,y_2,y_3)$ over $U$, and they vanish
by Lemma~\ref{lem:repl}.  These are the equations of $\cL'(\theta)\times
\Aff^1$.
\end{proof}

\subsection{An actual nearby CM point}
The module $\phi'$ has CM, so $j(\phi')$ is algebraic over $k$.  Choose
$r\in\Ci^\times$ with $r^{q+1}=H'$ and put $D_r=\diag(r,r^q)$,
$G_*=r^{1-q}G'$ and $\cL_*=D_r\cL'(\theta)$.  The module $\phi'$ scaled by
$r$ is $\theta+G_*\tau-\tau^2$, with $G_*^{q+1}=-j(\phi')$, so $G_*\in\kbar$.
For a lattice scaled by $r$ the matrix $Y$ is multiplied on the left by
$D_r$, so its plane is $D_r\cL'$; as this module has algebraic coefficients
and CM by an algebraic multiplier, its matrix $T(t)$ has entries in
$\kbar(t)$ and $\cL_*$ is defined over $\kbar$.  Put $M_*=rD_rM'$.  By
Lemma~\ref{lem:plane}, $M_*\in\cL_*$, and by the first identity in
\eqref{eq:twodets},
\[
\det M_*=r^2\cdot r^{q+1}\det M'=r^2H'\det M'=r^2M'_{11}=(M_*)_{11}.
\]
Consider
\[
\cS_*=\{N\in\cL_*:\ \det N=N_{11},\ N_{11}\ne0\}.
\]
On the open subset of $\mathbb{P}(\cL_*)\cong\mathbb{P}^1$ where
$N_{11}\det N\ne0$, each line contains exactly one point of $\cS_*$, namely
$(N_{11}/\det N)N$; so $\cS_*$ is an irreducible curve over $\kbar$,
nonempty because $M_*\in\cS_*$.  The morphism
\[
\Phi\colon\Gm\times\Aff^1\times\cS_*\to\Aff^8,\qquad
(r,b',N)\mapsto\bigl(\theta,\ r^{q-1}G_*,\ r^{q+1},\ b',\ r^{-1}D_{1/r}N\bigr)
\]
is defined over $\kbar$ and maps $(r,b',M_*)$ to $v$.  Since
$\trdeg_FF(v)=e=4$ and $\theta\in v$, we have $\trdeg_{\kbar}\kbar(v)=3$;
and $\kbar(r,b',M_*)$ is algebraic over $\kbar(v)$.  So $(r,b',M_*)$ is a
generic point over $\kbar$ of the irreducible threefold
$\Gm\times\Aff^1\times\cS_*$, and every polynomial relation over $\kbar$
satisfied by $v$, pulled back by $\Phi$, is a regular function on the threefold vanishing at a
generic point, hence vanishes identically on it.

Let $P$ be the polynomial of Corollary~\ref{cor:discrete}.  Since
$z=M_{12}/M_{11}$ and $E=HM_{21}/M_{11}$, the relation \eqref{eq:isolated}
is, after multiplication by a power of $M_{11}$, a polynomial relation of
$\xi$; it holds at $v$ by Proposition~\ref{prop:spec}(a), and as
$M'_{11}\ne0$,
\begin{equation}\label{eq:relv}
P\Bigl(\theta,\frac{M'_{12}}{M'_{11}},b',G',H',\frac{H'M'_{21}}{M'_{11}}
\Bigr)=0 .
\end{equation}
Now put $z'=w_2'/w_1'$ and $\lambda=\pit/w_1'$.  The lattice $\Lambda'$ has
CM, so $z'$ is quadratic over $k$, and $z'\in\Omega$; as $w_i'-w_i$ is
negligible, $z'-z$ is negligible.  The lattice $\lambda\Lambda'=
\pit(A+Az')$ has normalized data
\[
G^0=\lambda^{1-q}G',\quad H^0=\lambda^{-q-1}H',\quad M^0=D_\lambda M^{\rm an},
\quad b^0=\eC(\pit z'),
\]
and the second identity in \eqref{eq:twodets} gives
$H^0\det M^0=H'\det M^{\rm an}=-\pit=M^0_{11}$; so these are exactly
$G(z')$, $H(z')$, $M(z')$ and $b(z')$.  Put $r_0=r/\lambda$ and
$N_0=r_0D_{r_0}M^0=r_0D_rM^{\rm an}\in\cL_*$.  Then $r_0^{q+1}=H^0$, and
$\det N_0=r_0^2H^0\det M^0=r_0^2M^0_{11}=(N_0)_{11}\ne0$, so
$N_0\in\cS_*$, and $\Phi(r_0,b^0,N_0)=(\theta,G^0,H^0,b^0,M^0)$.  Pulling
back \eqref{eq:relv} and evaluating at this point, then using
Proposition~\ref{prop:dict} at $z'$, gives
\[
P\bigl(\theta,z',b(z'),G(z'),H(z'),E(z')\bigr)=0 .
\]
As $z'$ is quadratic and $z$ is not, $z'\ne z$; and $z'=z'_n$ tends to $z$.
This contradicts the isolation of $z$ in Corollary~\ref{cor:discrete}.  So
\eqref{eq:badcase} is impossible, and $d\ge6$ at every non-CM point.

\subsection{Conclusion}
\emph{Proof of Theorem~\ref{thm:A}.}  At a non-CM point, $d\ge6$ means
$\trdeg_kk(\pit,z,b,G,H,E)\ge5$, which is (i); removing $\pit$ and $z$
lowers the transcendence degree by at most two, so
$\trdeg_kk(b,G,H,E)\ge3$.  At a CM point, \eqref{eq:CMcount} holds, and
$z$ and (by Lemma~\ref{lem:CM}(e)) $\pit$ are algebraic over $k(b,G,H,E)$,
so $\trdeg_kk(b,G,H,E)=3$.  As $b=u^{-1}$, $G=g$ and $H/h\in F^\times$, this
proves \eqref{eq:A}.  If $j(z)$ is algebraic, the relation
$G^{q+1}=-jH^{q-1}$ gives the upper bound three, proving (ii).  If $u(z)$
is algebraic, \eqref{eq:A} forces $E(z),g(z),h(z)$ to be algebraically
independent, proving (iii).  For (iv): by Lemma~\ref{lem:funind} every
nonzero polynomial over $k$ in $b,G,H,E$ gives an analytic function on
$\Omega$ that is not identically zero, with finitely many zeros on each
$\Omega_n$; as $k$ is countable, the union of these zero sets is countable.
\qed

\emph{Proof of Corollary~\ref{cor:elliptic}.}  The field
$\mathbb{F}_{q^2}$ is not contained in $\ki$, so $\zeta\in\Omega$, and the
lattice $\Lambda=\pit(A+A\zeta)$ is stable under multiplication by $\zeta$.
By Lemma~\ref{lem:CM}(a),
$U_\zeta(e_\Lambda(X))=e_\Lambda(\zeta X)=\zeta e_\Lambda(X)$, the last
equality because $\zeta\Lambda=\Lambda$; as $e_\Lambda$ is surjective,
$U_\zeta$ is the scalar $\zeta$.  So
$\phi_\theta$ commutes with the scalar $\zeta$, which gives
$G(\zeta^q-\zeta)=0$, hence $g(\zeta)=0$.  Then \eqref{eq:rec} gives
$\alpha_i=0$ for odd $i$, so only the exponents $q^{i+1}$ with $i+1$ odd
occur in $F_\Lambda$, and $\zeta^{q^{i+1}}=\zeta^q$ for those; hence
$F_\Lambda(\zeta X)=\zeta^qF_\Lambda(X)$ and $\eta_2=\zeta^q\eta_1$.  By
\eqref{eq:legendre} and Proposition~\ref{prop:dict},
$E(\zeta)=-1/(\pit(\zeta^q-\zeta))$.  By Theorem~\ref{thm:A}(ii),
$\trdeg_kk(u,E,g,h)(\zeta)=3$; as $g(\zeta)=0$ and $E(\zeta)$ and $\pit$
are algebraic over each other, $\trdeg_kk(\pit,u(\zeta),h(\zeta))=3$.
\qed

\emph{A second route to Theorem~\ref{thm:A}(i).}  For the system of Section~\ref{subsec:packetaff}, append the
constant coordinate $1$ to $f_\xi$ and use the matrix
$C_{\rm aff}(x,t)$ of Section~\ref{sec:spec}.  Its determinant
at $\xi$ is $(t-\theta^q)^3/\Delta^2$.  By inverting the blocks
in \eqref{eq:sigmaY} and the last affine block, the matrix and
its inverse have common denominator
$x_H^{q-1}(t-x_\theta^q)$.  At $\xi$ this is nonzero for every
$t=\theta^{1/q^i}$, $i\ge0$, since $H\ne0$ and $|\theta|>1$.
Thus the marking is good and we have a regular parameter
presentation in the sense of \cite[Definition~4.1]{Bak-frob}.
Our solution is analytic on $|t|\le q$, which contains the
whole backward orbit, so its continuation gives the ordinary
values there.  The observations at $\theta$ are
$(M_{11},M_{21},M_{12},M_{22},M_{12},1)$ by
\eqref{eq:M} and \eqref{eq:V}.  Adjoining them to $\xi$
does not change the dimension of its locus over $\Fq$.
Apply \cite[Theorem~A, (4.3)]{Bak-frob} on the projective line
with this locus as $X_0$; the proof of that theorem is written out in
Version~2 of the companion preprint \cite[Appendix~E]{Bak-frob2}, where
the inequality is numbered (4.4).  The incidence germ contains the
given point, so its dimension is nonnegative.  Dropping this
term gives \eqref{eq:dimineq} at $s=\xi$ for every $z\in\Omega$,
without requiring $e=d$.  Together with
Lemma~\ref{lem:nontors}, Proposition~\ref{prop:fundeg} and the
non-CM criterion of Lemma~\ref{lem:CM}(b), this gives
Theorem~\ref{thm:A}(i) by a second route.

\part*{Part II. A lower bound of Lang type}

\section{Proof of Theorem~\ref{thm:B}}
\label{sec:lang}

The notation of Part~I is not used in Part~II.  Here $F$ denotes a finite
extension of $k$ used to compute heights, $t=\theta^{1/p^b}$ is the
separating element of Section~\ref{subsec:sepbase}, $E$ is the field of
the normalized coefficients, $M$ is a Galois closure, and $D$ bounds the
degree $[L:k]$.

Throughout this section $L/k$ is finite with $[L:k]\le D$, $\phi$ is a
Drinfeld module of rank $r\ge1$ over $L$ with $\phi_T=\theta+\sum_{i=1}^r
a_i\tau^i$, $a_r\ne0$, and $x\in L$ is non-torsion.  Put $d=q^r$ and
$w_i=q^i-1$.  Constants $C_1,C_2,\dots$ and implied constants depend only on
$q$ and $r$ unless indicated.

\subsection{Normalizations}
For a finite extension $F/k$ containing the $a_i$,
\[
\hmod(\phi)=\frac1{[F:k]}\sum_v\deg v\,\max_{a_i\ne0}\frac{\log|a_i|_v}{w_i}
=\frac1W h\bigl([a_1^{W/w_1}:\dots:a_r^{W/w_r}]\bigr)
\]
for any common multiple $W$ of the $w_i$.  Conjugation by $c\in\Ci^\times$ replaces $a_i$ by $a_ic^{w_i}$.
Whenever both models have algebraic coefficients, $c$ is algebraic,
since $c^{w_r}$ is the ratio of their leading coefficients.
Over a common finite extension containing $c$, each local maximum
changes by $\log|c|_v$, so the product formula preserves $\hmod$.  In rank two,
$\hmod(\phi)=h(a_1^{q+1}/a_2)/(q^2-1)$.

\begin{remark}\label{rem:falseLang}
The inequality $\hh_\phi(x)\ge c\,h([1:a_1:\dots:a_r])-c'$, with the height
of the coefficients of an arbitrary model, is false.  Take
$\phi_T=\theta Z+Z^d$ and $x=\theta^2$; at the infinite place of $k$ the term
$Z^d$ dominates along the orbit of $x$, so $x$ is non-torsion.  For
$u_n=\theta^n$ the module $\phi^{(n)}=u_n^{-1}\phi u_n$, with
$\phi^{(n)}_T=\theta Z+u_n^{d-1}Z^d$, and the point $u_n^{-1}x$ satisfy
$\hh_{\phi^{(n)}}(u_n^{-1}x)=\hh_\phi(x)$, while the height of the
coefficients of $\phi^{(n)}$ is at least $n(d-1)$.
\end{remark}

Put $f=x^{-1}\phi x$, so that
\[
f(Z):=f_T(Z)=\theta Z+\sum_{i=1}^rb_iZ^{q^i},\qquad b_i=a_ix^{w_i},
\]
and let $y_n=f^{\circ n}(1)$, $E=k(b_1,\dots,b_r)\subseteq L$,
$\hh=\hh_f(1)=\hh_\phi(x)$ and $\hmod=\hmod(f)=\hmod(\phi)$.  As $x$ is
non-torsion,
\begin{equation}\label{eq:indep}
y_0,y_1,y_2,\dots\ \text{are linearly independent over}\ \Fq .
\end{equation}
For $N\ge1$ put $X_N=(y_0,\dots,y_{N-1})$.

\begin{lemma}\label{lem:interp}
For $N\ge r+1$,
$h([1:b_1:\dots:b_r])\le C_1(1+h(X_N))$ and
$\hmod\le h([1:b_1:\dots:b_r])/(q-1)$.  The field $E$ is generated over $k$
by $y_1,\dots,y_r$.
\end{lemma}

\begin{proof}
The equations $y_{j+1}-\theta y_j=\sum_ib_iy_j^{q^i}$, $0\le j<r$, have
coefficient matrix $\mathsf Y=(y_j^{q^i})_{0\le j<r,\,1\le i\le r}$ whose
determinant is the $q$-th power of the Moore determinant of
$y_0,\dots,y_{r-1}$, nonzero by \eqref{eq:indep}.  By Cramer's rule
$b_i=\det\mathsf Y_i/\det\mathsf Y$, where $\mathsf Y_i$ is $\mathsf Y$
with its $i$-th column replaced by $(y_{j+1}-\theta y_j)_{j<r}$; so
$[1:b_1:\dots:b_r]=[\det\mathsf Y:\det\mathsf Y_1:\dots:\det\mathsf Y_r]$.
At a place $v$ put $Y_v=\max(1,\max_{j\le r}|y_j|_v)$.  The entries of
$\mathsf Y$ and $\mathsf Y_i$ have absolute value at most $Y_v^{q^r}$ and
$\max(1,|\theta|_v)Y_v$, and each determinant is a sum of products of $r$
entries, so its absolute value is at most
$\max(1,|\theta|_v)^rY_v^{rq^r}$.  Summing over places,
\[
h([1:b_1:\dots:b_r])\le r\,h(\theta)+rq^r h([1:y_0:\dots:y_r])
\le r+rq^rh(X_N),
\]
since $y_0=1$ and $N\ge r+1$ give
$h([1:y_0:\dots:y_r])\le h([y_0:\dots:y_{N-1}])=h(X_N)$.  This is the first
bound with $C_1=rq^r$.  Cramer's rule also shows $b_i\in k(y_1,\dots,y_r)$,
and conversely $y_j=f^{\circ j}(1)\in k(b_1,\dots,b_r)$; this is the last
assertion.  For the second, each local term
$\max_{b_i\ne0}\log|b_i|_v/w_i$ of $\hmod$ is at most
$\max_i\log^+|b_i|_v/(q-1)$, as $w_i\ge q-1$.
\end{proof}

\subsection{Escape radii and the orbit budget}
Choose $\eta$ with $\eta^{d-1}=b_r$ and put $g(Z)=\eta f(Z/\eta)=\theta Z+
\sum_{i<r}c_iZ^{q^i}+Z^d$, $c_i=b_i\eta^{-w_i}$, so that
$g^{\circ n}(\eta)=\eta y_n$.  At a place $v$ of a finite extension $F/E$ containing $\eta$
put
\[
R_v=\max\Bigl(0,\frac{\log|\theta|_v}{d-1},\max_{1\le i<r}
\frac{\log|c_i|_v}{d-q^i}\Bigr).
\]
Here and below omit zero coefficients in logarithms, put
$\log|0|_v=-\infty$ and $\log^+|0|_v=0$,
and take an empty maximum of nonnegative
contributions to be zero.  In the definition of $R_v$ the inner
maximum is omitted if there are no such indices.
If $\log|z|_v>R_v$, the term $z^d$ dominates and
$\log|g(z)|_v=d\log|z|_v$.  Thus either the orbit stays within
the bound $R_v$ in positive logarithmic size or it eventually
escapes and thereafter this size is multiplied by $d$ at every step.
Consequently
\[
 \lambda_v(z)=\lim_{n\to\infty}d^{-n}\log^+|g^{\circ n}(z)|_v,\qquad
 \lambda_v(g(z))=d\lambda_v(z),\qquad
 \log^+|z|_v\le R_v+\lambda_v(z),
\]
where the limit exists in both cases.
For $z\in\kbar$ take a finite extension $F/k$ containing $z$,
$\eta$ and the coefficients of $f$.  Outside the finite set of poles
of $\eta z$ and the coefficients of $g$, all $g^{\circ n}(\eta z)$
are integral.  Taking the limit in this fixed finite sum gives
\[
 \frac1{[F:k]}\sum_v\deg v\,\lambda_v(\eta z)
 =\lim_{n\to\infty}d^{-n}h(g^{\circ n}(\eta z))
 =\hh_g(\eta z)=\hh_f(z).
\]
The place sum is \cite[Proposition~1(1), Section~4 and
Proposition~6]{Poo95} with $a=T$.  The last equality is
\cite[Corollary~2]{Den92} for the isogeny of ordinary degree one
$z\mapsto\eta z$.  Indeed $g^{\circ n}(\eta z)=\eta f^{\circ n}(z)$
and $|h(\eta w)-h(w)|\le h(\eta)$ by the product formula.
Since the local contribution of $g$ to $\hmod$ is nonnegative
($c_r=1$), we have
\begin{equation}\label{eq:Rsum}
\frac1{[F:k]}\sum_v\deg v\,R_v\le C_2(1+\hmod).
\end{equation}
Indeed $R_v\le\log^+|\theta|_v/(d-1)+\max_{1\le i<r}\log^+|c_i|_v/w_i$,
as $d-q^i\ge w_i$ for $i<r$, and $\max_{1\le i<r}\log^+|c_i|_v/w_i$ is at
most the local term $\max_{c_i\ne0}\log|c_i|_v/w_i$ of $\hmod(g)$, which
is nonnegative because the term $i=r$ is $\log|1|_v/w_r=0$.  Summing,
with $h(\theta)=1$ and $\hmod(g)=\hmod$, gives \eqref{eq:Rsum} with
$C_2=1$.
For $J\ge0$ put $B_{v,J}=\max_{0\le n\le J}\log^+|\eta y_n|_v$ and
$\cB_J=[F:k]^{-1}\sum_v\deg v\,B_{v,J}$; then
\begin{equation}\label{eq:budget}
\cB_J\le C_2(1+\hmod)+d^J\hh .
\end{equation}
Moreover $h(\eta)\le C_2(1+\hmod)+\hh$.  As $b_i=c_i\eta^{w_i}$, and
$\log^+|c_i|_v\le w_i\max_{c_j\ne0}\log|c_j|_v/w_j$, since this local
term of $\hmod(g)$ is nonnegative and at least $\log|c_i|_v/w_i$, we have
$\max_i\log^+|b_i|_v\le(d-1)\bigl(\max_{c_j\ne0}\log|c_j|_v/w_j
+\log^+|\eta|_v\bigr)$; summing over $v$ gives
$h([1:b_1:\dots:b_r])\le(d-1)(\hmod+h(\eta))$, hence
\begin{equation}\label{eq:hb}
h([1:b_1:\dots:b_r])\le C_3(1+\hmod+\hh),\qquad
h(z)\le 2C_2(1+\hmod)+\hh+\hh_f(z)
\end{equation}
for every $z$: for the second, apply the bound $\log^+|\eta z|_v\le
R_v+\lambda_v(\eta z)$ and $h(z)\le h(\eta z)+h(\eta)$.

\subsection{The separating base and the different}
\label{subsec:sepbase}
Let $b\ge0$ be largest with $t:=\theta^{1/p^b}\in E$ and put $K=\Fq(t)$.
Then $E/K$ is separable: $[E:E^p]=p$ and $t\notin E^p$, so $E=E^p(t)$ and
$E=KE^{p^j}$ for all $j$; for $j$ large the $p^j$-th powers of generators of
$E/K$ are separable over $K$.  Let $\partial$ be the derivation of $E$
extending $d/dt$.  For a place $u$ of $E$ over a place of $K$ with
uniformizer $\varsigma$ ($\varsigma=P(t)$ for $P$ irreducible, or
$\varsigma=1/t$), and a uniformizer $\varpi$ at $u$, put
$\delta_u=\ord_\varpi(d\varsigma/d\varpi)$ and
\[
\mathfrak d_E=\frac1{[E:k]}\sum_u\deg u\,\delta_u .
\]
For $z$ integral at $u$, $\ord_u(\partial z)\ge-\delta_u$: indeed
$dz/d\varpi$ is integral, $\partial z=(dz/d\varpi)(d\varpi/d\varsigma)
(d\varsigma/dt)$, and $d\varsigma/dt$ is $P'(t)$, a unit, or $-\varsigma^2$.

Let $M$ be a Galois closure of $E/K$ and $\mathcal I$ the set of
$K$-embeddings $E\to M$, of size $[E:K]\le D$.  Fix $\iota\in\mathcal I$
and a place $w$ of $M$, and put $u=\iota^{-1}w$, $v=u|_K$ and
$\rho=e(w/\iota u)$.  For $\jmath\ne\iota$ put
$c_w(\iota,\jmath)=0$ unless $\jmath^{-1}w=u$ and the residue
embeddings agree.  In the latter case set
$c_w(\iota,\jmath)=\ord_w(\iota\varpi-\jmath\varpi)$.
When $\jmath^{-1}w=u$, writing $c_w=c_w(\iota,\jmath)$, we have
\begin{equation}\label{eq:contact}
\begin{aligned}
 \ord_w(\iota z-\jmath z)&\ge c_w &&(z\ \text{integral at}\ u),\\
 \ord_w(\iota z-\jmath z)&\ge\ord_w(\iota z)+c_w-\rho &&(z\ne0).
\end{aligned}
\end{equation}
For distinct residue embeddings this follows from equality of the
two valuations of $z$.  Otherwise the embeddings agree on the
coefficient field $\kappa(u)$, whose elements are the unique lifts
of their residues satisfying $X^{|\kappa(u)|}=X$.  In the Laurent
expansion of $z$ in $\varpi$, a term of exponent $n\ne0$ contributes
a difference of order at least $c_w+(n-1)\rho$, by factoring a
difference of powers (and taking reciprocals for $n<0$).
The constant term cancels, proving both estimates.  In particular
the first estimate applied in both directions to two uniformizers
shows that the contact is independent of the choice.

For fixed $\iota$ we claim
\begin{equation}\label{eq:diffcontact}
 \mathfrak d_E=\frac1{[M:k]}\sum_w\deg w
 \sum_{\jmath\ne\iota}c_w(\iota,\jmath).
\end{equation}
Inside $E_u$ the maximal unramified extension of $K_v$ is
$U=\kappa(u)((\varsigma))$.  Thus $E_u/U$ is totally ramified
of degree $e=[E_u:U]$, and $\ord_\varpi(U^\times)=e\mathbb Z$.
The elements $1,\varpi,\ldots,\varpi^{e-1}$ have distinct orders
modulo $e$ over $U$, hence form a basis, and a linear combination
is integral exactly when all its coefficients are integral.
Thus $\mathcal O_{E_u}=\mathcal O_U[\varpi]$.
The minimal polynomial $F_u(Z,\varsigma)$ of $\varpi$ over $U$
is Eisenstein.  Its derivative in $Z$ at $\varpi$ generates the
different by \cite[Chapter~III, Section~6, Corollary~2 to
Proposition~11 and the proof of Proposition~13]{Ser79}.
The unramified step contributes no different.
The partial derivative in $\varsigma$ at $\varpi$ is a unit,
since the constant coefficient has order exactly one in
$\varsigma$ and the other differentiated terms contain $\varpi$.
Differentiating $F_u(\varpi,\varsigma(\varpi))=0$ over the
coefficient field therefore gives
$\ord_\varpi F_{u,Z}(\varpi,\varsigma)=\delta_u$.

After applying $\iota$ to the coefficients, the roots in $M_w$
are $\iota\varpi$ and exactly the $\jmath\varpi$ with
$\jmath\ne\iota$ and $c_w(\iota,\jmath)>0$.
Indeed, $M_w/K_v$ is normal and the extensions of $\iota|_U$
to $E_u$ restrict to precisely the embeddings inducing $u$ and
the specified residue embedding.  Conversely such embeddings
extend uniquely by completion and agree on $U$.  The roots are
distinct by separability and $\varpi$ generates $E_u/U$.
Taking the valuation of the derivative product at $\iota\varpi$
therefore gives
\[
 \sum_{\jmath\ne\iota}c_w(\iota,\jmath)
 =\ord_w\bigl(\iota(F_{u,Z}(\varpi,\varsigma))\bigr)
 =\rho\delta_u .
\]
Now $\sum_{w\mid\iota u} e(w/\iota u)\deg w=[M:\iota E]\deg u$,
which proves \eqref{eq:diffcontact} after division by $[M:k]$.
This includes wild ramification.

\subsection{A marked Szpiro inequality}
For a subspace $U\subseteq E^N$ let $h(U)$ be the height of its Plücker
vector and $U^{[1]}$ the span of the $q$-th powers of a basis; then
$h(U^{[1]})=qh(U)$, and
\begin{equation}\label{eq:plucker}
h(U\cap U')+h(U+U')\le h(U)+h(U'),
\end{equation}
the submodularity inequality for heights of subspaces.  For the
analogous inequality for Arakelov heights over $\overline{\mathbb Q}$,
see \cite[Theorem~2.8.13]{BGu06}.
As all places here are non-archimedean, the proof is local, and we give it.
Here $U^{[1]}$ has the Plücker vector of $U$ raised entrywise to the $q$-th
power, as determinants commute with the Frobenius, which gives
$h(U^{[1]})=qh(U)$.  For \eqref{eq:plucker}, choose a basis
$w_1,\dots,w_c$ of $U\cap U'$, extend it by $x_1,\dots,x_a$ to a basis of
$U$ and by $y_1,\dots,y_b$ to a basis of $U'$; then the $w$, $x$, $y$
together are a basis of $U+U'$.  With $\omega=w_1\wedge\dots\wedge w_c$,
$\xi=x_1\wedge\dots\wedge x_a$ and $\eta=y_1\wedge\dots\wedge y_b$, the
Plücker vectors of $U\cap U'$, $U+U'$, $U$, $U'$ are $\omega$,
$\omega\wedge\xi\wedge\eta$, $\omega\wedge\xi$, $\omega\wedge\eta$, and
\eqref{eq:plucker} follows by summing over the places $u$ the local
inequality
\[
\|\omega\|_u\,\|\omega\wedge\xi\wedge\eta\|_u\ \le\
\|\omega\wedge\xi\|_u\,\|\omega\wedge\eta\|_u ,
\]
where $\|\cdot\|_u$ is the largest absolute value of a coordinate in the
standard basis.  A matrix in $\GL_N(\mathcal O_u)$ acts on every exterior
power by a matrix with integral entries and integral inverse, so it
preserves these norms.  The intersection of $(U\cap U')\otimes E_u$ with
$\mathcal O_u^N$ is a direct summand of $\mathcal O_u^N$, because the
quotient is finitely generated and torsion-free over the discrete valuation
ring $\mathcal O_u$; so after such a change of coordinates
$U\cap U'$ is spanned by $e_1,\dots,e_c$ and
$\omega=\lambda\,e_1\wedge\dots\wedge e_c$ with $|\lambda|_u=\|\omega\|_u$.
Subtracting from the $x_i$ and $y_j$ their components along
$e_1,\dots,e_c$ changes none of the four vectors, so we may assume that
the $x_i$ and $y_j$ lie in $\langle e_{c+1},\dots,e_N\rangle$.  Then the
coordinates of $\omega\wedge\xi$, $\omega\wedge\eta$ and
$\omega\wedge\xi\wedge\eta$ are $\pm\lambda$ times those of $\xi$, $\eta$
and $\xi\wedge\eta$ in the exterior algebra of
$\langle e_{c+1},\dots,e_N\rangle$, and the local inequality becomes
$\|\xi\wedge\eta\|_u\le\|\xi\|_u\|\eta\|_u$, which holds because each
coordinate of $\xi\wedge\eta$ is a sum of products, with signs, of a
coordinate of $\xi$ and a coordinate of $\eta$.

Fix $X=X_N$ and put
$P_m=\langle X,X^{[1]},\dots,X^{[m-1]}\rangle$ and $H_m=h(P_m)$; by
\eqref{eq:indep}, $\dim P_m=m$ for $m\le N$, and $H_1=h(X)$.  Put
$Y=\partial X$ and $\dot f=(\partial\theta)Z+\sum_i(\partial b_i)Z^{q^i}$, so
that $\partial y_{j+1}=\theta\partial y_j+\dot f(y_j)$.

\begin{lemma}\label{lem:tangent}
\textup{(a)} If $N\ge m+r+1$, then $Y\notin P_m$.
\textup{(b)} If $m\ge2$ and $N\ge m+2r+3$, then $Y$ and $Y^{[1]}$ are
linearly independent modulo $P_{m+1}$.
\end{lemma}

\begin{proof}
(a) Otherwise $\partial y_j=U(y_j)$ for an additive $U$ of degree $<m$, and
$U\circ f-\theta U-\dot f$ vanishes on $y_0,\dots,y_{N-2}$; its degree is at
most $m-1+r<N-1$, so $U\circ f-\theta U=\dot f$.  If $\deg U>0$ the left
side has degree $\deg U+r$, larger than $r$; so $U=cZ$, and $c=0$ because
$\partial y_0=\partial1=0$.  Then $\partial\theta=\partial b_i=0$, so
$\partial$ vanishes on $E=\Fq(\theta,b_1,\dots,b_r)$, contradicting
$\partial t=1$.

(b) Suppose $cY+c'Y^{[1]}\in P_{m+1}$.  Apply to length-$N$ vectors the map
$(v_0,\dots,v_{N-1})\mapsto(v_{j+1}-\theta^qv_j)_{j<N-1}$.  It sends $Y$ to
$(\theta-\theta^q)\partial X_{N-1}+\dot f(X_{N-1})$, $Y^{[1]}$ to
$\dot f(X_{N-1})^{[1]}$, and $P_{m+1}$ into the span of the first $m+r+1$
Frobenius rows of $X_{N-1}$.  If $c\ne0$, as $\theta\ne\theta^q$ this
contradicts (a) for the segment $X_{N-1}$.  If $c=0$, then
$Y^{[1]}=U(X)$ with $\deg U\le m$, and the same map gives
$U\circ f-\theta^qU=\dot f^{(q)}$ (the $q$-th power of the polynomial
$\dot f$); its linear coefficient gives $U_0(\theta-\theta^q)=0$, so $U$ is
the $q$-th power of an additive polynomial of degree $<m$ over $E^{1/q}$,
and $Y\in P_m\otimes E^{1/q}$, hence $Y\in P_m$, contradicting (a).
\end{proof}

Put $R_m=P_m+\langle Y\rangle$.  By Lemma~\ref{lem:tangent}(b),
$\dim(R_m+R_m^{[1]})=m+3$, so $R_m\cap R_m^{[1]}=P_{m-1}^{[1]}$, and
\eqref{eq:plucker} with $h\ge0$ gives $h(R_m)\ge\frac{q}{q+1}H_{m-1}$.

\begin{proposition}\label{prop:szpiro}
With $\alpha=\frac{q(q+2)}{2(q+1)}>1$, for $N\ge m+2r+3$,
\[
H_m\ge\alpha H_{m-1}-\tfrac12\mathfrak d_E,\qquad
h(X_N)\le\alpha^{1-m}H_m+\frac{\mathfrak d_E}{2(\alpha-1)} .
\]
\end{proposition}

\begin{proof}
Let $W=X^{[1]}\wedge\dots\wedge X^{[m-1]}$ and $\Xi=X\wedge W$.  As the
entries of $W$ are $q$-th powers, $\partial W=0$ and $\partial\Xi=Y\wedge
W$.  We claim that in $\bigwedge^2(\bigwedge^mE^N)$, with the norms in the
standard bases,
\begin{equation}\label{eq:wedgeid}
\|\Xi\wedge\partial\Xi\|_u=\|W\|_u\,\|X\wedge Y\wedge W\|_u
\end{equation}
at every place $u$.  Both sides are unchanged by a matrix in
$\GL_N(\mathcal O_u)$ applied to $X$, $Y$ and the rows of $W$ (the identity
is one between vectors, and the derivative has already been taken).  As in
the proof of~\eqref{eq:plucker}, after such a change of coordinates the span
of $X^{[1]},\dots,X^{[m-1]}$ is $\langle e_2,\dots,e_m\rangle$, so that
$W=c\,e_2\wedge\dots\wedge e_m$ with $|c|_u=\|W\|_u$.  Write $X=\sum_jx_je_j$,
$Y=\sum_jy_je_j$ and let $\mathcal J=\{1,m+1,\dots,N\}$.  Then
\[
X\wedge W=c\sum_{j\in\mathcal J}x_j\,\varepsilon_j,\qquad
Y\wedge W=c\sum_{j\in\mathcal J}y_j\,\varepsilon_j,\qquad
\varepsilon_j=e_j\wedge e_2\wedge\dots\wedge e_m ,
\]
and the $\varepsilon_j$ are distinct standard basis vectors of
$\bigwedge^mE^N$.  Hence the coordinates of $\Xi\wedge\partial\Xi=(X\wedge
W)\wedge(Y\wedge W)$ are $c^2(x_jy_l-x_ly_j)$ for $j<l$ in $\mathcal J$, and
$0$ elsewhere, while the coordinates of $X\wedge Y\wedge W$ are
$\pm c(x_jy_l-x_ly_j)$ for $j<l$ in $\mathcal J$, and $0$ elsewhere.  Taking
the largest absolute value gives~\eqref{eq:wedgeid}.  On the other hand,
writing $\Xi=\xi_0\Xi'$ with $\Xi'$ integral,
$\Xi\wedge\partial\Xi=\xi_0^2\,\Xi'\wedge\partial\Xi'$, so
$\log\|\Xi\wedge\partial\Xi\|_u\le2\log\|\Xi\|_u+\delta_u$.  The vector
$X\wedge Y\wedge W$ is nonzero by Lemma~\ref{lem:tangent}(a).  Summing over
places, $qH_{m-1}+h(R_m)\le 2H_m+\mathfrak d_E$, and with
$h(R_m)\ge\frac q{q+1}H_{m-1}$ this is the first inequality.  Iterating it
gives the second.
\end{proof}

\begin{lemma}[plateau]\label{lem:plateau}
Put $Q_*=q^{r-1}$.  If $J\ge N-1+\lfloor(m-1)/r\rfloor$, then
$H_m\le mQ_*\cB_J$.
\end{lemma}

\begin{proof}
Work locally with $\eta X_N$ and the monic $g$.  Replace the row of index
$i=r\nu+\epsilon$ ($0\le\epsilon<r$) by $(g^{\circ\nu}(\eta X))^{[\epsilon]}
=((\eta y_{j+\nu})^{q^{\epsilon}})_j$; the replacement is triangular with unit
diagonal, as the leading coefficient of $g$ is $1$, so the norm of the wedge
is unchanged.  Each new row has logarithmic norm at most $Q_*B_{v,J}$.  The
factor $\eta^{1+q+\dots+q^{m-1}}$ introduced by scaling has local
logarithmic size $(1+\dots+q^{m-1})\log|b_r|_v/(d-1)$, whose weighted sum is
zero.
\end{proof}

Combining Lemma~\ref{lem:interp}, \eqref{eq:budget},
Proposition~\ref{prop:szpiro} and Lemma~\ref{lem:plateau} with $m$ large
(depending on $q,r$) gives the \emph{marked Szpiro inequality}
\[
\hmod\ll 1+\hh+\mathfrak d_E .
\]
In detail: by Lemma~\ref{lem:interp}, Proposition~\ref{prop:szpiro},
Lemma~\ref{lem:plateau} and \eqref{eq:budget}, for $N\ge m+2r+3$ and $J$ as
in Lemma~\ref{lem:plateau},
$\hmod\le C_1(1+mQ_*\alpha^{1-m}(C_2(1+\hmod)+d^J\hh)+\mathfrak
d_E/(2(\alpha-1)))$, and for $m$ so large that $C_1C_2mQ_*\alpha^{1-m}\le
\frac12$ the term in $\hmod$ on the right is absorbed.
The name recalls Szpiro's discriminant inequality for elliptic surfaces
\cite[Theorem~1]{Szp90}.  Hindry and Silverman prove a strengthened
characteristic-zero version in \cite[Theorem~5.1]{HS88} and apply it
in the proof of \cite[Theorem~6.1(a)]{HS88}.
The rest of the proof removes $\mathfrak d_E$.

\subsection{The contact at bad places}
Fix integers $a,\ell\ge1$ and put $s_0=2ra+r$, $m=\ell+s_0+1$,
$\gamma=1/(4(d-1))$, $N=(r+3)m+2r+4$ and $J=N+m+a+1$.  For
$\iota\ne\jmath\in\mathcal I$ consider the $2m$ rows
\begin{equation}\label{eq:rows}
\iota X_N,\dots,(\iota X_N)^{[m-1]},\ \jmath X_N,\dots,(\jmath X_N)^{[m-1]} .
\end{equation}

\begin{lemma}\label{lem:contactbad}
If the rows \eqref{eq:rows} are linearly independent over $M$, then
\[
\frac1{[M:k]}\sum_w\deg w\,c_w(\iota,\jmath)\le
\gamma^{-1}\bigl(d^{-a}+2mQ_*q^{-\ell}\bigr)\cB_J .
\]
\end{lemma}

\begin{proof}
Fix $w$.  In this proof absolute values are taken at $w$ and normalized on
$M$: $\log|z|=-\ord_w(z)$ for $z\in M$, with $\ord_w$ the normalized
valuation of $M$ at $w$ (so that $c_w$ and $\rho$ are measured in the same
units), and $|\cdot|$ is extended to an algebraic closure of the completion
$M_w$.  An element $\iota z$ with $z\in E^\times$ then has
$\log|\iota z|\in\rho\mathbb Z$, as $\rho=e(w/\iota u)$.  With this
normalization the weighted sums $[M:k]^{-1}\sum_w\deg w\,\log^+|\iota z|_w$
are absolute heights, as in Section~\ref{sec:conv}.  Choose local scalars
$\eta_1,\eta_2$ with
$|\eta_1|=|\iota b_r|^{1/(d-1)}$, $|\eta_2|=|\jmath b_r|^{1/(d-1)}$, and put
$z_n=\eta_1\iota y_n$, $z_n'=\eta_2\jmath y_n$; the conjugated polynomials
$g_1,g_2$ have leading coefficients of norm one.  Let $B_1$, $B_2$ be the
maxima of $\log^+|z_n|$, $\log^+|z'_n|$ over $n\le J$, and let $\cW_w$ be
the wedge of the two blocks of scaled rows.  The replacement of
Lemma~\ref{lem:plateau} in each block gives
\begin{equation}\label{eq:wedgebound}
\log\|\cW_w\|\le mQ_*(B_1+B_2).
\end{equation}
Write $c=c_w(\iota,\jmath)$.  We show that
$\log\|\cW_w\|\le mQ_*(B_1+B_2)-\gamma q^\ell c$ whenever
$c>\gamma^{-1}B_1/d^a$.  Assume this; then $c>0$, the two embeddings induce
the same place and residue embedding, $B_1=B_2=:B$, and corresponding
entries have equal norms.  Let $M_0=\max_{n<N}|z_n|$, attained at $j_*$,
and adjust the unit part of $\eta_2$ so that $z_{j_*}=z'_{j_*}$.  For
$\mathbf v\in\Fq^N$ write $z(\mathbf v)=\sum v_jz_j$, likewise
$z'(\mathbf v)$, and $\Delta(\mathbf v)=z(\mathbf v)-z'(\mathbf v)$.
Applying \eqref{eq:contact} to $\sum v_jy_j/y_{j_*}$, which is integral at
the common place,
\[
|\Delta(\mathbf v)|\le M_0q^{-c},\qquad
|\Delta(\mathbf v)|\le|z(\mathbf v)|q^{\rho-c}\ (z(\mathbf v)\ne0).
\]

\emph{Step 1: a subspace of codimension at most $s_0$ on which
$|\Delta|\le q^{-\gamma c}$.}  If $M_0\le1$, take all of $\Fq^N$.  If
$M_0>1$: $g_1^{\circ a}(z(\mathbf v))=\sum v_jz_{j+a}$ has norm at most
$q^B$, and a polynomial of degree $d^a$ with unit leading coefficient takes
a value of norm at most $q^B$ only within distance $q^{B/d^a}$ of one of its
roots; so $\mathbf v\mapsto z(\mathbf v)$ takes at most $d^a$ values modulo
the ball of radius $q^{B/d^a}$, and the $\mathbf v$ mapped into that ball form
a subspace of codimension at most
$ra$.  The same for $\mathbf v\mapsto g_1(z(\mathbf v))$ gives a subspace
$U_0$ of codimension at most $2ra$ on which $|z(\mathbf v)|$,
$|g_1(z(\mathbf v))|\le q^{B/d^a}$.  If $c\ge2\rho$: as
$B/d^a<\gamma c\le c/4$, the second contact bound gives
$\log|\Delta(\mathbf v)|\le c/4+\rho-c\le-c/4$ on $U_0$.  If $c<2\rho$: then
$B/d^a<\rho/(2(d-1))$; the logarithms of $|z(\mathbf v)|$ and
$|g_1(z(\mathbf v))|$ lie in $\frac{\rho}{d-1}\mathbb Z$, so both are at most
$1$ on $U_0$.  Some coefficient of $g_1$ has norm greater than $1$: otherwise
the leading term would dominate at $z_{j_*}$ and its iterates, giving
$B/d^a\ge\log M_0\ge\rho/(d-1)$.  Dividing $g_1$ by a coefficient of largest
norm and reducing gives a nonzero additive polynomial of degree at most
$q^{r-1}$ over the residue field that kills the residues of $z(\mathbf v)$,
$\mathbf v\in U_0$; on the subspace where this residue map vanishes (codimension at most
$2ra+r-1$) we have $|z(\mathbf v)|=|z'(\mathbf v)|\le q^{-\rho/(d-1)}$, so
$|\Delta(\mathbf v)|\le q^{-c/(2(d-1))}\le q^{-\gamma c}$.

\emph{Step 2: an annihilating additive polynomial.}  Let $U$ be the subspace
of Step~1 (with $M_0>1$), $V$ a complement and $W_0=\Delta(V)$, of dimension
at most $s_0$.  The polynomial $P_0(Z)=\prod_{\omega\in W_0}(Z-\omega)$ is
additive; let $P$ be $P_0$ divided by its coefficient of largest norm.  Then
$P(\Delta(\mathbf v))=P(\Delta(\mathbf v_U))$, so
$|P(\Delta(\mathbf v))|\le q^{-\gamma c}$ for all $\mathbf v$.  Each
$\omega\in W_0$ has $|\omega|\le M_0q^{-c}<M_0$, so
$|P_0(z_{j_*})|=M_0^{|W_0|}$ while the coefficients of $P_0$ have norm at
most $M_0^{|W_0|}$; hence $|P(z_{j_*})|\ge1$.

\emph{Step 3: amplification.}  The row
$V_*=(P(z_n)^{q^\ell}-P(z'_n)^{q^\ell})_{n<N}$ has
$\log\|V_*\|\le-\gamma cq^\ell$, and it is a combination of the rows of
indices $\ell,\dots,\ell+s_0=m-1$ of the two blocks.  In the reduced basis
of the first block, its first-block part $(P(z_n)^{q^\ell})_n$ has norm at
least $1$, while every reduced row has norm at most $q^{Q_*B}$; so some
coefficient has norm at least $q^{-Q_*B}$, and
replacing that reduced row by $V_*$ multiplies the wedge $\cW_w$ by that
coefficient $\kappa$, as the other terms of $V_*$ are rows still present;
so $\log\|\cW_w\|\le-\log|\kappa|+\log\|V_*\|+(2m-1)Q_*B
\le2mQ_*B-\gamma q^\ell c=mQ_*(B_1+B_2)-\gamma q^\ell c$, which is the
improved bound.
If $M_0\le1$, take $P(Z)=Z$; the coefficient of the row of index $\ell$ is
a unit.

\emph{Step 4: summation.}  The global wedge of \eqref{eq:rows} is nonzero,
so its height is nonnegative; the local scalings contribute a sum zero by
the product formula; and the weighted sums of $B_1$ and $B_2$ are both
$\cB_J$.  At places where $c\le\gamma^{-1}B_1/d^a$ we use that bound; at the
others the saving $\gamma q^\ell c$ is bounded in total by
$2mQ_*\cB_J$.  In detail,
$0\le\sum_w\deg w\,\log\|\cW_w\|\le\sum_w\deg w\bigl(mQ_*(B_1+B_2)
-\gamma q^\ell c_w\,\mathbf 1[c_w>\gamma^{-1}B_1/d^a]\bigr)$, and the
weighted sums of $B_1$ and of $B_2$ are $[M:k]\,\cB_J$ each; so the places
with $c_w>\gamma^{-1}B_1/d^a$ contribute at most
$2mQ_*\gamma^{-1}q^{-\ell}\cB_J$ to $[M:k]^{-1}\sum_w\deg w\,c_w$, and the
others at most $\gamma^{-1}d^{-a}\cB_J$.  Adding the two parts proves the
lemma.
\end{proof}

\subsection{The independent case}
If all pairs \eqref{eq:rows} are independent, \eqref{eq:diffcontact} and
Lemma~\ref{lem:contactbad} give
$\mathfrak d_E\le(D-1)\gamma^{-1}(d^{-a}+2mQ_*q^{-\ell})\cB_J$, and with
Proposition~\ref{prop:szpiro} and Lemma~\ref{lem:plateau},
$h(X_N)\le\varepsilon_D(a,\ell)\cB_J$ where
\[
\varepsilon_D(a,\ell)=mQ_*\alpha^{1-m}+\frac{(D-1)\gamma^{-1}}{2(\alpha-1)}
\bigl(d^{-a}+2mQ_*q^{-\ell}\bigr).
\]
Choose first $a$ and then $\ell$ so large that
$C_1C_2\varepsilon_D(a,\ell)\le\frac12$; these choices depend only on
$q,r,D$.  Then Lemma~\ref{lem:interp} and \eqref{eq:budget} give
$\hmod\le C_1+\frac12(1+\hmod)+C_1\varepsilon_Dd^J\hh$, that is
\begin{equation}\label{eq:indepcase}
\hmod\le C(q,r,D)(1+\hh).
\end{equation}
This includes the case $E=K$, where there are no distinct embeddings.

\subsection{The dependent case}
Let $\cR=M\{\tau\}$.  Degrees of nonzero products add, and division with
the quotient on the left by a fixed right divisor is possible.  For
$\iota\in\mathcal I$ write $f_\iota=\iota f$ and
$Y_\iota=(\iota y_n)_{n\ge0}$.  If the rows \eqref{eq:rows} are dependent,
each block having full rank by \eqref{eq:indep}, there are nonzero
$U,V\in\cR$ of degree less than $m$ with $U(\iota y_n)=V(\jmath y_n)$ for
$n<N$.

\begin{lemma}\label{lem:infrel}
Then there are nonzero $U_1,V_1\in\cR$ of degree at most $(r+1)m$ with
$U_1Y_\iota=V_1Y_\jmath\ne0$ as infinite sequences.
\end{lemma}

\begin{proof}
Write $Uf_\iota=A_1U+R_1$ with $\deg R_1<\deg U$ and put
$W_1=Vf_\jmath-A_1V$; then $R_1(\iota y_n)=W_1(\jmath y_n)$ on a segment
shorter by one.  If one of $R_1,W_1$ vanishes, so does the other, the
segment being longer than its degree; otherwise repeat.  The degree on the
left strictly decreases and that on the right grows by at most $r$, so
after at most $m$ steps, with all degrees at most $(r+1)m$ and the segment
still longer than these (by the choice of $N$), we reach $U_1,V_1$ with
$U_1f_\iota=A_1U_1$, $V_1f_\jmath=A_1V_1$ and $U_1(1)=V_1(1)$.  Then the
two sequences satisfy the same recursion $s_{n+1}=A_1(s_n)$ with the same
initial term, and they are nonzero by \eqref{eq:indep}.
\end{proof}

Let the graph on $\mathcal I$ have an edge when \eqref{eq:rows} is
dependent; it is invariant under $G=\Gal(M/K)$, which acts transitively.  If
there is an edge, the component $\mathcal C$ of the identity has more than
one vertex.  For $\iota\in\mathcal C$ let $\cS_\iota=\{UY_\iota:U\in\cR\}$,
and put $\cS=\bigcap_{\iota\in\mathcal C}\cS_\iota$.

\begin{lemma}\label{lem:descent}
$\cS$ is generated by a nonzero $Z=PY_{\mathrm{id}}$ with
$\deg P\le(|\mathcal C|-1)(r+1)m$.  There is a separable additive $P^*$ of
degree $n_P\le(D-1)(r+1)m$ with $P^*(1)=1$ and a normalized module
$f'$ of rank $r$ with linear coefficient $\theta$, defined over a field $F'$
with $K\subseteq F'\subsetneq E$, such that $P^*\circ f=f'\circ P^*$ and $1$
is non-torsion for $f'$.
\end{lemma}

\begin{proof}
\emph{Common left multiples.}  Two nonzero $U,V\in\cR$ have a common left
multiple $BU=C'V\ne0$ with $\deg B\le\deg V$, $\deg C'\le\deg U$: the
equation $BU=C'V$ is a homogeneous linear system over $M$ in the
$\deg U+\deg V+2$ coefficients of $B$ and $C'$, with $\deg U+\deg V+1$
equations, so it has a nonzero solution, and then $B\ne0\ne C'$ as $\cR$
has no zero divisors.  The map $U\mapsto UY_\iota$ is injective by
\eqref{eq:indep}, and each $\cS_\iota$, hence $\cS$, is a left
$\cR$-module.

\emph{A nonzero element of $\cS$.}  Order the vertices of a spanning tree of
$\mathcal C$ as $\iota_0=\mathrm{id},\iota_1,\dots$ so that each
$\iota_{k+1}$ is joined in the tree to some $\iota_{i(k)}$ with $i(k)\le k$.
Suppose $Z^{(k)}=P_kY_{\mathrm{id}}\ne0$ lies in
$\cS_{\iota_0}\cap\dots\cap\cS_{\iota_k}$, with $\deg P_k\le k(r+1)m$; for
$k=0$ take $Z^{(0)}=Y_{\mathrm{id}}$.  Write $Z^{(k)}=RY_\iota$ with
$\iota=\iota_{i(k)}$, and let $UY_\iota=VY_{\iota_{k+1}}\ne0$ be the
relation of Lemma~\ref{lem:infrel} for the edge $(\iota,\iota_{k+1})$, with
$\deg U,\deg V\le(r+1)m$.  Take a common left multiple $BR=C'U$ with $\deg
B\le\deg U$.  Then
$Z^{(k+1)}:=BZ^{(k)}=BRY_\iota=C'UY_\iota=C'VY_{\iota_{k+1}}$ lies in
$\cS_{\iota_{k+1}}$, and in $\cS_{\iota_0},\dots,\cS_{\iota_k}$ as a left
multiple of $Z^{(k)}$; it equals $(BP_k)Y_{\mathrm{id}}$, which is nonzero,
of degree at most $(k+1)(r+1)m$.  After $|\mathcal C|-1$ steps we obtain a
nonzero element of $\cS$ of degree at most $(|\mathcal C|-1)(r+1)m$ in the
identity representation.

\emph{A generator.}  Let $Z=PY_{\mathrm{id}}$ be a nonzero element of $\cS$
with $\deg P$ minimal.  For $Z'=P'Y_{\mathrm{id}}\in\cS$, divide
$P'=Q_1P+R_1$ with $\deg R_1<\deg P$; then
$R_1Y_{\mathrm{id}}=Z'-Q_1Z\in\cS$, so $R_1=0$ by minimality, and
$Z'=Q_1Z$.  Thus $\cS=\cR Z$, and two generators differ by a factor of
degree zero, that is, a nonzero scalar.

\emph{Shift.}  Since $(U(\iota y_{n+1}))_n=(Uf_\iota)Y_\iota$, the shift of
sequences preserves each $\cS_\iota$, hence $\cS$, so
$\mathrm{shift}(Z)=A_0Z$ for some $A_0\in\cR$.  Writing $Z=P_\iota Y_\iota$
($\iota\in\mathcal C$, $P_{\mathrm{id}}=P$), injectivity gives
$P_\iota f_\iota=A_0P_\iota$, and $\deg A_0=r$.

\emph{Separability.}  Let $e_\iota$ be the lowest exponent of $\tau$ in
$P_\iota$, with coefficient $p_\iota$.  As $f_\iota$ has linear coefficient
$\iota\theta=\theta$, the lowest term of $P_\iota f_\iota$ is
$p_\iota\theta^{q^{e_\iota}}\tau^{e_\iota}$, and that of $A_0P_\iota$ is
$a_0p_\iota\tau^{e_\iota}$, where $a_0$ is the linear coefficient of $A_0$
(the lowest exponent of $A_0$ must be $0$).  So $a_0=\theta^{q^{e_\iota}}$,
and as $\theta$ is transcendental over $\Fq$ all $e_\iota$ are equal.
Suppose their common value is positive.  Let $Q_\iota$ be obtained from
$P_\iota$ by taking $q$-th roots of the coefficients and lowering each
exponent of $\tau$ by one, so that $P_\iota(x)=Q_\iota(x)^q$; the
equalities $P_\iota Y_\iota=P_{\mathrm{id}}Y_{\mathrm{id}}$ give
$Q_\iota Y_\iota=Q_{\mathrm{id}}Y_{\mathrm{id}}$, as the $q$-th power map is
injective.  So the homogeneous linear system over $M$, with infinitely many
equations, in the coefficients of tuples $(Q'_\iota)_{\iota\in\mathcal C}$
of degree less than $\deg P_\iota$ satisfying $Q'_\iota
Y_\iota=Q'_{\mathrm{id}}Y_{\mathrm{id}}$, has a nonzero solution over
$M^{1/q}$.  Its rank is that of a finite subsystem, so it has a nonzero
solution over $M$; by injectivity $Q'_{\mathrm{id}}\ne0$, and
$Q'_{\mathrm{id}}Y_{\mathrm{id}}$ is a nonzero element of $\cS$ of degree
less than $\deg P$, a contradiction.  So $e_\iota=0$, the $P_\iota$ are
separable, and $A_0$ has linear coefficient $\theta$.

\emph{Descent.}  The first entry $Z_0$ of $Z$ is nonzero, since otherwise
$Z_{n+1}=A_0(Z_n)$ would force $Z=0$.  An element $\gamma\in G$ acts on
sequences entrywise, with $\gamma(UY_\iota)=\gamma(U)Y_{\gamma\iota}$; if
$\gamma$ stabilizes $\mathcal C$, then $\gamma\cS=\cS$ and
$\cS=\gamma(\cR Z)=\cR\,\gamma Z$, so $\gamma Z=\lambda_\gamma Z$ with
$\lambda_\gamma\in M^\times$.  Hence the entries of $Z/Z_0$ lie in the fixed
field $F'$ of the stabilizer $G_{\mathcal C}$ of $\mathcal C$.  The group
$\Gal(M/E)$ fixes the identity embedding, hence stabilizes $\mathcal C$;
and for $\jmath\ne\mathrm{id}$ in $\mathcal C$, an element $\gamma\in G$ with
$\gamma\circ\mathrm{id}=\jmath$, which exists by transitivity, maps
$\mathcal C$ to the component of $\jmath$, which is $\mathcal C$.  So
$G_{\mathcal C}$ strictly contains $\Gal(M/E)$, and $K\subseteq
F'\subsetneq E$.  Put $P^*(X)=Z_0^{-1}P(X)$ and $f'(X)=Z_0^{-1}A_0(Z_0X)$.
Then $P^*\circ f=f'\circ P^*$, $P^*(1)=Z_0^{-1}P(y_0)=1$, $f'$ has degree
$r$ and linear coefficient $\theta$, and $f'^{\circ n}(1)=Z_n/Z_0$.  These
entries span an infinite-dimensional space over $\Fq$, the image under the
nonzero additive polynomial $P$ (which has finite zero set) of the span of
the $y_n$; so $1$ is non-torsion for $f'$.  By Lemma~\ref{lem:interp},
applied to $f'$, its coefficients lie in the field generated by
$Z_1/Z_0,\dots,Z_r/Z_0$, which is contained in $F'$.  Finally
$n_P=\deg P\le(|\mathcal C|-1)(r+1)m\le(D-1)(r+1)m$, as $|\mathcal
C|\le|\mathcal I|\le D$.
\end{proof}

\begin{lemma}\label{lem:isogheight}
In the situation of Lemma~\ref{lem:descent},
$\hh_{f'}(1)=q^{n_P}\hh_f(1)$ and
$\hmod(f)\le C(q,r,n_P)\bigl(1+\hmod(f')+\hh_{f'}(1)\bigr)$.
\end{lemma}

\begin{proof}
For a fixed additive $P^*(X)=\sum_{i=0}^{n_P}\beta_iX^{q^i}$ with
$\beta_{n_P}\ne0$, $h(P^*(z))=q^{n_P}h(z)+O_{P^*}(1)$.  Indeed, at a place
$v$ of a finite extension $F/k$ containing $z$ and the $\beta_i$ put
$\nu_v=\max_i\log^+|\beta_i|_v+\log^+|\beta_{n_P}^{-1}|_v$.  If
$\log|z|_v>\nu_v$, then
$(q^{n_P}-q^i)\log|z|_v>\log|\beta_i|_v-\log|\beta_{n_P}|_v$ for every
$i<n_P$ with $\beta_i\ne0$, so the top term dominates,
$\log|P^*(z)|_v=\log|\beta_{n_P}|_v+q^{n_P}\log|z|_v$, and
$\bigl|\log^+|P^*(z)|_v-q^{n_P}\log^+|z|_v\bigr|\le
\bigl|\log|\beta_{n_P}|_v\bigr|\le\nu_v$.  If $\log|z|_v\le\nu_v$, then
$\log^+|P^*(z)|_v\le\max_i(\log^+|\beta_i|_v+q^i\log^+|z|_v)
\le(q^{n_P}+1)\nu_v$ and $q^{n_P}\log^+|z|_v\le q^{n_P}\nu_v$.  In both
cases the difference is at most $(q^{n_P}+1)\nu_v$ in absolute value, and
summing over $v$ with the weights $\deg v/[F:k]$ gives
$|h(P^*(z))-q^{n_P}h(z)|\le(q^{n_P}+1)
\bigl(h([1:\beta_0:\dots:\beta_{n_P}])+h(\beta_{n_P})\bigr)$, as
$h(\beta^{-1})=h(\beta)$.  Applying this to
$f'^{\circ n}(1)=P^*(f^{\circ n}(1))$ and dividing by $d^n$ gives the first
identity.  For the second, the set $\ker P^*$ of zeros of $P^*$ is an $f$-stable
$\Fq$-space of dimension $n_P$; the characteristic polynomial
$a\in\Fq[T]$ of $f$ on it satisfies $f_a=QP^*$ with $Q$ separable of degree
$(r-1)n_P$, and then $P^*Q=f'_a$, so $\ker Q\subseteq f'[a]$.  Put
$y=f_a(1)=Q(1)\ne0$.  For $0\le j\le r$,
\[
\frac{f^{\circ j}(y)}{y}=\frac{Q(f'^{\circ j}(1))}{Q(1)}
=\prod_{\xi\in\ker Q}\frac{f'^{\circ j}(1)-\xi}{1-\xi},
\]
a product of at most $q^{(r-1)n_P}$ factors, where each $\xi$ is
torsion for $f'$, so $\hh_{f'}(\xi)=0$.
By \eqref{eq:hb} for $f'$, with $\hh_{f'}(\xi)=0$ and
$\hh_{f'}(f'^{\circ j}(1))=d^j\hh_{f'}(1)$, each factor has height at most
$6C_2(1+\hmod(f'))+(d^r+3)\hh_{f'}(1)$, so the entries
$f^{\circ j}(y)/y$, $0\le j\le r$, have height at most
$C(q,r,n_P)(1+\hmod(f')+\hh_{f'}(1))$.  They are the first $r+1$ points of
the orbit of the non-torsion marking $1$ of the normalized module
$y^{-1}fy$ ($y=f_a(1)$ with $a\ne0$), so Lemma~\ref{lem:interp} with
$N=r+1$ bounds the height of its coefficients by $C_1$ times
$1+\sum_{j\le r}h(f^{\circ j}(y)/y)$, and $\hmod(f)=\hmod(y^{-1}fy)$ is at
most that height divided by $q-1$.
\end{proof}

\subsection{Completion of the proof}
We prove by induction on $D$: for every normalized marked module $f$ with
non-torsion marking $1$ and $[E:k]\le D$,
\begin{equation}\label{eq:LD}
\hmod(f)\le C_D(1+\hh_f(1)).
\end{equation}
If all pairs \eqref{eq:rows} are independent, this is \eqref{eq:indepcase};
in particular it holds for $D=1$.  Otherwise Lemma~\ref{lem:descent} gives
$f'$ over $F'$ with $[F':k]<[E:k]$; by induction and
Lemma~\ref{lem:isogheight},
$\hmod(f)\le C(1+C_{D-1}(1+q^{n_P}\hh)+q^{n_P}\hh)$, and
$n_P\le(D-1)(r+1)m$ is bounded in terms of $q,r,D$.

\emph{No additive constant.}  If $[E:k]\le D$ and $\hh\le1$, then
\eqref{eq:LD} and \eqref{eq:hb} bound $h(b_i)$ and the degrees of the
$b_i$, so there are finitely many such normalized modules.  Indeed, if
$[k(z):k]\le D$, the coefficients of the monic minimal polynomial of $z$
over $k$ are, up to sign, the elementary symmetric functions of its roots in
a normal closure of $k(z)/k$, listed with multiplicity; these roots are
images of $z$ under automorphisms over $k$, so they have height $h(z)$, and
by the ultrametric inequality each coefficient has height at most
$D\,h(z)$.  An element $a/b$ of $k$ with coprime $a,b\in A$ has height
$\max\{\deg a,\deg b\}$, so only finitely many elements of $k$ have bounded
height, and only finitely many elements of bounded degree and height over
$k$ exist.  For each of these modules a non-torsion marking has positive
canonical height: if $\hh_f(1)=0$, \eqref{eq:hb} bounds the heights of all
$y_n$ in the fixed field $E$, so by the same finiteness two of them
coincide, and $1$ is torsion.  Let $\mu_D>0$ be the
minimum.  Combining with \eqref{eq:LD} and \eqref{eq:hb} in both cases
$\hh\le1$ and $\hh>1$ gives
$1+h([1:b_1:\dots:b_r])\le C'_D\hh$, which is \eqref{eq:B1}; by
Lemma~\ref{lem:interp} it implies $\hh\ge c(1+\hmod)$.

\emph{The discriminant.}  For a finite place $v$ of $L$ let
$n_v=\lceil\max_{a_i\ne0}(-\ord_v a_i)/w_i\rceil$ and
$\delta_v^{\min}=\ord_v(a_r)+(d-1)n_v\ge0$, the valuation of the leading
coefficient of a local integral minimal model; it is invariant under
conjugation by $L^\times$.  Put
\begin{equation}\label{eq:mindisc}
h_{\Delta,\min}(\phi/L)=\frac1{[L:k]}\sum_{v\nmid\infty}\deg v\,
\delta_v^{\min}.
\end{equation}
Computing in the model $f$, $n_v\le\max_i\log^+|b_i|_v$ and
$\delta_v^{\min}\le\ord_v^+(b_r)+(d-1)\max_i\log^+|b_i|_v$, so
$h_{\Delta,\min}(\phi/L)\le d\,h([1:b_1:\dots:b_r])$, and \eqref{eq:B1}
gives \eqref{eq:B2}.  \qed

\part*{Part III. Lower bounds of Lehmer type}

\section{Local distribution of a marked orbit}
\label{sec:local}

\subsection{Normalization}
\label{subsec:lehmernorm}
The notation of Parts~I and~II is not used in Part~III.  Here $F=\Fb$, $t$
is the separating element $\theta^{1/I}$ of $K$, $C$ is the curve of $K$,
$E=K(y)$, and $\cR$, $R_v$ and $P$ have the meanings given below.

Let $r\ge2$, $\phi$ and $x$ be as in Theorem~\ref{thm:C}, $d=q^r$, and
$F=\Fb$.  Choose $\gamma$ with $\gamma^{d-1}=a_r^{-1}$ and put
\[
y=x/\gamma,\qquad
f(X)=\gamma^{-1}\phi_T(\gamma X)=\theta X+\sum_{i=1}^{r-1}b_iX^{q^i}+X^d,
\qquad y_i=f^{\circ i}(y),
\]
with $b_0=\theta$, $b_r=1$, and for $L=\sum_il_iT^i\in A$ put
$z_L=f_L(y)=\sum_il_iy_i$.  Then $b_iy^{q^i-1}=a_ix^{q^i-1}$ and
$y^{d-1}=a_rx^{d-1}$, so the field $K$ of Theorem~\ref{thm:C} is
$F(\theta,b_1y^{q-1},\dots,b_{r-1}y^{q^{r-1}-1},y^{d-1})$, the ratios
$z_L/y$ lie in $K$ (they form the orbit of $1$ under the module
$y^{-1}fy$, whose coefficients lie in $K$), and $E=K(y)$ is a Kummer
extension of degree dividing $d-1$.  Let $C$ be the smooth projective curve
of $K$ over $F$, of genus $g$; write $\theta=t^I$ with $I$ maximal, so that
$t$ is separating, $s=[K:F(t)]$ and $N=[K:F(\theta)]=Is$.

For a point $v$ of $C$ let $\ell_v=-\ord_v$, extended to an algebraic
closure.  Changing the Kummer root multiplies each $z_L$ by a root of unity,
so $\ell_v(z_L)$ is well defined, lies in $\frac1{d-1}\mathbb Z$ when
$z_L\ne0$, and the product formula $\sum_v\ell_v(z_L)=0$ holds; the same is
true for homogeneous expressions of a common degree in the $y_i$.  Put
\[
e_v=\max(0,\ell_v(\theta)),\qquad
R_v=\max\Bigl(0,\max_{0\le i<r}\frac{\ell_v(b_i)}{d-q^i}\Bigr),\qquad
G_v(z)=\lim_{j\to\infty}d^{-j}\max(0,\ell_v(f^{\circ j}z)),
\]
omitting zero coefficients, and
\[
\cR=\sum_vR_v,\qquad \cH=\sum_vG_v(y),\qquad \mu=\cR/N .
\]
If $\ell_v(z)>R_v$ the term $z^d$ dominates and $G_v(z)=\ell_v(z)$;
otherwise either the orbit escapes later or $G_v(z)=0$.  Hence
\begin{equation}\label{eq:escape}
\begin{gathered}
\ell_v(z)\le\max(R_v,G_v(z)),\qquad G_v(fz)=dG_v(z),\\
G_v(z+w)\le\max(G_v(z),G_v(w)),\qquad G_v(z_L)=d^{\deg L}G_v(y)
\end{gathered}
\end{equation}
for $L\ne0$, the last because distinct escape rates do not cancel.
Computing heights on $E$ and noting that the scaling by $\gamma$ changes
ordinary heights by a bounded amount,
\begin{equation}\label{eq:Hnorm}
\cH=N\hh_\phi(x),\qquad \sum_ve_v=N,\qquad
\#\{v:e_v>0\}\le s,\qquad \cR\ge\frac{N}{d-1}.
\end{equation}
For the first identity: $\phi_{T^n}(x)=\gamma f^{\circ n}(y)$, so
$|h(\phi_{T^n}(x))-h(f^{\circ n}(y))|\le2h(\gamma)$; for $z\in E$ whose
pole sizes depend only on the point of $C$ below (as for $z_L$), the
convention of Section~\ref{sec:conv} gives
$h(z)=N^{-1}\sum_v\max(0,\ell_v(z))$; dividing by $d^n$ and letting
$n\to\infty$ (only finitely many $v$ have $R_v>0$ or $\ell_v(y)>0$)
gives $\hh_\phi(x)=N^{-1}\sum_vG_v(y)$.
Indeed $e_v>0$ exactly at the poles of $t$, which are at most $s$ in
number, and $R_v\ge e_v/(d-1)$.  A point $v$ with $e_v=0<R_v$ is called
\emph{finite bad}.  Implied constants in Part~III depend only on $q$ and
$r$.  There is a positive integer $B_0=B_0(q,r)$ such that the numbers
$R_v$, the pole sizes $\ell_v(z_L)$, and the numbers $u_v^\flat$ below lie
in $B_0^{-1}\mathbb Z$;
indeed $b_iy^{q^i-1}\in K$ and $y^{d-1}\in K$ give
$\ell_v(b_i)\in\frac1{d-1}\mathbb Z$, so
$B_0=(d-1)\prod_{1\le i<r}(d-q^i)(q^i-1)$ will do;
in particular every nonzero $R_v$ is at least
$1/B_0$.

\subsection{Moore determinants and adapted bases}
For $n\ge m$ let $X=(y_0,\dots,y_{n-1})$,
$W_m(X)=X\wedge X^{[q]}\wedge\dots\wedge X^{[q^{m-1}]}$ and
$S_m=1+q+\dots+q^{m-1}$.  Let $\Delta_{m,v}$ be the largest pole size at
$v$ of the Plücker coordinates of $W_m(X)$, and $h_m=\sum_v\Delta_{m,v}$.
As $W_m(X)=y^{S_m}W_m(X/y)$ and $X/y$ has entries in $K$, $h_m$ is the
degree of the pullback of $\mathcal O(1)$ by a Plücker map defined over $K$,
and $h_m\ge0$.

\begin{lemma}\label{lem:adapted}
Let $V$ be a finite-dimensional $\Fq$-space of elements of an extension of
the completion at $v$.  There is a basis $z_1,\dots,z_n$ of $V$ with pole
sizes $\lambda_1\ge\dots\ge\lambda_n$ such that every nonzero combination has
the pole size of the largest participating term.  For $V$ spanned by the
entries of $X$,
\[
\Delta_{m,v}=\sum_{i=1}^mq^{m-i}\lambda_i,\qquad\text{and}\qquad
(q-1)\,\ell_v\bigl(\det(z_j^{q^i})_{i<m,\,j\le m}\bigr)
=\sum_{0\ne z\in\langle z_1,\dots,z_m\rangle}\ell_v(z).
\]
\end{lemma}

\begin{proof}
Lift bases of the successive quotients in the filtration by pole
size, listing the lifts in decreasing order of pole size.  In a
nonzero combination the terms of greatest pole size have nonzero
sum in the corresponding quotient, proving the basis assertion.
For indeterminates $Z_1,\ldots,Z_m$ the Moore determinant satisfies
\[
 \det(Z_j^{q^i})_{0\le i<m,\,1\le j\le m}
 =\prod_{j=1}^m\ \prod_{a\in\Fq^{j-1}}
       (Z_j+a_1Z_1+\cdots+a_{j-1}Z_{j-1})
\]
as in \cite[Lemma~2.1]{Lan19}, with the factor for $j=1$
understood as $Z_1$.  Indeed, modulo any displayed linear factor
the columns are dependent because Frobenius fixes $\Fq$.
The factors are pairwise nonassociate and their number is $S_m$,
the degree of the determinant.  The coefficient of
$\prod_{j=1}^m Z_j^{q^{j-1}}$ is one on both sides, by taking the
diagonal on the left and comparing highest powers successively
from $Z_m$ down to $Z_1$ on the right.  Evaluated at independent
$z_j$, the factors are nonzero and represent each line of their
span once, with last nonzero coefficient one.  Each representative's
$q-1$ nonzero
scalar multiples have the same pole size.  Taking pole sizes
therefore gives the second identity.
In an adapted basis, the nonzero combinations of $z_{j_1},\dots,z_{j_m}$
($j_1<\dots<j_m$) in which $z_{j_\kappa}$ is the participating term of
smallest index, so that their pole size is $\lambda_{j_\kappa}$, number
$(q-1)q^{m-\kappa}$, so the Moore determinant of these elements has pole
size
$\sum_\kappa q^{m-\kappa}\lambda_{j_\kappa}$, maximal for $j_\kappa=\kappa$.
A change of basis of $V$ over $\Fq$ acts on Plücker coordinates by an
invertible matrix over $\Fq$, which preserves the largest pole size.
\end{proof}

\subsection{Comparison with torsion}
For a point $v$ put $A_v(u)=\max_{0\le i\le r}(\ell_v(b_i)+q^iu)$, the
logarithmic Gauss norm of $f$ at logarithmic radius $u$; that of
$f^{\circ j}$ is $A_v^{\circ j}$ (factor the outer polynomial and use
multiplicativity of Gauss norms).  We have $A_v(u)=du$ for $u\ge R_v$, and
$A_v$ is increasing and convex.  For a finite additive group $V$ let
$p_V(a)$ be the proportion of $z\in V$ with $\ell_v(z)\le a$; it is the
reciprocal of the number of cosets of the disc of radius $a$ that $V$ meets.
At a finite place put $u_v^\flat=\min_{1\le i\le r}(-\ell_v(b_i)/(q^i-1))$;
then $u_v^\flat\le0$, $u_v^\flat=0$ at finite places with $R_v=0$,
$A_v(u)\le u$ for $u\le u_v^\flat$, the disc
$\cD_v=\{z:\ell_v(z)\le u_v^\flat\}$ is an $A$-submodule stable under $f$,
and $-u_v^\flat\asymp R_v$ at finite bad places.

\begin{lemma}\label{lem:compare}
Let $V$ be a finite additive group on which the escape rate at $v$ is at
most $\epsilon$, let $j\ge1$, put $L_j=\max(R_v,d^j\epsilon)$,
$\rho=A_v^{-j}(L_j)$ and $Z=\ker f^{\circ j}$, and let $u=u_v^\flat$ at a
finite place and $u=-dR_v/(q-1)-je_v$ at an infinite place.  Then $u\le\rho$,
$p_V(a)\ge p_Z(a)$ for $\rho\le a\le L_j$, and
\[
\frac1{|V|}\sum_{z\in V}\max(\rho,\ell_v(z))
=\frac{L_j}{d^j}-\int_\rho^{L_j}(p_V(a)-p_Z(a))\,da
\le\frac{R_v}{d^j}+\epsilon .
\]
\end{lemma}

\begin{proof}
The slopes of $A_v$ are powers of $q$, so $A_v$ is a strictly increasing
bijection of $\mathbb R$, and $A_v^{-j}$ is defined.  As $f^{\circ j}$ is
monic of degree $d^j$ and separable, $f^{\circ j}(X)=\prod_{\beta\in Z}
(X-\beta)$, and by multiplicativity of Gauss norms
$A_v^{\circ j}(w)=\sum_{\beta\in Z}\max(w,\ell_v(\beta))$ for all $w$.

\emph{The cutoff.}  At a finite place $\ell_v(\theta)\le0$, so for
$w\le u_v^\flat$ every term of $A_v(w)$ is at most $w$: the linear term
because $\ell_v(\theta)\le0$, the term of index $i\ge1$ because
$\ell_v(b_i)\le-(q^i-1)u_v^\flat\le-(q^i-1)w$.  Hence $A_v^{\circ
j}(u_v^\flat)\le u_v^\flat\le0\le L_j$.  At an infinite place, for
$w\le-dR_v/(q-1)$ the term of index $i\ge1$ is
$\ell_v(b_i)+q^iw\le(d-q^i)R_v-(q^i-1)dR_v/(q-1)+w\le w$, so $A_v(w)\le
w+e_v$; starting from $u=-dR_v/(q-1)-je_v$ and iterating $j$ times, every
iterate stays at most $-dR_v/(q-1)$, and $A_v^{\circ j}(u)\le
-dR_v/(q-1)<L_j$.  In both cases $u\le\rho$, as $A_v^{\circ j}$ is
increasing and $A_v^{\circ j}(\rho)=L_j$.

\emph{The covering.}  Every root of $f^{\circ j}$ has escape rate $0$, hence
pole size at most $R_v\le L_j$ by \eqref{eq:escape}.  Every $z\in V$ has
$G_v(f^{\circ j}z)=d^jG_v(z)\le d^j\epsilon$, so $\ell_v(f^{\circ j}z)\le
\max(R_v,d^j\epsilon)=L_j$ by \eqref{eq:escape}.  Suppose that the least
pole size of $z-\alpha$, $\alpha\in Z$, were $w>\rho$, attained at
$\alpha_0$.  Then $\ell_v(z-\alpha)=\max(w,\ell_v(\alpha-\alpha_0))$ for all
$\alpha\in Z$, by the ultrametric inequality when $\ell_v(\alpha-\alpha_0)
\ne w$ and by the minimality of $w$ when it equals $w$.  As $Z$ is a group,
$\ell_v(f^{\circ j}z)=\sum_{\alpha\in Z}\ell_v(z-\alpha)
=\sum_{\beta\in Z}\max(w,\ell_v(\beta))=A_v^{\circ j}(w)>L_j$, a
contradiction.  So $V$ lies in the union of the discs of radius $\rho$
about the points of $Z$; in particular $V$ lies in the disc of radius
$L_j$.  For $\rho\le a\le L_j$ let $\mathbb D_a$ be the disc of radius $a$ about
$0$, an additive group.  Then $V\subseteq Z+\mathbb D_a$, so $V$ meets at most as
many cosets of $\mathbb D_a$ as $Z$ does, which is $1/p_Z(a)$; as $V$ is a group,
$p_V(a)$ is the reciprocal of the number of cosets of $\mathbb D_a$ that $V$
meets, and $p_V(a)\ge p_Z(a)$.

\emph{The means.}  For a finite set $S$ in the disc of radius $L_j$, the
mean of $\max(\rho,\ell_v)$ over $S$ is
$\rho+\int_\rho^{L_j}(1-p_S(a))\,da=L_j-\int_\rho^{L_j}p_S(a)\,da$.  For
$S=Z$ this mean is $|Z|^{-1}A_v^{\circ j}(\rho)=L_j/d^j$.  Subtracting the
two identities for $S=V$ and $S=Z$ gives the equality of the lemma, and the
inequality follows from $p_V\ge p_Z$ on $[\rho,L_j]$ and
$L_j/d^j=\max(R_v/d^j,\epsilon)\le R_v/d^j+\epsilon$.
\end{proof}

\subsection{Budgets}
Fix $n\ge m\ge1$, put $Q=q^m$, $\epsilon_v=d^{n-1}G_v(y)$ (a bound for the
escape rate on the span of $X$) and
\[
\cE_{m,n}=q^{-m}(\cR+mN)+d^{n-1}\cH .
\]

\begin{lemma}\label{lem:budget}
There are numbers $B_v\ge\epsilon_v$, with $\sum_vB_v\ll\cE_{m,n}$, such
that $\sum_v\Delta_{m,v}^+\ll q^m\cE_{m,n}$ and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $R_v\ll\lambda_v^++B_v$, where $\lambda_v=\max_{i<n}\ell_v(y_i)$;
\item $R_v^{1-r}\ll B_v$ at every finite bad place;
\item at a finite place, $B_v\ge\int_\rho^{L_j}(p_V-p_Z)\,da$ for every
$j\ge\lceil m/r\rceil$, with $V$ spanned by the first $m$ elements of an
adapted basis of the span of $X$, and similarly at an infinite place for
$j=\lceil m/r\rceil$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $V$ be spanned by the first $m$ elements of an adapted basis of the
span of $X$ at $v$, as in (c).  Then $|V|=Q$, every element of $V$ has
escape rate at most $\epsilon_v$ by \eqref{eq:escape}, and, by
Lemma~\ref{lem:adapted} (the element $0$ contributing $\rho$),
$\sum_{z\in V}\max(\rho,\ell_v(z))\ge\rho+(q-1)\Delta_{m,v}$.  Let $j$ be
as in (c).  Dividing by $Q$, Lemma~\ref{lem:compare} gives
\begin{equation}\label{eq:discr}
\frac{q-1}{Q}\Delta_{m,v}+\int_\rho^{L_j}(p_V-p_Z)\,da
\le\frac{R_v}{d^j}+\epsilon_v-\frac{\rho}{Q}.
\end{equation}
As $j\ge\lceil m/r\rceil$, $d^j=q^{rj}\ge Q$.  At a finite place, $-\rho\le-u_v^\flat=
\max(0,\max_{1\le i<r}\ell_v(b_i)/(q^i-1))\le\frac{d-1}{q-1}R_v$, by
Lemma~\ref{lem:compare} and the definitions of $u_v^\flat$ and $R_v$.  At
an infinite place $j=\lceil m/r\rceil\le m$, and $-\rho\le-u=
dR_v/(q-1)+je_v\le dR_v/(q-1)+me_v$.  So in all cases the right side of
\eqref{eq:discr} is at most $C(\epsilon_v+(R_v+me_v)/Q)$ with $C=C(q,r)\ge1$,
and the bound does not depend on $j$.  Put
\[
B_v=2C\Bigl(\epsilon_v+\frac{R_v+me_v}{Q}\Bigr)-\frac{q-1}{Q}\Delta_{m,v}.
\]
As the integral in \eqref{eq:discr} is nonnegative,
$(q-1)\Delta_{m,v}/Q\le C(\epsilon_v+(R_v+me_v)/Q)$; hence
$B_v\ge C(\epsilon_v+(R_v+me_v)/Q)\ge\epsilon_v$, and $B_v$ is at least the
integral in \eqref{eq:discr}, which is (c).  Summing over $v$, with
$\sum_v\epsilon_v=d^{n-1}\cH$, $\sum_ve_v=N$ and $\sum_v\Delta_{m,v}=h_m\ge0$
(by \eqref{eq:Hnorm} and Section~\ref{subsec:lehmernorm}), gives
$\sum_vB_v\le2C(d^{n-1}\cH+(\cR+mN)/Q)\ll\cE_{m,n}$.  The same bound for
$(q-1)\Delta_{m,v}/Q$, summed over the places where $\Delta_{m,v}>0$, gives
$\sum_v\Delta^+_{m,v}\ll q^m\cE_{m,n}$.

(a) Suppose $R_v>0$.  The value $R_v$ is attained by a term of index $i<r$
in its definition, so $\ell_v(b_i)+q^iR_v=dR_v$, and for $u$ slightly less
than $R_v$ this term exceeds $du$; so the slope of $A_v$ is less than $d$
to the left of $R_v$ and equals $d$ to the right.  The slope of
$A_v(u)=\sum_{\beta\in\ker f}\max(u,\ell_v(\beta))$ to the right of $u$ is
the number of roots of $f$ of pole size at most $u$, so $f$ has a root of
pole size exactly $R_v$.  This root lies in $Z$, so for $a<R_v$ the group
$Z\cap\mathbb D_a$ is a proper subgroup of $Z$, of index at least $q$, and
$p_Z(a)\le1/q$.  Suppose $\epsilon_v\le R_v/d$.  Then $L_j=\max(R_v,
d^j\epsilon_v)\le d^{j-1}R_v=A_v^{\circ(j-1)}(R_v)$, as $A_v(u)=du$ for $u\ge
R_v$, so $\rho\le A_v^{-1}(R_v)\le R_v/d$, the last because $A_v(u)\ge du$
for $u\ge0$.  If moreover $\lambda_v\le R_v/2$, then every element of $V$
has pole size at most $R_v/2$, so $p_V=1$ on $[R_v/2,R_v)\subseteq
[\rho,L_j]$, and (c) gives $B_v\ge(1-1/q)R_v/2$.  In the remaining cases
$B_v\ge\epsilon_v>R_v/d$ or $\lambda_v^+>R_v/2$.  In all cases
$R_v\le\max(2B_v/(1-1/q),dB_v,2\lambda_v^+)\ll\lambda_v^++B_v$.

(b) At a finite bad place put $u_*=u_v^\flat<0$.  The term of $A_v$ of the
index $i\ge1$ that attains the minimum in the definition of $u_v^\flat$ equals
$u_*$ at $u_*$ and exceeds $u$ for $u>u_*$, while the other terms are at
most $u$ for $u\le u_*$ (see the proof of Lemma~\ref{lem:compare}).  So
$A_v(u_*)=u_*$, and on $(u_*,\infty)$ the linear term never attains the
maximum, so the slopes of $A_v$ there lie between $q$ and $d$.  Put
$\rho_i=A_v^{-i}(R_v)$ and $w_i=\rho_i-u_*>0$.  As
$w_i=A_v(\rho_{i+1})-A_v(u_*)$ lies between $qw_{i+1}$ and $dw_{i+1}$,
we get $w_i/d\le w_{i+1}\le w_i/q$; and $w_0=R_v-u_*\ll R_v$, as
$-u_v^\flat\ll R_v$.  Put $\beta=1/(4B_0)$ and let $i_0$ be the first index
with $w_{i_0}\le\beta$.  As $w_0>R_v\ge1/B_0>\beta$, we have $i_0\ge1$,
$w_{i_0}\ge w_{i_0-1}/d>\beta/d$, and $\beta<w_{i_0-1}\le q^{1-i_0}w_0$, so
$q^{i_0}<qw_0/\beta\ll R_v$.  The interval
$\mathcal J=[\rho_{i_0}-\beta/(4d),\rho_{i_0}]$ lies strictly between the
consecutive points $u_*$ and $u_*+1/B_0$ of $B_0^{-1}\mathbb Z$, since
$\rho_{i_0}-\beta/(4d)>u_*+\beta/d-\beta/(4d)$ and
$\rho_{i_0}\le u_*+\beta$; and
$\rho_{i_0}-\rho_{i_0+1}=w_{i_0}-w_{i_0+1}\ge w_{i_0}(1-1/q)>\beta/(2d)$.

If $\epsilon_v>R_v/d^{i_0+1}$, then $B_v\ge\epsilon_v>R_v/(d\,q^{ri_0})
\gg R_v^{1-r}$.  Otherwise take $j\ge\max(i_0+1,\lceil m/r\rceil)$ in (c).
Then $L_j\le d^{j-i_0-1}R_v=A_v^{\circ(j-i_0-1)}(R_v)$, so
$\rho\le\rho_{i_0+1}<\rho_{i_0}-\beta/(4d)$, and $\mathcal
J\subset[\rho,L_j]$.

We bound $p_Z$ near $\rho_{i_0}$.  Every $z\in Z$ has $f^{\circ
i_0}(z)\in\ker f^{\circ(j-i_0)}$, of pole size at most $R_v$; by the
covering argument of Lemma~\ref{lem:compare}, with $i_0$ and $R_v$ in place
of $j$ and $L_j$, $Z$ lies in the union of the discs of radius $\rho_{i_0}$
about the points of $\ker f^{\circ i_0}$.  The right slope of $A_v^{\circ
i_0}(u)=\sum_{\beta'\in\ker f^{\circ i_0}}\max(u,\ell_v(\beta'))$ at
$\rho_{i_0}$ is the number of roots of $f^{\circ i_0}$ in the disc of
radius $\rho_{i_0}$ about $0$, and it is at least $q^{i_0}$, by the chain
rule and the slope bound on $(u_*,\infty)$, which $A_v$ maps to itself.
So these discs are at most $d^{i_0}/q^{i_0}$ cosets of $\mathbb D_{\rho_{i_0}}$,
and $p_Z(\rho_{i_0})\ge(q/d)^{i_0}$.  Next, $A_v^{\circ i_0}$ is convex and
increasing with $A_v^{\circ i_0}(\rho_{i_0})=R_v$, and $A_v$ has a larger
slope to the right of $R_v$ than to the left (part (a)), so
$A_v^{\circ(i_0+1)}$ has a larger slope to the right of $\rho_{i_0}$ than
to the left; hence $f^{\circ(i_0+1)}$, whose zeros lie in $Z$, has a root
of pole size exactly $\rho_{i_0}$.  For $a<\rho_{i_0}$ the group $Z\cap
\mathbb D_a$ is then a proper subgroup of $Z\cap\mathbb D_{\rho_{i_0}}$, and $p_Z(a)\le
p_Z(\rho_{i_0})/q$.

On the other hand $p_V$ is constant on $(u_*,u_*+1/B_0)\supset\mathcal J$,
as the pole sizes of elements of $V$ lie in $B_0^{-1}\mathbb Z$, and
$p_V(\rho_{i_0})\ge p_Z(\rho_{i_0})$ by Lemma~\ref{lem:compare}.  So
$p_V(a)-p_Z(a)\ge(1-1/q)p_Z(\rho_{i_0})\ge(1-1/q)(q/d)^{i_0}$ for $a$ in
$\mathcal J$ other than its right end.  Integrating over $\mathcal J$ and
using (c) gives $B_v\ge\frac{\beta}{4d}(1-\frac1q)(q/d)^{i_0}$, and
$(q/d)^{i_0}=(q^{i_0})^{1-r}\gg R_v^{1-r}$.
\end{proof}

\begin{proposition}\label{prop:onepole}
Let $m\ge2$ and put $P=\max_vR_v+\sum_{v\ \mathrm{finite\ bad}}R_v^{1-r}$.
Then $P\ll q^{-m}(\cR+mN)+d^m\cH$.
\end{proposition}

\begin{proof}
Take $n=m+1$, so $X=(y_0,\dots,y_m)$.  Fix a point $v$ and choose an
adapted basis $z_1,\dots,z_{m+1}$ of the span of $X$ at $v$; these are
$\Fq$-linear combinations of the $y_i$, hence global elements, although the
choice depends on $v$.  By Lemma~\ref{lem:adapted} with $m+1$ in place of
$m$, $\Delta_{m+1,v}=q^m\lambda_1+\sum_{i=2}^{m+1}q^{m+1-i}\lambda_i=
q^m\lambda_v+\Delta'$, where $\lambda_1=\lambda_v$ and $\Delta'$ is the pole
size at $v$ of the Moore determinant $\det(z_j^{q^i})_{i<m,\,2\le j\le
m+1}$.  That determinant is nonzero, as $z_2,\dots,z_{m+1}$ are linearly
independent over $\Fq$; it is a homogeneous expression of degree $S_m$ in
the $y_i$, and a linear combination over $\Fq$ of the Plücker coordinates
of $W_m(X)$, as the $z_j$ arise from the $y_i$ by a matrix in
$\GL_{m+1}(\Fq)$.  So its pole size at every $w$ is at most $\Delta_{m,w}$,
and by the product formula
\[
-\Delta'=\sum_{w\ne v}\ell_w\bigl(\det(z_j^{q^i})\bigr)
\le\sum_w\Delta^+_{m,w} .
\]
Hence $q^m\lambda_v^+\le\Delta^+_{m+1,v}+\sum_w\Delta^+_{m,w}$.  By
Lemma~\ref{lem:budget}, applied with $(m+1,n)$ and with $(m,n)$,
$\Delta^+_{m+1,v}\ll q^{m+1}\cE_{m+1,m+1}$ and
$\sum_w\Delta^+_{m,w}\ll q^m\cE_{m,m+1}$, and both $\cE$'s are
$\ll q^{-m}(\cR+mN)+d^m\cH$.  So
\[
\lambda_v^+\ll q^{-m}(\cR+mN)+d^m\cH\qquad\text{for every }v.
\]
By Lemma~\ref{lem:budget}(a) with $(m,n)$, $R_v\ll\lambda_v^++B_v\le
\lambda_v^++\sum_wB_w$, which bounds $\max_vR_v$; and by
Lemma~\ref{lem:budget}(b), $\sum_{v\ \mathrm{finite\ bad}}R_v^{1-r}\ll
\sum_vB_v\ll\cE_{m,m+1}$.  Adding the two bounds proves the claim.
\end{proof}

\begin{corollary}\label{cor:onepole}
Put $b=\max(1,\cR/P)$.  Then
$\hh_\phi(x)\gg\mu\,b^{-(r+1)}(1+\log(2b)/\mu)^{-r}$.
\end{corollary}

\begin{proof}
As every nonzero $R_v$ is at least $1/B_0$, each term $R_v^{1-r}$ of $P$
is at most $B_0^{r-1}\le B_0^rR_v$, so $P\le(1+B_0^r)\cR$ and
$\cR/P\le b\le(1+B_0^r)\cR/P$; and $\mu\ge1/(d-1)$ by \eqref{eq:Hnorm}.
Let $C_P$ be the implied constant of Proposition~\ref{prop:onepole}, and
let $m\ge2$ be least with $q^m\ge C_*b(1+\log(2b)/\mu)$, where $C_*$ is a
large constant.  Then $q^m\le qC_*b(1+\log(2b)/\mu)\ll b(1+\log 2b)$, so
$m\le C'(1+\log(2b))$ and $1+m/\mu\le C''(1+\log(2b)/\mu)$, using
$1/\mu\le d-1$.  Hence
\[
C_Pq^{-m}(\cR+mN)=C_Pq^{-m}\cR(1+m/\mu)\le\frac{C_PC''}{C_*}\cdot
\frac{\cR}{b}\le\frac{C_PC''}{C_*}\,P\le\frac P2
\]
for $C_*$ large, as $b\ge\cR/P$; here $C'$ and $C''$ grow only like
$1+\log C_*$, so $C_*\ge2C_PC''$ holds for $C_*$ large, and $C_*\ge q^2$
makes $m\ge2$ automatic.  Proposition~\ref{prop:onepole} then gives $P\le
P/2+C_Pd^m\cH$, so $\cH\ge P/(2C_Pq^{rm})$.  With $P\ge\cR/b$ and
$q^m\ll b(1+\log(2b)/\mu)$ this is
$\cH\gg\cR\,b^{-(r+1)}(1+\log(2b)/\mu)^{-r}$, and dividing by $N$, as
$\cH=N\hh_\phi(x)$ and $\cR=N\mu$, gives the claim.
\end{proof}

\section{Rigidity of relations and the different}
\label{sec:ore}

\subsection{Relations between two orbits}
Let $\Omega_1$ be an algebraically closed field containing all data below
and $\mathcal A=\Omega_1\{\tau\}$; degrees are $\tau$-degrees.  Nonzero
products have additive degrees, so $\mathcal A$ has no zero divisors, and
two nonzero elements $U,V$ have a common left multiple $C_1U=D_1V\ne0$ with
$\deg C_1\le\deg V$, $\deg D_1\le\deg U$, by the linear-algebra argument in
the proof of Lemma~\ref{lem:descent}.  As $\Omega_1$ is perfect, division
with remainder holds on both sides: if $B\ne0$ has degree $d_B$ and leading
coefficient $\beta_0$, and $U$ has degree $d_U\ge d_B$ and leading
coefficient $\gamma_0$, then
$U-\gamma_0\beta_0^{-q^{d_U-d_B}}\tau^{d_U-d_B}B$ and
$U-B\,(\gamma_0/\beta_0)^{q^{-d_B}}\tau^{d_U-d_B}$ have degree less
than $d_U$.  Hence a nonzero right ideal $I$ equals $W_0\mathcal A$ for any
$W_0\in I$ of least degree; in particular $U\mathcal A+V\mathcal A=W_0\mathcal A$
with $W_0$ a common left divisor of $U$ and $V$, so if $U$ and $V$ have no
common nonunit left divisor, then $W_0\in\Omega_1^\times$ and $US+VS'=1$ for
some $S,S'\in\mathcal A$ (the right B\'ezout identity).  Finally,
$\mathcal A$ lies in the ring $\Omega_1((\tau^{-1}))$ of twisted Laurent
series, which is a skew field as $\Omega_1$ is perfect
\cite[proof of Proposition~3.5]{Poo21}, and the left fractions $B^{-1}A_1$,
$B\ne0$, form a skew subfield, the \emph{skew field of left fractions}: if
$N_1B=N_2\tilde B\ne0$, then
$B^{-1}A_1+\tilde B^{-1}\tilde A=(N_1B)^{-1}(N_1A_1+N_2\tilde A)$; if $A_1\ne0$
and $N_1A_1=N_2\tilde B$ with $N_1\ne0$, then
$B^{-1}A_1\cdot\tilde B^{-1}\tilde A=(N_1B)^{-1}N_2\tilde A$; and
$(B^{-1}A_1)^{-1}=A_1^{-1}B$.  Let $f$, $g$ be monic
$\Fq$-linear polynomials of $\tau$-degree $r$ with the same coefficient
$\theta$ of $\tau^0$, transcendental over $\Fq$, and let
$X_i=f^{\circ i}(x_0)$, $Y_i=g^{\circ i}(y_0)$, $0\le i<n$, with each list
linearly independent over $\Fq$, where $n=2m+r$.

\begin{lemma}\label{lem:relspace}
Suppose $UX_i+VY_i=0$ for $0\le i<n$ with $\deg U,\deg V<m$ and $(U,V)\ne0$,
and choose such a pair with $a=\max(\deg U,\deg V)$ minimal.  Then $U$ and
$V$ have nonzero coefficient of $\tau^0$, $UfU^{-1}=VgV^{-1}$ in the skew
field, and the relations of this kind are exactly the
$\Omega_1$-combinations of $\tau^j(U,V)$, $0\le j<m-a$.
\end{lemma}

\begin{proof}
Both $U$, $V$ are nonzero by independence.  Take $C_1Uf=D_1U$; subtracting
$D_1$ applied to the relation from $C_1$ applied to the shifted relation
gives $(C_1Vg-D_1V)Y_i=0$ for $i<n-1$, of degree at most $2m-2+r<n-1$, so
$C_1Vg=D_1V$, and $UfU^{-1}=C_1^{-1}D_1=VgV^{-1}$.  Let $c\tau^e$, $c'\tau^{e'}$, $\alpha\tau^u$ and $\beta\tau^{u'}$
be the lowest terms of $C_1$, $D_1$, $U$ and $V$, respectively.
Since $\tau b=b^q\tau$ and the coefficient of $\tau^0$ in both $f$
and $g$ is $\theta\ne0$, the lowest exponents in $C_1Uf=D_1U$ give
$e+u=e'+u$, hence $e'=e$.  Comparing the coefficients of $\tau^{e+u}$
in $C_1Uf=D_1U$ and of $\tau^{e+u'}$ in $C_1Vg=D_1V$ gives
\[
 c\alpha^{q^e}\theta^{q^{e+u}}=c'\alpha^{q^e},\qquad
 c\beta^{q^e}\theta^{q^{e+u'}}=c'\beta^{q^e}.
\]
Cancelling nonzero factors gives
$\theta^{q^{e+u}}=c'/c=\theta^{q^{e+u'}}$, so $u=u'$ by
transcendence of $\theta$ over $\Fq$.  If $u>0$, taking $q^u$-th
roots of the coefficients in $\Omega_1$ gives $U=\tau^u U_*$ and
$V=\tau^u V_*$.  Then $(U_*X_i+V_*Y_i)^{q^u}=0$ for every $i<n$,
so $(U_*,V_*)$ is a nonzero relation of maximum degree $a-u<a$,
contradicting minimality.  Thus $u=u'=0$.  For another relation $(U',V')$, eliminating $X$
by a common left multiple of $U$ and $U'$ gives a relation on $Y$ of degree
at most $2m-2$, which vanishes; so $(U',V')=R_1(U,V)$ in the skew field.
Dividing $U'$ by $U$ on the right, $U'=Q_1U+U_r$, the pair
$(U'-Q_1U,V'-Q_1V)$ is a relation with both degrees smaller than those of
$(U,V)$ (their degree difference is fixed), hence zero.
\end{proof}

\begin{lemma}\label{lem:noinner}
If $R_1$ is in the skew field, $P_1\in\mathcal A$ has degree $<r$, and
$R_1g-\theta R_1=P_1$, then $R_1=P_1=0$.
\end{lemma}

\begin{proof}
Suppose $R_1=B^{-1}A_1\ne0$ with $\deg B$ minimal, so $A_1,B$ have no
common nonunit left divisor.  Then $A_1g-BP_1=(B\theta B^{-1})A_1$ and
$(B\theta B^{-1})B=B\theta$; by the right B\'ezout identity $c:=B\theta
B^{-1}$ is a polynomial, of degree zero, so $c\in\Omega_1$, and $B\theta=cB$
forces $B=\beta\tau^{e}$.  If $e>0$, then $A_1$ has nonzero constant
coefficient, and comparing constant coefficients in $A_1g-BP_1=cA_1$ gives
$c=\theta$, while $B\theta=cB$ gives $c=\theta^{q^e}$, which is impossible.
So $R_1$ is a polynomial, and $\deg(R_1g)=\deg R_1+r$ exceeds the degrees of
$\theta R_1$ and $P_1$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:deriv}
In the situation of Lemma~\ref{lem:relspace} let $l=m-a$, and suppose
$Z_{i+1}=\theta Z_i+P_1(Y_i)$ with $\deg P_1<r$ and $(P_1,Z_0)\ne(0,0)$.
Then the rows $Z^{[q^j]}$, $0\le j<l$, are linearly independent modulo the
span of the first $m$ Moore rows of $X$ and of $Y$.
\end{lemma}

\begin{proof}
Otherwise $A_1X_i+B_1Y_i+H_0Z_i=0$ for $i<n$, with $\deg A_1,\deg B_1<m$,
$H_0\ne0$, $\deg H_0<l$.  Take $C_0H_0=D_0H_0\theta$ with $\deg C_0,
\deg D_0\le l-1$; subtracting $D_0$ applied to the shifted relation from
$C_0$ applied to the relation gives $A_2X_i+B_2Y_i=0$ for $i<n-1$, with
$A_2=C_0A_1-D_0A_1f$ and $B_2=C_0B_1-D_0B_1g-D_0H_0P_1$, of degrees at most
$m+l-2+r$.  Eliminating $X$ with the minimal pair raises the degree by at
most $a$, to $2m-2+r<n-1$, so with $J_1=-U^{-1}V$ (which satisfies
$fJ_1=J_1g$) we get $A_2J_1+B_2=0$.  Putting $W_1=A_1J_1+B_1$, this reads
$C_0W_1-D_0W_1g=D_0H_0P_1$, and with $C_0=D_0H_0\theta H_0^{-1}$ we find
that $R_1=-H_0^{-1}W_1$ satisfies $R_1g-\theta R_1=P_1$.  By
Lemma~\ref{lem:noinner}, $P_1=0$ and $W_1=0$.  Then $Z_i=\theta^iZ_0$ with
$Z_0\ne0$, and eliminating $A_1X+B_1Y=A_1U^{-1}(UX+VY)$ exactly leaves a
nonzero polynomial of degree at most $a+\deg H_0\le m-1$ vanishing on the
independent elements $Z_0,\theta Z_0,\dots,\theta^{n-1}Z_0$, which is
impossible.
\end{proof}

\subsection{An upper bound for the different}
We use standard facts on curves and on the surface $C\times C$ over the
algebraically closed field $F$.  The canonical divisor of $C$ has degree
$2g-2$ \cite[IV, Example~1.3.3]{Har77}.  The normal bundle of the
diagonal $\Delta_C$ is $(T_C\oplus T_C)/T_C\simeq T_C$ by the difference
map, so $\Delta_C^2=2-2g$
\cite[V, Example~1.4.1 and Exercise~1.6(a)]{Har77}.
Effective divisors without a common component meet nonnegatively by
bilinearity and \cite[V, Proposition~1.4]{Har77}.
Let $\Gamma=\{(P_1,P_2):t(P_1)=t(P_2)\}$, the pullback of the diagonal of
$\mathbb P^1\times\mathbb P^1$ under $t\times t$.  As the diagonal of
$\mathbb P^1\times\mathbb P^1$ is linearly equivalent to
$\{\mathrm{pt}\}\times\mathbb P^1+\mathbb P^1\times\{\mathrm{pt}\}$,
$\Gamma$ is linearly equivalent to $p_1^*t^*(\mathrm{pt})+p_2^*t^*(\mathrm{pt})$,
a sum of pullbacks of base-point-free divisors; so $\Gamma$ meets every
curve on $C\times C$ nonnegatively, and $\Gamma\cdot\Delta_C=2s$.
The first projection $\Gamma=C\times_{\mathbb P^1}C\to C$ is finite flat
by base change from $t$.  Each component of $\Gamma$ therefore dominates
$C$ under $p_1$, and under $p_2$ by symmetry; the generic fibre $\operatorname{Spec}(K\otimes_{F(t)}K)$ is
reduced by separability.  Thus $\Gamma$ is generically reduced along
each component and contains $\Delta_C$ with multiplicity one.  Put
$\Gamma_0=\Gamma-\Delta_C$, an effective divisor whose projections to the
two factors have degree $s-1$.  Take $n=2m+r$.

\begin{proposition}\label{prop:diffup}
$q^{m-1}(2g-2+2s)\le2(s-1)h_m$; hence $2g-2+2s\ll s\cE_{m,2m+r}$.
\end{proposition}

\begin{proof}
\emph{The sections.}  Let $u=X/y\in K^n$ and let $p_I$, $|I|=m$, be the
Plücker coordinates of $W_m(u)$, the $m\times m$ minors of the matrix
$(u_j^{q^i})_{i<m,\,j<n}$.  Fix $I_0$ with $p_{I_0}\ne0$; the rational map
$C\to\mathbb P(\bigwedge^mF^n)$ given by the $p_I$ extends to a morphism,
and the pullback $\mathcal H_m$ of $\mathcal O(1)$ is $\mathcal O_C(D_0)$,
where $D_0$ is the divisor with coefficient
$\max_I(-\ord_v(p_I/p_{I_0}))$ at $v$; its degree is
$h_m=\sum_v\Delta_{m,v}$, as $W_m(X)=y^{S_m}W_m(u)$ and
$\sum_v\ell_v(y)=0$.  On $C\times C$ consider the $2m\times n$ matrix whose
first $m$ rows are $u(P_1)^{[q^i]}$ and whose last $m$ rows are
$u(P_2)^{[q^i]}$, $i<m$, and its $2m\times2m$ minors $\mu_{J}$.  By the
Laplace expansion along the first $m$ rows, $\mu_J=\sum_{I\subset J}\pm
p_I(P_1)\,p_{J\setminus I}(P_2)$, so $\mu_J/(p_{I_0}(P_1)p_{I_0}(P_2))$ is a
global section of $\mathcal L=\mathcal O(p_1^*D_0+p_2^*D_0)=p_1^*\mathcal
H_m\otimes p_2^*\mathcal H_m$.  By the projection formula,
$\mathcal L\cdot\Gamma_0=2(s-1)h_m$.

\emph{Orders along a component.}  Let $\mathcal B$ be an irreducible
component of $\Gamma$; both projections of $\mathcal B$ to $C$ are
surjective.  We compute the least order of the $\mu_J$ along $\mathcal B$
at its generic point.  There we fix the first point $P_1$, generic on $C$,
and work over an algebraically closed field $\Omega_1$ containing its
residue field.  The function $\varepsilon=t(P_2)-t(P_1)$ is a local
equation of $\Gamma$, which is reduced there, so it has order one along
$\mathcal B$, and near the second point $P_2^0$ of the generic point of
$\mathcal B$ it is a local parameter on the second factor, as $t$ is
\'etale at $P_2^0$.  We may compute with $X$ in place of $u$: the minors
change by the factor $(y(P_1)y(P_2))^{S_m}$, a unit at the generic point.
Let $X=X(P_1)$, the orbit of $y(P_1)$ under the module $f$ at $P_1$, and
expand the orbit at the second point as $Y(\varepsilon)=Y+\varepsilon
Z+O(\varepsilon^2)$, where $Y=X(P_2^0)$ is the orbit of $y(P_2^0)$ under
the module $g$ at $P_2^0$.  On $\Gamma$ the two values of $\theta=t^I$
agree, so $f$ and $g$ are monic of $\tau$-degree $r$ with the same
coefficient $\theta$ of $\tau^0$, transcendental over $\Fq$, and the two
lists are linearly independent over $\Fq$; so Section~\ref{sec:ore} applies.

If the $2m$ rows $X^{[q^i]}$, $Y^{[q^i]}$, $i<m$, are linearly independent,
some minor is a unit and the order is $0$.  Otherwise let $(U,V)$ be the
pair of Lemma~\ref{lem:relspace}, with $a=\max(\deg U,\deg V)$ and $l=m-a$.
For $j<l$ the row
\[
R_j(\varepsilon)=(\tau^jU)X+(\tau^jV)Y(\varepsilon)
=\bigl(UX+VY(\varepsilon)\bigr)^{[q^j]}
\]
is a combination of the $2m$ rows with coefficients independent of
$\varepsilon$; its coefficient on $Y(\varepsilon)^{[q^j]}$ is $V_0^{q^j}$,
where $V_0\ne0$ is the coefficient of $\tau^0$ in $V$, and its other
coefficients on the second block are on rows $Y(\varepsilon)^{[q^i]}$ with
$i>j$.  Replacing $Y(\varepsilon)^{[q^j]}$ by $R_j(\varepsilon)$ for each
$j<l$ is therefore a row operation of determinant $\prod_{j<l}V_0^{q^j}$, a
nonzero constant, and it multiplies every minor by that constant.  As
$UX+VY=0$,
\[
UX+VY(\varepsilon)=V\bigl(Y(\varepsilon)-Y\bigr)
=V_0\varepsilon Z+O(\varepsilon^2),\qquad
R_j(\varepsilon)=\varepsilon^{q^j}\bigl(V_0^{q^j}Z^{[q^j]}+O(\varepsilon)
\bigr),
\]
since $V(x)=V_0x+(\text{terms in }x^{q^i},\ i\ge1)$.  Dividing the row
$R_j$ by $\varepsilon^{q^j}$ and setting $\varepsilon=0$ gives the rows
$X^{[q^i]}$ ($i<m$), $Y^{[q^i]}$ ($l\le i<m$) and $V_0^{q^j}Z^{[q^j]}$
($j<l$).  The first $2m-l$ of them are independent: by
Lemma~\ref{lem:relspace} the relations among $X^{[q^i]},Y^{[q^i]}$
($i<m$) form a space of dimension $l$, so these rows span a space of
dimension $2m-l$, and the relations $R_j(0)=0$ express each $Y^{[q^j]}$,
$j<l$, by downward induction on $j$, through the others.  Differentiating
$Y_{i+1}(\varepsilon)=g_\varepsilon(Y_i(\varepsilon))$, where
$g_\varepsilon$ is the module at the second point, gives
$Z_{i+1}=\theta Z_i+P_1(Y_i)$ with
$P_1=\partial\theta+\sum_{i=1}^{r-1}(\partial b_i)\tau^i$ and
$\partial=d/d\varepsilon$; the leading coefficient $1$ and the $q^i$-th
powers have zero derivative.  If $P_1=0$ and $Z_0=0$, then $\partial$ kills
$\theta$, the $b_i$ and $y$ at the second point, which generate the field
$E\supseteq K\ni t$, hence kills $t$; but $\partial t=1$.  So
Lemma~\ref{lem:deriv} applies: the $l$ rows $Z^{[q^j]}$ are independent
modulo the span of the $X^{[q^i]}$, $Y^{[q^i]}$, $i<m$.  Hence the $2m$ rows
at $\varepsilon=0$ are independent, some minor of the divided matrix is a
unit, and the least order of the $\mu_J$ along $\mathcal B$ is exactly
$S_l=\sum_{j<l}q^j$.

On $\Delta_C$ we have $Y=X$, the pair $(1,-1)$ is a relation, $a=0$ and
the order is $S_m$.  Conversely, suppose $a=0$, so that $Y=cX$ with $c$ a
nonzero scalar.  Then $g(cX_i)=g(Y_i)=Y_{i+1}=cX_{i+1}=cf(X_i)$ for
$i<n-1$, and the additive polynomial $g(cZ)-cf(Z)$, of degree at most $d$,
vanishes on more than $r$ independent elements, so $g(cZ)=cf(Z)$.
Comparing coefficients, $b_i(P_2^0)c^{q^i}=cb_i(P_1)$ and $c^{d-1}=1$, and
with $y(P_2^0)=Y_0=cX_0=cy(P_1)$ the generators $\theta$,
$b_iy^{q^i-1}$ and $y^{d-1}$ of $K$ take the same values at $P_1$ and
$P_2^0$.  As these generate the function field of $C$, the generic point of
$\mathcal B$ lies on the diagonal, and $\mathcal B=\Delta_C$.  So on every
component $\mathcal B\subseteq\Gamma_0$ the least order is $0$ or
$S_{m-a}\le S_{m-1}$.

\emph{Intersection.}  Since $F$ is infinite and $\Gamma$ has finitely many
components, some $F$-linear combination $\sigma$ of the sections
$\mu_J/(p_{I_0}(P_1)p_{I_0}(P_2))$ has, along each component, the least
order of the $\mu_J$ there: on each component the combinations of larger
order form a proper subspace.  So $\mathrm{div}(\sigma)=S_m\Delta_C+
\sum_{\mathcal B}\mu_{\mathcal B}\mathcal B+\mathcal D'$, the sum over the
components $\mathcal B$ of $\Gamma_0$, with $0\le\mu_{\mathcal B}\le
S_{m-1}$ and $\mathcal D'$ effective without components in $\Gamma$.  Write
$\Gamma_0=\sum_{\mathcal B}m_{\mathcal B}\mathcal B$ with $m_{\mathcal
B}\ge1$.  For each $\mathcal B$, $\mathcal B\cdot\Gamma_0=\mathcal
B\cdot\Gamma-\mathcal B\cdot\Delta_C\ge-\mathcal B\cdot\Delta_C$, and
$\mathcal B\cdot\Delta_C\ge0$; also $\mathcal D'\cdot\Gamma_0\ge0$.  Hence
\[
2(s-1)h_m=\mathrm{div}(\sigma)\cdot\Gamma_0
\ge S_m\,\Delta_C\cdot\Gamma_0-S_{m-1}\sum_{\mathcal B}m_{\mathcal B}\,
\mathcal B\cdot\Delta_C
=(S_m-S_{m-1})\,\Delta_C\cdot\Gamma_0 ,
\]
and $\Delta_C\cdot\Gamma_0=\Delta_C\cdot\Gamma-\Delta_C^2=2s+2g-2$, while
$S_m-S_{m-1}=q^{m-1}$.  This is the first statement.  The second follows
from $h_m\le\sum_v\Delta^+_{m,v}\ll q^m\cE_{m,n}$ (Lemma~\ref{lem:budget}).
\end{proof}

\Needspace{4\baselineskip}
\subsection{A lower bound for the different}

\begin{proposition}\label{prop:difflow}
For $m\ge2$ and $n=2m+r$, $2g-2+2s\ge s+c_1\cR-C_1\cE_{m,n}$ with constants
$c_1,C_1>0$.
\end{proposition}

\begin{proof}
\emph{Tensor differentials.}  For a local parameter $\varpi$ of $C$ write
$\partial_\varpi=d/d\varpi$ and $u=X/y\in K^n$.  The $2m\times2m$ minors
$\nu_J$ of the matrix with rows $u^{[q^i]}$ and $(\partial_\varpi
u)^{[q^i]}$, $0\le i<m$, multiplied by $(d\varpi)^{\otimes S_m}$, are
independent of the choice of $\varpi$: for another parameter $\varpi'$,
$(\partial_\varpi u)^{[q^i]}=(d\varpi'/d\varpi)^{q^i}(\partial_{\varpi'}
u)^{[q^i]}$, so the minors are multiplied by $(d\varpi'/d\varpi)^{S_m}$,
while $(d\varpi)^{\otimes S_m}=(d\varpi/d\varpi')^{S_m}(d\varpi')^{\otimes
S_m}$.  So they form rational sections of $\omega_C^{\otimes S_m}$.  They
are not all zero.  Indeed, with $X=yu$ and $\partial X=(\partial y)u+
y\,\partial u$, the matrix with rows $X^{[q^i]}$ and $(\partial X)^{[q^i]}$
arises from the one for $u$ by multiplying the rows by $y^{q^i}$ and adding
to each derivative row a multiple of the row $u^{[q^i]}$, so its minors are
$y^{2S_m}$ times the $\nu_J$.  Differentiating the orbit,
$\partial y_{i+1}=\theta\,\partial y_i+P_1(y_i)$ with
$P_1=\partial\theta+\sum_{i=1}^{r-1}(\partial b_i)\tau^i$, and $(P_1,\partial
y)\ne(0,0)$ as in the proof of Proposition~\ref{prop:diffup}.  So
Lemma~\ref{lem:deriv}, applied with $Y=X$, the pair $(U,V)=(1,-1)$, $a=0$,
$l=m$ and $Z=\partial X$, shows that the rows $(\partial X)^{[q^j]}$, $j<m$,
are independent modulo the span of the $X^{[q^i]}$, $i<m$; hence some minor
for $X$, and so some $\nu_J$, is nonzero.

Let $\Lambda_v$ be the largest pole size at $v$ of the minors computed with
$X$ instead of $u$ and with a local parameter at $v$.  Fix $J_0$ with
$\nu_{J_0}\ne0$.  The divisor of the section $\nu_{J_0}(d\varpi)^{\otimes
S_m}$ has degree $(2g-2)S_m$, and its order at $v$ is
$\ord_v(\nu_{J_0})=-\ell_v(\mu_{J_0})+2S_m\ell_v(y)$, where $\mu_{J_0}=
y^{2S_m}\nu_{J_0}$ is the minor for $X$; as $\sum_v\ell_v(y)=0$
(Section~\ref{subsec:lehmernorm}),
\begin{equation}\label{eq:canon}
\sum_v\Lambda_v\ \ge\ \sum_v\ell_v(\mu_{J_0})\ =\ -\sum_v\ord_v(\nu_{J_0})
\ =\ -(2g-2)S_m .
\end{equation}

\emph{The local estimate.}  At $v$, use an adapted basis
$z_1,\dots,z_n$ of the span of $X$, with pole sizes $\lambda_1=
\lambda_v\ge\dots\ge\lambda_n$; the change from $X$ to $z$ is a matrix in
$\GL_n(\Fq)$, which commutes with Frobenius and with $\partial$ and does not
change the largest pole size of the minors.  Subtract from each derivative
row $(\partial z)^{[q^i]}$ the row $z^{[q^i]}$ times $(\partial
z_1/z_1)^{q^i}$; this does not change the minors, and the new derivative
entries are $(z_1\partial(z_j/z_1))^{q^i}$.  Here $a_j=z_j/z_1\in K$ has
$\ell_v(a_j)=\lambda_j-\lambda_1\le0$, so $a_j$ is integral at $v$, hence so
is $\partial a_j$, and $\ell_v(\partial a_j)\le\ell_v(a_j)+1$, as
differentiation lowers the order of a Laurent series by at most one.  So
the new derivative entries in column $j$ have pole size at most
$q^i\min(\lambda_j+1,\lambda_1)$, and those of the rows $z^{[q^i]}$ have pole
size $q^i\lambda_j$.  If $\lambda_1\le0$, all entries are integral and
$\Lambda_v\le0$.  Otherwise, in each term of the expansion of a
$2m\times2m$ minor each column occurs once, and the rows carry the weights
$q^i$, $i<m$, each twice; bounding the derivative entries by
$q^i(\lambda_j+1)$ and pairing the largest weights with the largest
$\lambda_j$,
$\Lambda_v\le S_m+\sum_{i=1}^mq^{m-i}(\lambda_{2i-1}+\lambda_{2i})$.  With
$w_i=q^{m-i}/S_m$ and $c_m=(2-w_1)/(1-w_1)$, for decreasing $\lambda_i$
\[
\sum_{i=1}^mw_i(\lambda_{2i-1}+\lambda_{2i})\le c_m\sum_{i=1}^mw_i\lambda_i
-(c_m-2)\lambda_1 :
\]
the left side puts the weight $a_k=w_{\lceil k/2\rceil}$ on $\lambda_k$
($k\le2m$), the right side the weight $b_1=c_mw_1-(c_m-2)=w_1$ on
$\lambda_1$ and $b_k=c_mw_k$ on $\lambda_k$ ($2\le k\le m$).  Both weight
vectors have total mass $2$ (as $\sum_iw_i=1$) and the same weight $w_1$ on
$\lambda_1$.  For $2\le k\le m$ the ratio $a_k/w_k=q^{\lfloor k/2\rfloor}$
is nondecreasing, while $b_k/w_k=c_m=1+S_m/S_{m-1}>q+1$ is constant, so the
partial sums $\sum_{2\le k\le K}(b_k-a_k)$ first increase and then
decrease as $K$ runs from $2$ to $m$; their value at $K=m$ equals the
weight $\sum_{k>m}a_k\ge0$ that the left side puts beyond index $m$, and
for $K>m$ they decrease to $0$.  So all these partial sums are
nonnegative, and partial summation against the decreasing sequence
$(\lambda_k)$ gives the inequality.  For $m\ge2$, $c_m=1+S_m/S_{m-1}\le
q+2\le2(q+1)$ and $c_m-2=w_1/(1-w_1)=q^{m-1}/S_{m-1}\ge q-1$.  By
Lemma~\ref{lem:adapted}, $\sum_{i\le m}w_i\lambda_i=\Delta_{m,v}/S_m$, so
for $\lambda_v>0$
\[
\Lambda_v/S_m\le1+c_m\Delta_{m,v}/S_m-(c_m-2)\lambda_v
\le1-(q-1)\lambda_v+C\Delta^+_{m,v}/S_m ,\qquad C=2(q+1).
\]

\emph{Summation.}  Places with $\lambda_v\le0$ contribute at most $0$.
The term $1$ occurs at the at most $s$ infinite places
(\eqref{eq:Hnorm}).  At a finite place with $\lambda_v\ge2/(q-1)$ it is
absorbed: $1-(q-1)\lambda_v\le-\frac{q-1}2\lambda_v$.  The finite places with
$0<\lambda_v<2/(q-1)$ number $O(\cE_{m,n})$, since at each of them
$B_v\gg1$ (with $B_v$ of Lemma~\ref{lem:budget} for $(m,n)$) and
$\sum_vB_v\ll\cE_{m,n}$: if $R_v=0$, some $y_i$ with $i<n$ has positive
pole size, so $G_v(y_i)=\ell_v(y_i)\ge1/B_0$ by \eqref{eq:escape}, and
$B_v\ge\epsilon_v\ge G_v(y_i)\ge1/B_0$; if $0<R_v\le4/(q-1)$,
Lemma~\ref{lem:budget}(b) gives $B_v\gg R_v^{1-r}\gg1$; and if
$R_v>4/(q-1)$, then $\lambda_v<R_v/2$, and the proof of
Lemma~\ref{lem:budget}(a) gives $B_v\ge\min((1-1/q)R_v/2,R_v/d)\gg1$.  At
these places $1-(q-1)\lambda_v\le1$, and their total $\lambda_v$ is at most
$\frac2{q-1}O(\cE_{m,n})$.  Hence, with $\sum_v\Delta^+_{m,v}/S_m\ll
q^m\cE_{m,n}/S_m\ll\cE_{m,n}$,
\[
\sum_v\Lambda_v/S_m\le s-\frac{q-1}2\sum_v\lambda_v^++C'\cE_{m,n} .
\]
Summing Lemma~\ref{lem:budget}(a) over $v$ gives $\cR\ll\sum_v\lambda_v^+
+\sum_vB_v$, so $\sum_v\lambda_v^+\ge c\cR-C''\cE_{m,n}$, and
\[
\sum_v\Lambda_v/S_m\le s-c_1\cR+C_1\cE_{m,n} .
\]
With \eqref{eq:canon}, $-(2g-2)\le s-c_1\cR+C_1\cE_{m,n}$, which is the
claim.
\end{proof}

\begin{corollary}\label{cor:diff}
For $m\ge2$, $s+\cR\ll s\bigl(q^{-m}(\cR+mN)+d^{2m+r-1}\cH\bigr)$, and
\[
\hh_\phi(x)\gg\frac{\mu}{s^{2r+1}(1+\log(2s)/\mu)^{2r}} .
\]
\end{corollary}

\begin{proof}
With $n=2m+r$, Propositions~\ref{prop:diffup} and~\ref{prop:difflow} give
$s+c_1\cR-C_1\cE_{m,n}\le2g-2+2s\le C_2s\cE_{m,n}$, so $s+c_1\cR\le
(C_1+C_2)s\cE_{m,n}$, as $s\ge1$; and $\cE_{m,2m+r}=q^{-m}(\cR+mN)+
d^{2m+r-1}\cH$.  This is the first inequality.  Now let $m\ge2$ be least
with $q^m\ge C_*s(1+\log(2s)/\mu)$, with $C_*$ large.  As in the proof of
Corollary~\ref{cor:onepole}, $m\ll1+\log(2s)$, $1+m/\mu\ll
1+\log(2s)/\mu$, and $(C_1+C_2)sq^{-m}(\cR+mN)=(C_1+C_2)sq^{-m}\cR(1+m/\mu)
\le c_1\cR/2$ for $C_*$ large.  Then $c_1\cR/2\le(C_1+C_2)sd^{2m+r-1}\cH$,
and as $d^{2m+r-1}=q^{r(2m+r-1)}\ll(q^m)^{2r}\ll
s^{2r}(1+\log(2s)/\mu)^{2r}$,
\[
\cH\gg\frac{\cR}{s^{2r+1}(1+\log(2s)/\mu)^{2r}} .
\]
Dividing by $N$ gives the second inequality.
\end{proof}

\section{Proof of Theorem~\ref{thm:C}}
\label{sec:thmC}

Put $b=\max(1,\cR/P)$ with $P$ as in Proposition~\ref{prop:onepole}.  By
Corollaries~\ref{cor:onepole} and~\ref{cor:diff},
\begin{equation}\label{eq:twobounds}
\hh_\phi(x)\gg\frac{\mu}{b^{r+1}(1+\log(2b)/\mu)^r},\qquad
\hh_\phi(x)\gg\frac{\mu}{s^{2r+1}(1+\log(2s)/\mu)^{2r}} .
\end{equation}
Some infinite place has $e_v\ge N/s$, so $P\ge\max_vR_v\ge N/((d-1)s)$ and
$b\ll s\mu$.  The infinite places contribute at most $sP$ to $\cR$, and the
finite bad ones contribute $\sum R_v^rR_v^{1-r}\le P^r\cdot P$; so
$\cR\le sP+P^{r+1}$.  If $sP\ge P^{r+1}$ then $\cR\le2sP$ and
$b\le2s$; otherwise $\cR\le2P^{r+1}$, so $P\ge(\cR/2)^{1/(r+1)}$ and
$b\le\max(1,2\cR^{r/(r+1)})$.  In both cases
$b\ll\max(s,\cR^{r/(r+1)})$.

\emph{Case $\mu\le s^{1/(4r)}$.}  From $b\ll s\mu$ and $\mu\gg1$,
$\hh_\phi(x)\gg s^{-(r+1)}\mu^{-r}(1+\log(2s))^{-r}\gg s^{-(r+3/2)}$, and
$r+3/2\le2r-1/r$ for $r\ge2$.  As $N\ge s$, both bounds of
Theorem~\ref{thm:C} follow.

\emph{Case $\mu>s^{1/(4r)}$.}  Then the logarithmic factors in
\eqref{eq:twobounds} are bounded, and \eqref{eq:twobounds} with $b\ll s\mu$
gives $\hh\gg\mu s^{-(2r+1)}$ and $\hh\gg s^{-(r+1)}\mu^{-r}$; the weighted
geometric mean with weights $r/(r+1)$ and $1/(r+1)$ gives
$\hh\gg s^{-(2r+1/(r+1))}$.  Using instead $b\ll\max(s,\cR^{r/(r+1)})$,
$\hh\gg\min(\mu s^{-(r+1)},N^{-r}\mu^{1-r})$.  If the first term is the
minimum, $\hh\gg s^{-(r+1)}\ge N^{-1}s^{-(2r-1-1/r)}$.  Otherwise the
weighted geometric mean of $\mu s^{-(2r+1)}$ (weight $(r-1)/r$) and
$N^{-r}\mu^{1-r}$ (weight $1/r$) gives $\hh\gg N^{-1}s^{-(2r+1)(r-1)/r}=
N^{-1}s^{-(2r-1-1/r)}$.  Finally $Ns^{2r-1-1/r}\le D^{2r-1/r}$.  \qed

\section{A product amplifier and a quadratic inequality}
\label{sec:amp}

\subsection{The product amplifier}
For $m\ge1$ let $\cP_m=\{L\in A:\deg L<m\}$, including $0$, and $Q=q^m$.  At
a finite bad place $v$ let $p_v(m)$ be the proportion of $L\in\cP_m$ with
$z_L\in\cD_v$.

\begin{lemma}\label{lem:component}
At every finite bad place,
$R_v^{2-r}\ll R_vp_v(m)+q^{-m}R_v+d^{2m}G_v(y)$.
\end{lemma}

\begin{proof}
Let $u_*=u_v^\flat$, and let $\rho_i$, $w_i$, $\beta$ and $i_0$ be as in the
proof of Lemma~\ref{lem:budget}(b), so that $q^{i_0}\ll R_v$.  Since
$u_*<\rho_{i_0}<u_*+1/B_0$ and the pole sizes of the $z_L$ lie in
$B_0^{-1}\mathbb Z$, the discs of radii $\rho_{i_0}$ and $u_*$ about $0$
meet the group $\{z_L:L\in\cP_m\}$ in the same subgroup.  By the proof of
Lemma~\ref{lem:budget}(b), every $z$ with $\ell_v(f^{\circ i_0}z)\le R_v$
lies in one of at most $(d/q)^{i_0}$ cosets of the disc of radius
$\rho_{i_0}$.  Three cases.  If $i_0\le m$ and $d^{m-1+i_0}G_v(y)\le R_v$,
then for $L\in\cP_m$, $G_v(f^{\circ i_0}z_L)=d^{i_0+\deg L}G_v(y)\le R_v$,
so $\ell_v(f^{\circ i_0}z_L)\le R_v$ by \eqref{eq:escape}; the group
$\{z_L\}$ meets at most $(d/q)^{i_0}$ cosets of the disc of radius
$\rho_{i_0}$, and as $L\mapsto z_L$ is injective,
$p_v(m)\ge(q/d)^{i_0}=(q^{i_0})^{1-r}\gg R_v^{1-r}$, so $R_v^{2-r}\ll
R_vp_v(m)$.  If $i_0>m$, then $q^m<q^{i_0}\ll R_v$, and
$R_v^{2-r}=R_v\cdot R_v^{1-r}\ll R_vq^{-m(r-1)}\le q^{-m}R_v$, as $r\ge2$.
Otherwise $i_0\le m$ and $d^{2m}G_v(y)\ge d^{m-1+i_0}G_v(y)>R_v$; as
$R_v\ge1/B_0$, $R_v^{2-r}\le B_0^{r-1}R_v$, so $R_v^{2-r}\ll
d^{2m}G_v(y)$.
\end{proof}

\begin{proposition}\label{prop:product}
For $m\ge1$,
\[
\sum_{v\ \mathrm{finite\ bad}}R_vp_v(m)\ll q^{-m}(\cR+mN)+d^{2m}\cH,
\qquad
\sum_{v\ \mathrm{finite\ bad}}R_v^{2-r}\ll q^{-m}(\cR+mN)+d^{2m}\cH .
\]
\end{proposition}

\begin{proof}
Let $j=\lceil2m/r\rceil$, let $u_v$ be the cutoff of
Lemma~\ref{lem:compare} for this $j$ ($u_v=u_v^\flat$ at finite places and
$u_v=-dR_v/(q-1)-je_v$ at infinite places), and put
$F_v(L)=-\max(u_v,\ell_v(z_L))$ for $L\in A$, with $F_v(0)=-u_v$.  As
$-u_v^\flat\le\frac{d-1}{q-1}R_v$ at finite places and $j\le2m$,
$\sum_v(-u_v)\ll\cR+mN$.  Let $A_1,B_1$ be independent and uniform in
$\cP_m$.  For fixed $A_1$, the map $B_1\mapsto z_{A_1B_1}=f_{B_1}(z_{A_1})$
is $\Fq$-linear, so $z_{A_1B_1}$ is uniform on an additive group $V_{A_1}$;
its elements have escape rates at most $\epsilon'_v=d^{2m-2}G_v(y)$, as
$\deg(A_1B_1)\le2m-2$.  Lemma~\ref{lem:compare}, with $d^j\ge q^{2m}=Q^2$
and $u_v\le\rho$, gives
\[
\mathbb E_{B_1}F_v(A_1B_1)\ge-\mathbb E_{B_1}\max(\rho,\ell_v(z_{A_1B_1}))
\ge-R_v/Q^2-\epsilon'_v
\]
at every place.  At a finite bad place, if $z_{A_1}\in\cD_v$, then
$z_{A_1B_1}=f_{B_1}(z_{A_1})\in\cD_v$ for all $B_1$, since $\cD_v$ is an
$A$-submodule, and then $F_v(A_1B_1)=-u_v^\flat\ge cR_v$ with $c=c(q,r)>0$,
as $-u_v^\flat\asymp R_v$ there.  Hence at a finite bad place
\[
\mathbb E\,F_v(A_1B_1)\ge p_v(m)\,cR_v+(1-p_v(m))(-R_v/Q^2-\epsilon'_v)
\ge cR_vp_v(m)-R_v/Q^2-\epsilon'_v .
\]
On the other hand, for $L\ne0$ the point $z_L$ is nonzero, and the product
formula gives $\sum_vF_v(L)\le-\sum_v\ell_v(z_L)=0$; while $A_1B_1=0$ only
if $A_1=0$ or $B_1=0$, which has probability at most $2/Q$, and
$\sum_vF_v(0)=\sum_v(-u_v)$.  So
\[
c\sum_{v\ \mathrm{finite\ bad}}R_vp_v(m)-\sum_v\Bigl(\frac{R_v}{Q^2}
+\epsilon'_v\Bigr)\le\mathbb E\sum_vF_v(A_1B_1)\le\frac2Q\sum_v(-u_v),
\]
and with $\sum_v\epsilon'_v=d^{2m-2}\cH$ this proves the first bound.
Summing Lemma~\ref{lem:component} over the finite bad places and using the
first bound gives the second.
\end{proof}

\begin{corollary}\label{cor:product}
Let $P_0=\max_vR_v$ and $\cR_{\mathrm f}=\sum_{v\ \mathrm{finite\ bad}}R_v$.
For every $\kappa>0$ there is $c(\kappa)>0$ such that if
$\cR_{\mathrm f}\ge\cR/2$ and $1+\log(2+P_0)\le\kappa\mu$, then
$\cH\ge c(\kappa)\,\cR\,\max(1,P_0)^{-(r-1)(2r+1)}$.
\end{corollary}

\begin{proof}
Put $\bar P_0=\max(1,P_0)$ and choose $q^m\asymp C\bar P_0^{\,r-1}$ with
$C$ large; then $m\ll1+\log(2+P_0)\le\kappa\mu$, so $mN\ll_\kappa\cR$.  As
$R_v\le\bar P_0^{\,r-1}R_v^{2-r}$, Proposition~\ref{prop:product} gives
$\cR/2\le\cR_{\mathrm f}\le C'\bar P_0^{\,r-1}(q^{-m}(\cR+mN)+d^{2m}\cH)$.
For $C$ large the first term is at most $\cR/4$, so
$\cR\ll\bar P_0^{\,r-1}q^{2rm}\cH\asymp\bar P_0^{\,(r-1)(2r+1)}\cH$.
\end{proof}

\subsection{A quadratic inequality}

\begin{lemma}\label{lem:gram}
Let $v_0,\dots,v_{Q-1}$ be unit vectors in a real Hilbert space with
$\langle v_i,v_{i'}\rangle\le\delta$ for $i\ne i'$, where $0\le\delta\le1$,
and suppose the row sums of their Gram matrix are nonnegative.  Then
$\sum_i\langle v_0,v_i\rangle^2\ll1+Q\delta^{3/2}$.
\end{lemma}

\begin{proof}
Put $c_i=\langle v_0,v_i\rangle$, so $c_0=1$ and $c_i\le\delta$ for $i\ne0$.
The row sum $\sum_ic_i\ge0$ gives $\sum_{c_i<0}|c_i|\le1+Q\delta$.  If
$\delta=0$, let $w=\sum_{c_i<0}|c_i|v_i$ and $S_0=\sum_{c_i<0}c_i^2$; the
cross terms of $\|w\|^2$ are at most $0$, so $\|w\|^2\le S_0$, and
$S_0^2=\langle v_0,w\rangle^2\le\|w\|^2$ gives $S_0\le1$; so
$\sum_ic_i^2\le2$.  Let $\delta>0$, $\tau_0=\sqrt{2\delta}$,
$\mathcal J_0=\{i:c_i<-\tau_0\}$, $a_i=-c_i$ for $i\in\mathcal J_0$,
$S_0=\sum_{\mathcal J_0}a_i^2$ and $w=\sum_{\mathcal J_0}a_iv_i$.  Then
$\langle v_0,w\rangle=-S_0$, and, as $a_i>\tau_0$ gives $\sum
a_i\le S_0/\tau_0$,
$\|w\|^2\le\sum a_i^2+\delta(\sum a_i)^2\le S_0+\delta S_0^2/\tau_0^2
=S_0+S_0^2/2$.  Cauchy--Schwarz gives $S_0^2\le S_0+S_0^2/2$, so $S_0\le2$.
The other negative $c_i$, with $-\tau_0\le c_i<0$, contribute at most
$\tau_0\sum_{c_i<0}|c_i|\le\tau_0(1+Q\delta)$ to $\sum_ic_i^2$, and the
positive $c_i$ with $i\ne0$ at most $Q\delta^2$.  So
$\sum_ic_i^2\le3+\sqrt2\,\delta^{1/2}(1+Q\delta)+Q\delta^2\ll1+Q\delta^{3/2}$,
as $\delta\le1$.
\end{proof}

\begin{proposition}\label{prop:quad}
For $m\ge4$,
\[
\sum_vR_v^2\ll\frac{(\cR+mN)^2}{q^m}+(\cR+mN)^{1/2}(q^{rm}\cH)^{3/2}
+(q^{rm}\cH)^2 .
\]
\end{proposition}

\begin{proof}
Let $\cP=\cP_m$, $Q=q^m$, let $u_v$ be the cutoff of
Lemma~\ref{lem:compare} with $j=m$, and put
$F_v(L)=-\max(u_v,\ell_v(z_L))$ ($F_v(0)=-u_v$), $\epsilon_v=d^{m-1}G_v(y)$
and $\sigma_v=\epsilon_v+d^{-m}R_v$.  Only finitely many $F_v$ are not
identically zero.

\emph{Positivity.}  Use normalized Fourier transforms on the group $\cP$:
$\widehat F(\chi)=Q^{-1}\sum_LF(L)\overline{\chi(L)}$, so that
$F(L)=\sum_\chi\widehat F(\chi)\chi(L)$ and $\Var_LF=\sum_{\chi\ne1}
|\widehat F(\chi)|^2$.  Each $F_v$ is real and even, as $z_{-L}=-z_L$, so
$\widehat F_v$ is real.  For a nontrivial character $\chi$,
$\widehat F_v(\chi)\ge0$: for $l_0$ larger than every $\ell_v(z_L)$,
$F_v(L)=-l_0+\int_{u_v}^{l_0}\mathbf 1[\ell_v(z_L)\le a]\,da$; the constant
contributes only to the trivial character, and each set
$\cP_a=\{L:\ell_v(z_L)\le a\}$ is a subgroup, as $L\mapsto z_L$ is additive,
whose indicator has transform $(|\cP_a|/Q)\mathbf 1[\chi|_{\cP_a}=1]\ge0$.

\emph{The mean.}  By Lemma~\ref{lem:compare} with $V=\{z_L:L\in\cP\}$ and
$j=m$, and as $u_v\le\rho$, $\mathbb E_LF_v(L)\ge-\mathbb
E_L\max(\rho,\ell_v(z_L))\ge-(R_v/d^m+\epsilon_v)=-\sigma_v$.  Put
$C_u=\sum_v(-u_v)\ll\cR+mN$, $\eta=\sum_v\sigma_v\le d^m\cH+d^{-m}\cR$
and $K(L)=\eta+\sum_vF_v(L)$.  Then $\widehat K(1)=\eta+\sum_v\mathbb
E_LF_v\ge0$ and $\widehat K(\chi)=\sum_v\widehat F_v(\chi)\ge0$ for
$\chi\ne1$, so the matrix $(K(L-L'))_{L,L'}$, which equals
$\sum_\chi\widehat K(\chi)\chi(L)\overline{\chi(L')}$, is real, symmetric and
positive semidefinite.  For $L\ne0$, $z_L\ne0$ and the product formula give
$K(L)\le\eta-\sum_v\ell_v(z_L)=\eta$; and $K(0)=C_u+\eta$.

\emph{The quadratic bound.}  If $K(0)=0$ then $K=0$ and the next display is
trivial.  Otherwise there are unit vectors $v_L$ in a real Hilbert space with
$\langle v_L,v_{L'}\rangle=K(L-L')/K(0)$; their mutual inner products are
at most $\delta=\eta/K(0)\le1$, and the row sums of their Gram matrix are
$Q\widehat K(1)/K(0)\ge0$.  Lemma~\ref{lem:gram} gives
$\sum_LK(L)^2\ll K(0)^2(1+Q\delta^{3/2})$, and by Parseval
$\sum_\chi|\widehat K(\chi)|^2=Q^{-1}\sum_LK(L)^2$.  As the
$\widehat F_v(\chi)$, $\chi\ne1$, are nonnegative,
\[
\sum_v\Var_LF_v=\sum_v\sum_{\chi\ne1}\widehat F_v(\chi)^2
\le\sum_{\chi\ne1}\Bigl(\sum_v\widehat F_v(\chi)\Bigr)^2
\le\sum_\chi|\widehat K(\chi)|^2\ll\frac{(C_u+\eta)^2}{Q}
+(C_u+\eta)^{1/2}\eta^{3/2}.
\]

\emph{The variance at a place with large radius.}  Let $v$ be a place with
$R_v>0$, $\sigma_v\le R_v/8$ and $\lambda'_v:=\max_{i<m}\ell_v(y_i)>3R_v/4$,
and write $p(a)$ for the proportion of $L\in\cP$ with $\ell_v(z_L)\le a$.
Apply Lemma~\ref{lem:compare} with $j=1$, so $Z=\ker f$ has $d$ elements
and $L_1=\max(R_v,d\epsilon_v)\le dR_v/8$ or $L_1=R_v$; as $A_v(u)\ge du$ for
$u\ge0$, $A_v(R_v/2)\ge L_1$, so $\rho\le R_v/2$.  Hence the $z_L$ lie in
the union of the $d$ discs of radius $R_v/2$ about the points of $\ker f$,
the group $\{z_L\}$ meets at most $d$ cosets of the disc of radius $R_v/2$,
and $p(R_v/2)\ge1/d$.  As some $y_i$, $i<m$, has pole size greater than
$5R_v/8$, the subgroup of $z_L$ with pole size at most $5R_v/8$ is proper,
so $p(5R_v/8)\le1/q$.  Let $L,L'$ be independent and uniform in $\cP$.  On
the event that $\ell_v(z_L)\le R_v/2$ and $\ell_v(z_{L'})>5R_v/8$, of
probability at least $(1/d)(1-1/q)$, we have $F_v(L)\ge-R_v/2$ (as $u_v\le
0$) and $F_v(L')<-5R_v/8$, so $F_v(L)-F_v(L')>R_v/8$; the event with $L$ and
$L'$ exchanged has the same probability.  So
\[
\Var F_v=\tfrac12\,\mathbb E\bigl(F_v(L)-F_v(L')\bigr)^2
\ge\tfrac12\cdot2\cdot\frac1d\Bigl(1-\frac1q\Bigr)\Bigl(\frac{R_v}8\Bigr)^2
\gg R_v^2 .
\]

\emph{The remaining places.}  Let $B_v$ be the numbers of
Lemma~\ref{lem:budget} for $(m,n)=(m,m)$, so $\sum_vB_v\ll
q^{-m}(\cR+mN)+d^{m-1}\cH$.  If $\sigma_v>R_v/8$, then
$\epsilon_v>R_v/8-d^{-m}R_v\ge R_v/16$, as $d^m\ge q^{2m}\ge16$ for $m\ge4$.
If $\lambda'_v\le3R_v/4$ and $\epsilon_v>R_v/d$, then $R_v<d\epsilon_v$.  If
$\lambda'_v\le3R_v/4$ and $\epsilon_v\le R_v/d$, then, as in the proof of
Lemma~\ref{lem:budget}(a), $\rho\le R_v/d$ and $p_V=1$, $p_Z\le1/q$ on
$[3R_v/4,R_v)$, where $V=\{z_L\}$ is the span of $y_0,\dots,y_{m-1}$; so
Lemma~\ref{lem:budget}(c) gives $B_v\ge(1-1/q)R_v/4$.  So every such place
has $R_v\ll\epsilon_v+B_v$, and these places have total radius
$\ll\sum_v(\epsilon_v+B_v)\ll q^{-m}(\cR+mN)+d^m\cH$; their contribution to
$\sum_vR_v^2$ is at most the square of their total radius.

\emph{Conclusion.}  Put $X_0=\cR+mN$ and $Y_0=q^{rm}\cH=d^m\cH$, so that
$C_u\ll X_0$ and $\eta\le Y_0+q^{-rm}X_0$.  Then $(C_u+\eta)^2/Q\ll
X_0^2/q^m+Y_0^2$; and $(C_u+\eta)^{1/2}\eta^{3/2}\ll
(X_0^{1/2}+Y_0^{1/2})(Y_0^{3/2}+X_0^{3/2}q^{-3rm/2})\ll
X_0^{1/2}Y_0^{3/2}+Y_0^2+X_0^2q^{-m}$, using $q^{-3rm/2}\le q^{-m}$ and
$Y_0^{1/2}X_0^{3/2}q^{-3rm/2}\le Y_0^2+X_0^2q^{-2rm}$.  The remaining
places contribute at most $(q^{-m}X_0+Y_0)^2\ll X_0^2/q^m+Y_0^2$.  Adding
the two parts gives the claim.
\end{proof}

\section{Proof of Theorem~\ref{thm:D}}
\label{sec:thmD}

\subsection{Rank two, the first two bounds}
Let $r=2$, $P_0=\max_vR_v$ and $b_0=\cR/P_0\ge1$.  Some infinite place has
$e_v\ge N/s$ by \eqref{eq:Hnorm}, and $R_v\ge e_v/(d-1)$, so $P_0\ge
N/((d-1)s)$ and $b_0\le(d-1)s\mu$.  As $P\ge P_0$, the number
$b=\max(1,\cR/P)$ of Corollary~\ref{cor:onepole} satisfies $b\le b_0$, and
the right side of Corollary~\ref{cor:onepole} is decreasing in $b$; so
Corollary~\ref{cor:onepole} gives $\hh\gg\mu
b_0^{-3}(1+\log(2b_0)/\mu)^{-2}$.  Corollary~\ref{cor:diff} gives
$\hh\gg\mu s^{-5}(1+\log(2s)/\mu)^{-4}$.

If $\mu\le s^{1/12}$, the first gives
$\hh\gg s^{-3}\mu^{-2}(1+\log 2s)^{-2}\gg s^{-10/3}$, which implies both
bounds as $N\ge s$.  Let $\mu>s^{1/12}$; the logarithmic factors are then
bounded, so $\hh\gg\mu s^{-5}$ and $\hh\gg s^{-3}\mu^{-2}$, and the
geometric mean with weights $2/3,1/3$ gives $\hh\gg s^{-13/3}$.  If $N\ge
s^2$, this implies $\hh\gg N^{-1}s^{-7/3}$.  Assume $N<s^2$; then
$1+\log(2+P_0)\le1+\log(2+N\mu)\ll\mu$.  If the infinite places carry at
least half of $\cR$, then $\cR\le2sP_0$, $b_0\le2s$, and $\hh\gg\mu
s^{-3}\gg N^{-1}s^{-7/3}$.  Otherwise $\cR_{\mathrm f}\ge\cR/2$, and the
three bounds
\[
\cH\gg\cR s^{-5},\qquad \cH\gg P_0^3\cR^{-2},\qquad \cH\gg\cR P_0^{-5}
\]
hold: the first two are the bounds above multiplied by $N$, and the third
is Corollary~\ref{cor:product} (with $P_0\gg1$ by the grid, the case
$P_0<1$ being covered by $\max(1,P_0)$).  The fifth power of the second
times the cube of the third gives $\cH^8\gg\cR^{-7}$, and combining with
the first (weights $8/15$, $7/15$) gives $\cH\gg s^{-7/3}$.  Dividing by
$N$ proves the first two bounds of Theorem~\ref{thm:D}(a).

\subsection{\texorpdfstring{The bounds $D^{-25/8}$ and $D^{-\beta_r}$}{The bounds with exponents 25/8 and beta(r)}}
Let $r\ge2$ and put
\[
\alpha_r=\frac{1}{r+2/3}+\max\Bigl\{\frac1{r(r+1)},
\frac1{(r-1)(2r+1)}\Bigr\},\qquad E_r=1+(2r+1)(1-\alpha_r),
\]
so that $E_2=25/8$ and, for $r\ge3$, $E_r=\beta_r$.  As $N\le D$ it
suffices to prove $\hh\gg N^{-E_r}$, and by Theorem~\ref{thm:C} we may
assume $N$ large.

\emph{Small $\mu$.}  Suppose $\mu\le C_*N^{1/(100r)}$.  As $\cR>0$, some
$R_v\ge1/B_0$, so $P\ge1/B_0$.  Take $q^m\asymp N^{1+2/(100r)}$ in
Proposition~\ref{prop:onepole}; then $q^{-m}(\cR+mN)=q^{-m}N(\mu+m)$ tends
to $0$, and $\cH\gg q^{-rm}\gg N^{-r-2/100}$, so
$\hh\gg N^{-(r+1+2/100)}\ge N^{-E_r}$.

\emph{Large $\mu$.}  Suppose $\mu>C_*N^{1/(100r)}$ and put $t_0=\cH/\cR$.
If $t_0$ is bounded below by a constant, then $\hh=t_0\mu\gg1$.  Otherwise,
by Corollary~\ref{cor:diff} (the logarithmic factor being bounded),
$t_0\gg s^{-(2r+1)}\ge N^{-(2r+1)}$, so every $m$ chosen below satisfies
$m\ll\log N\ll\mu$, and $mN\ll\cR$.  With $q^m$ a large constant times
$t_0^{-1/(r+1)}$, $t_0^{-1/(2r+1)}$, $t_0^{-1/(r+2/3)}$ respectively,
Propositions~\ref{prop:onepole}, \ref{prop:product} and~\ref{prop:quad}
give
\[
\sum_{\mathrm{f.b.}}R_v^{1-r}\ll\cR t_0^{1/(r+1)},\qquad
\sum_{\mathrm{f.b.}}R_v^{2-r}\ll\cR t_0^{1/(2r+1)},\qquad
\sum_vR_v^2\ll\cR^2t_0^{1/(r+2/3)},
\]
where f.b.\ means finite bad.  If the infinite places carry at least half
of $\cR$, then, as there are at most $N$ of them, Cauchy--Schwarz gives
$\cR^2/(4N)\ll\cR^2t_0^{1/(r+2/3)}$, so $t_0\gg N^{-(r+2/3)}$ and
$\hh\ge t_0/(d-1)\gg N^{-E_r}$.  Otherwise $\cR_{\mathrm f}\ge\cR/2$; put
$P_{\rm av}=\sum_{\mathrm{f.b.}}R_v^2/\cR_{\mathrm f}$, the mean of $R_v$
for the weights $R_v/\cR_{\mathrm f}$.  By Jensen's inequality for the
convex functions $x^{-r}$ and $x^{1-r}$,
$P_{\rm av}^{-r}\ll t_0^{1/(r+1)}$ and $P_{\rm av}^{1-r}\ll t_0^{1/(2r+1)}$,
while $P_{\rm av}\ll\cR t_0^{1/(r+2/3)}$.  Hence $\cR\gg t_0^{-\alpha_r}$,
and
\[
\cH=\cR t_0\gg t_0^{1-\alpha_r}\gg N^{-(2r+1)(1-\alpha_r)},
\]
as $1-\alpha_r>0$.  Dividing by $N$ gives $\hh\gg N^{-E_r}$.  \qed

\section*{Version history}

Version~2 writes out in full several arguments that Version~1.1 gave in
outline: the closeness of nearby solutions in Section~\ref{subsec:packetaff},
the subspace inequality~\eqref{eq:plucker} and the local identity in
Proposition~\ref{prop:szpiro}, and steps in
Sections~\ref{sec:packet}--\ref{sec:thmD}.  It also adds references
and locators.  The statements of all results are as in Version~1.1.
The title is new in Version~2; Versions~1 and~1.1 of this preprint appeared
under the title ``Heights, algebraic independence and Lehmer's problem for
Drinfeld modules''.

Version~3 writes out the proofs of standard facts that Version~2 used
without proof: the basic properties of the height and the analyticity of
the modular functions on the affinoids $\Omega_n$
(Section~\ref{sec:conv}), the Tate module of a rank-one module (proof of
Proposition~\ref{prop:fundeg}), the effect of an additive polynomial on
heights (proof of Lemma~\ref{lem:isogheight}), the finiteness of the set
of elements of bounded degree and height over $k$ (proof of
Theorem~\ref{thm:B}), and division in twisted polynomial rings
(Section~\ref{sec:ore}), and expands three shorter steps (proofs of
Lemma~\ref{lem:funind} and Corollary~\ref{cor:elliptic}, and
Section~9.2).  It corrects two sentences on earlier work on
multiplicity estimates for Drinfeld quasi-modular forms, states the
consequence of Corollary~\ref{cor:elliptic} for Pellarin's conjecture,
and adds references and locators.  No statement changed.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}